\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=156mm,textheight=238mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage{tikz}
\definecolor{deep}{RGB}{23,61,74}
\definecolor{sea}{RGB}{5,98,100}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=sea,urlcolor=sea,
 pdftitle={The square-root remainder in spherical logarithmic energy},
 pdfauthor={Sheng Bi},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\separation}{sep}
\DeclareMathOperator{\covrad}{cov}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Sphere}{\mathbb S^2}
\newcommand{\W}{\mathcal W}
\newcommand{\A}{\mathcal A}
\newcommand{\BHS}{C_{\mathrm{BHS}}}
\newcommand{\Ct}{C_{\triangle}}
\newcommand{\Wt}{W_{\triangle}}
\newcommand{\ren}{\mathrm{ren}}
\newcommand{\Ssum}{\mathcal S}
\newcommand{\ee}{\mathcal E}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eR}{\mathbf e_r}
\newcommand{\defect}{\mathcal D}
\allowdisplaybreaks[2]
\title[Spherical logarithmic energy]{The square-root remainder\\ in spherical logarithmic energy}
\author[Sheng Bi]{Sheng Bi}
\thanks{ORCID iD \href{https://orcid.org/0009-0005-7754-9768}{0009-0005-7754-9768}.}
\date{December 28, 2026}

\begin{document}
\begin{abstract}
For $N$ points on the unit sphere in $\mathbb{R}^3$, the minimum
logarithmic energy exceeds the sum of its $N^2$, $N\log N$ and $N$
terms by an amount between $c\sqrt N$ and $C\sqrt N$.
A deterministic polynomial-time construction with rational coordinates
attains the upper bound. The same scale governs local departures
from hexagonal order. Fix $A\ge0$ and a nonempty open patch.
For every configuration within $A\sqrt N$ of the minimum, the patch
contains on the order of $\sqrt N$ sites whose Voronoi cells have
at most five sides. In the same patch, sites whose cells have at
least seven sides and Voronoi vertices shared by at least four
cells together number on the order of $\sqrt N$. We prove sharp second-moment bounds
for these defects. For $A>0$, the largest number of sides of a cell
and the largest number of cells meeting at a vertex can both reach
order $N^{1/4}$ in one configuration. For the lower bound we
compare rotations on the sphere and on an equilateral mesh along
a family of circles. For the upper bound we join area-preserving
charts at dyadic scales. The planar estimate underlying the lower
bound also gives a stability inequality uniform over flat tori
of unit point density.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
The triangular lattice determines the linear term in the minimum
logarithmic energy on the sphere. What does it cost to realize this
flat geometry on a curved surface? We show that, at unit point
density, the excess energy grows like the radius of the sphere.

For an $N$-point set $X=\{x_1,\dots,x_N\}\subset\Sphere\subset\R^3$ put
\[
 E(X)=-\sum_{1\le i<j\le N}\log|x_i-x_j|,
 \qquad E_N^*=\min_{\#X=N} E(X).
\]
We use chordal distances and natural logarithms. Each pair occurs
once, so the constant of Brauchart, Hardin and Saff
\cite[Conjecture~4]{BHS} enters with a factor of $1/2$ in our
three-term approximation $B_N$.
\begin{align}
 \BHS &= 2\log 2+\tfrac12\log(2/3)
               +3\log\!\left(\frac{\sqrt\pi}{\Gamma(1/3)}\right),\label{eq:bhs}\\
 B_N &=\left(\tfrac14-\tfrac12\log 2\right)N^2
             -\tfrac14 N\log N+\tfrac12\BHS N .\label{eq:base}
\end{align}

\begin{theorem}\label{thm:main}
There are absolute constants $0<c<C$ such that for every sufficiently
large integer $N$ there is an $N$-point set $X_N\subset\Sphere$ with
\begin{equation}\label{eq:main}
       c\sqrt N\ \le\ E_N^*-B_N\ \le\ E(X_N)-B_N\ \le\ C\sqrt N .
\end{equation}
One can choose $X_N$ with rational coordinates by a deterministic
algorithm using polynomially many bit operations in $N$.
\end{theorem}

Write $\Delta(X)=E(X)-E_N^*$. In the decomposition
$E(X)-B_N=(E_N^*-B_N)+\Delta(X)$, the first term measures the
cost of curvature and the second the cost of using $X$ in place
of a minimizer. The lower bound in \eqref{eq:main} constrains
only the first term.

Smale's seventh problem \cite{Smale} asks for a polynomial-time
construction with $\Delta(X_N)=O(\log N)$. We obtain
$\Delta(X_N)=O(\sqrt N)$. Both Smale's question and the convergence
of $(E_N^*-B_N)/\sqrt N$ remain open.

\subsection{Edge lengths and local defects}
In a spherical triangulation the charges $6-d_i$, where $d_i$
is the degree at vertex $i$, sum to twelve by Euler's formula.
Twelve vertices of degree five and all others of degree six would
account for this sum. Near the energy minimum, however, every
fixed nonempty open patch contains many defects of \emph{both}
signs. To see why, we will need to measure how far the edge lengths
are from those of the triangular lattice.

Rescale distances so that the sphere has area $N$. Denote its
radius by $R$. At unit density the triangular lattice has spacing
$a$ and its Voronoi hexagons have inradius $p$, where
\begin{equation}\label{eq:scale}
 R=\sqrt{N/(4\pi)},\qquad a=\sqrt{2/\sqrt3},\qquad
 p=a/2,\qquad d_R(x,y)=R|x-y|.
\end{equation}
Write $\ell_{ij}=d_R(x_i,x_j)$ and use the unit sphere for
$\separation(X)=\min_{i\ne j}|x_i-x_j|$ and
$\covrad(X)=\max_{x\in\Sphere}\min_i|x-x_i|$.

Suppose $\conv X$ is three-dimensional. Its edges are dual to
the Voronoi edges of positive length. We will work with triangles,
but a facet $F$ can have $m_F>3$ vertices. Inserting a diagonal
raises the degrees of its two endpoints by one without changing
the Voronoi diagram. We therefore keep track of both graphs.

Write $\ee_0$ for the original edges and $\ee$ for the edges
after triangulating each facet without adding vertices. The
corresponding degrees at $x_i$ are $d_i^0$ and $d_i$. Thus $d_i^0$
counts the sides of the Voronoi cell of $x_i$, and $m_F$ cells
meet at the outward unit normal $n_F$ of $F$. We measure the
edge errors on the triangulation and the defects of the original
diagram by
\begin{equation}\label{eq:cost}
 \Ssum(X,\ee)=\sum_{ij\in\ee}(\ell_{ij}-a)^2,\qquad
 \defect_2(X)=\sum_i(d_i^0-6)^2+\sum_F(m_F-3)^2 .
\end{equation}

\begin{theorem}\label{thm:compare}
For every sufficiently large $N$, every $N$-point set $X\subset\Sphere$
with three-dimensional convex hull and every such triangulation,
\begin{equation}\label{eq:compare}
 2\pi\big(E(X)-B_N\big)\ge
 c\left(\Ssum(X,\ee)+\defect_2(X)+\sum_i(d_i-6)^2\right)
\end{equation}
with an absolute constant $c>0$.
\end{theorem}

No bounds on separation or covering radius are assumed.
The right side of \eqref{eq:compare} can be large even at a
minimizer. For very long edges, large degrees and large facets,
the smaller gap $\Delta(X)$ suffices. We prove that for an
absolute threshold $L_*$,
\begin{equation}\label{eq:tails}
 \sum_{\substack{ij\in\ee\\\ell_{ij}>L_*}}\ell_{ij}^2
 +\sum_{d_i>L_*}d_i^2+\sum_{m_F>L_*}m_F^2\le C\Delta(X).
\end{equation}
In particular, at a minimizer the degrees are uniformly bounded.
Their total squared deviation from six is nevertheless of order
$\sqrt N$. The next result locates the defects. We count a cell
by its site and a meeting of cells by its position on the sphere.

\begin{corollary}\label{cor:count}
Fix $A\ge0$ and a nonempty open set $V\subseteq\Sphere$.
Suppose $\Delta(X)\le A\sqrt N$. For all sufficiently large $N$
the origin lies in the interior of $\conv X$. In the original
Voronoi diagram,
\begin{equation}\label{eq:patch7}
 \begin{aligned}
 \#\{i:x_i\in V,\ d_i^0\le5\}&\asymp_{A,V}\sqrt N,\\
 \#\{i:x_i\in V,\ d_i^0\ge7\}
     +\#\{F:n_F\in V,\ m_F\ge4\}&\asymp_{A,V}\sqrt N .
 \end{aligned}
\end{equation}
In every facet triangulation without added vertices, each of
\[
 \#\{i:x_i\in V,\ d_i\le5\},\qquad
 \#\{i:x_i\in V,\ d_i\ge7\},\qquad
 \sum_{\substack{ij\in\ee\\x_i,x_j\in V}}(\ell_{ij}-a)^2
\]
is comparable to $\sqrt N$, with constants depending only on $A,V$.
\end{corollary}

To understand the sum in the second line of \eqref{eq:patch7},
remove the $m_F-3$ diagonals of a facet $F$. Each removal adds
one unit of charge at each endpoint. To preserve the total we
must therefore assign charge $-2(m_F-3)$ to the Voronoi vertex
$n_F$. Equation~\eqref{eq:intrinsic} gives the local version of this
balance. If only $o(\sqrt N)$ vertices in $V$ are
shared by four or more cells, the number of sites in $V$ whose
cells have at least seven sides is itself of order $\sqrt N$.

The corollary applies both to minimizers (elliptic Fekete sets)
and to the configurations of Theorem~\ref{thm:main}.
For every fixed $A>0$, the bounds on $\max_i d_i^0$ and
$\max_F m_F$ from \eqref{eq:tails} are simultaneously sharp.
Proposition~\ref{prop:sharp} constructs a single configuration
with $\Delta(X)\le A\sqrt N$ in which both maxima have order
$N^{1/4}$. The same example shows that the edge exponents in
\eqref{eq:compare} and \eqref{eq:tails} are sharp.

\subsection{Why the square root?}
Both bounds use a completion of the square. For point charges
we compare the true potential with a trial potential having the
same logarithmic poles and zero regular part at each pole.
The singularities cancel in the difference, whose gradient is
square-integrable. In \eqref{eq:square} we can discard the squared
norm of this gradient to get a lower bound. For the upper bound
we smooth the charges and estimate the corresponding square by
measuring the residual in Poisson's equation (see \eqref{eq:identity6}).

\smallskip
\noindent\textit{Lower bound.}
For a minimizer, project each Voronoi cell onto the tangent
plane at its site. A supporting line at distance $d$ from
the site incurs a planar penalty of at least $c(d-p)^2$ over
the bounded range of distances that occurs here. The total projection error is $O(1)$, giving
$E_N^*-B_N\ge c\Ssum-C$. The radial penalty
needed here can already be extracted from the interval estimates
of \cite{OAI} (see the end of Section~\ref{sec:scalar}).
Theorem~\ref{thm:sector} gives an analytic proof and also controls
the angles.

What forces the edge error $\Ssum$ to grow with $R$?
Let $Z$ count vertices of degree different from six in the
triangulation. The geometric step is the pair of estimates
\[
             (1+Z)\Ssum\gtrsim R^2,\qquad Z\lesssim\Ssum .
\]
The angle sum at a vertex gives the second estimate. Each
defect costs at least a fixed amount of squared error. The first
estimate says that having too \emph{few} defects is also expensive.
Thus $R^2\lesssim (1+\Ssum)\Ssum$, giving the lower bound of
order $R$ in \eqref{eq:main}. Conversely, if $\Ssum=O(R)$, the
product bound forces $Z\gtrsim R$. Section~\ref{sec:geom} proves
both estimates locally under a fixed small covering threshold
on the unit sphere.

For the product estimate, replace the triangles by equilateral
ones with the same adjacencies. Transport around a loop avoiding
the exceptional vertices rotates the new mesh by a multiple of
$\pi/3$. On the unit sphere, parallel transport around a positively
oriented simple loop rotates a frame by the enclosed area modulo $2\pi$.
A disk of area strictly between zero and $\pi/3$ detects the
discrepancy however many defects it contains.

Translate a disk of fixed radius in a stereographic chart and
smooth the development of the mesh at a much smaller scale $r$.
Only the region near the circle has to be free of exceptional
vertices. Each such vertex therefore rules out a set of centers
of area $O(r)$. Integrating the absolute circulation over the good
centers and using the Fourier decay of the disk indicator gives
\[
          1\lesssim r(1+Z)+\frac{\Ssum+R^{-2}}{R^2 r}.
\]
Taking $r$ a small multiple of $(1+Z)^{-1}$ gives the product bound.

\smallskip
\noindent\textit{From minimizers to local counts.}
The comparison with $\Ssum$ in \eqref{eq:prepared} initially
requires separation and bounded covering radius in the scaled
metric. Minimizers satisfy both conditions. For a general $X$ we
minimize energy with a fixed penalty for each new site. This
gives a comparison set $Y$ satisfying both conditions, at the
cost of changing $O(\Delta(X))$ sites. Packing in $Y$ and Euler's
formula then bound the number of edges lost from $X$.

Even a few lost edges could carry most of the squared error.
We test many empty caps at once in a Vandermonde determinant
and bound the crowding along their rims. Ranking the incident
edges by length turns these estimates into \eqref{eq:tails}.
Together with the angle estimate, this controls the second
moments in Theorem~\ref{thm:compare}.
Their role in Corollary~\ref{cor:count} is to turn charge into a
count of distinct sites. When $\Delta(X)=O(R)$, combining
\eqref{eq:compare} with the upper bound in \eqref{eq:main}
gives $\Ssum=O(R)$. The product estimate then forces order $R$
defects in each fixed patch. Localizing with a smooth cutoff,
we find that the total variation of the charge is of order $R$
while its signed sum is only $O(\sqrt R)$. By Cauchy--Schwarz,
each sign must occur at a number of sites comparable to $R$.

\smallskip
\noindent\textit{Upper bound.}
To match the orientations of neighboring lattice patches,
we transport frames down a dyadic tree (Section~\ref{sec:atlas}).
Consider neighboring charts whose paths separate at angular
scale $s$. Transported to a common point along the interface,
their frames differ by $O(s^2)$. Over a segment of length comparable
to $s^{-2}$ on the enlarged sphere, a lattice translation then
keeps the mismatch bounded. To preserve area in joining the charts,
we switch between two such lifts, normalizing their generating
functions at opposite ends of the segment. There are $O(Rs)$ segments at this scale, each costing
$O(1+|\log s|)$ to join. The total is
\[
                \sum_{s\ \mathrm{dyadic},\ s\le1}Rs(1+|\log s|)=O(R).
\]
Each complete hexagon pulls back to a region of area one.
The uncovered regions have total area $O(R)$, but their individual
areas need not be integers. In Section~\ref{sec:fill} we round
cumulative areas so that each rounding error transfers mass
between two consecutive regions. On a fine grid of area values, we choose the sign
of each dipole so that its interaction with the preceding dipoles
in a discrete quadratic form is nonpositive.
This controls their contribution to the error in Poisson's
equation. On the complete cells, hexagonal symmetry and preservation
of area cancel the first variation of the trial functional
(Section~\ref{sec:up}).

\smallskip
\noindent\textit{Order of proof.}
With Theorem~\ref{thm:sector} as input, the proof of the lower
bound in \eqref{eq:main} ends in Section~\ref{sub:replacements}.
In Section~\ref{sub:transfer} we prove Theorem~\ref{thm:compare}
using this lower bound. Only the deduction of the local counts
there needs the upper bound from Section~\ref{sub:sumcells}. The construction
(Sections~\ref{sec:atlas}--\ref{sec:up} and Appendix~\ref{sec:bits})
is independent of the sector inequality. We prove that inequality
in Sections~\ref{sec:rays}--\ref{sec:scalar} and Appendix~\ref{sec:bounds}
and apply it to flat tori in Section~\ref{sec:periodic}.
Appendix~\ref{sec:normalization} evaluates the lattice constant
common to both bounds.

\subsection{Relation to previous work}
We give analytic proofs of the geometric and energy estimates
used below. In particular, the three-term expansion $E_N^*=B_N+o(N)$ follows from Theorem~\ref{thm:main}.

\smallskip
\noindent\textit{The energy expansion.}
B\'etermin and Sandier \cite[Theorem~1.5]{BS} proved the existence
of the linear coefficient and related it to the minimum of the
planar renormalized energy of Sandier and Serfaty \cite{SS}.
The planar comparison in \cite[Theorem~1.1 and Corollary~1.3]{OAI}
identifies the coefficient as $\BHS/2$ in our convention. For
a planar approach via Gaussian Fourier bounds and heat kernels
see \cite{Universal}. Kitamura \cite[Theorem~1.3]{Kitamura}
uses sharp Gaussian minorants and lattice patches to derive
logarithmic energy expansions in dimensions $2$, $8$ and $24$.

Cheng \cite[Appendix~B.2, (B.6)]{Cheng} gives an unconditional
$O(N^{2/3})$ upper bound for the remainder at every cardinality.
Under a locality assumption Kabra et al.~\cite{Kabra} attain this
order in linear time using latitude rings. Our construction uses
only the value of the triangular lattice energy and assumes
neither locality nor lattice optimality. Its time bound is far
from linear.

\smallskip
\noindent\textit{The sector comparison.}
We adopt the dual viewpoint, the two trace conditions and the
ray representation of the triangular Green function from
\cite[Sections~4--8]{OAI}. We derive the dual identity \eqref{eq:square}, the sixfold expansion
\eqref{eq:green} and the lattice constant (Lemma~\ref{lem:constant})
here. The radial penalty needed for minimizers on the sphere
can also be recovered from the interval bounds in that work,
as explained at the end of Section~\ref{sec:scalar}.

We continue the ray data differently beyond the hexagonal edge.
A conservation law reduces the first variation to boundary data,
and a total derivative allows comparison with the regular stress
across a cutoff. This gives an analytic proof of
Theorem~\ref{thm:sector} with explicit radial and angular penalties.
The proof of \eqref{eq:main} uses neither periodic minimality
nor a passage to infinite systems.

Muratov and Simon \cite[Theorems~2.4 and~2.10]{MS} give a
computer-assisted approach to periodic minimality and rigidity.
Their geometric estimate assumes separation of the sites and
their periodic copies. For configurations of unit density on
arbitrary flat tori, Theorem~\ref{thm:torus} controls the sum of squared deviations
of angles and supporting-line distances over all Voronoi sectors.
The constant is uniform in the shape of the torus. The distances
are untruncated and we impose no separation or covering bound.

\smallskip
\noindent\textit{Distortion and defects.}
Zhang \cite[Theorems~2--3 and Sections~4.3,~11]{Zhang} obtains local
lower bounds on charged vertices of each sign in maximum-cardinality
packings and meshes associated with short-range models.
Zhang uses the rotation of an equilateral development to build a
flow pairing charges. We average the circulation of a smoothed
direction over translated circles. Our product estimate
(Theorem~\ref{thm:geom}) involves squared edge-length errors and
allows arbitrarily close sites. For fixed patches the geometric
argument only requires a sufficiently small covering radius on
the unit sphere, independent of the lattice spacing.

For local hexagonal geometry of elliptic Fekete sets see Goel
\cite[Corollary~1.2 and Remark~1.3(c)]{Goel}. Let $D_N$ count
nonhexagons and put $\Delta_N=2(E(X)-E_N^*)/N$ in Cheng's
ordered-pair convention. Under the hypotheses of
\cite[Section~7.4 and Corollary~B.1]{Cheng} on sharp Gaussian
minorants at all scales and a uniform quadratic margin for
scales in $[1,2]$, Cheng obtains $D_N/N\le C(\sqrt{\Delta_N}+N^{-1/6})$. By
\eqref{eq:compare} and our upper bound, for three-dimensional hulls
\[
       D_N\le\defect_2(X)\le C\big(N\Delta_N+\sqrt N\big).
\]
For minimizers these bounds give $O(N^{5/6})$ and $O(\sqrt N)$,
respectively. By \eqref{eq:patch7} the latter order is sharp on
every fixed patch.

\section{Curvature, edge lengths and defects}\label{sec:geom}

Here $R$ is independent of the number of sites. Put $\delta=R^{-1}$
and keep $d_R(x,y)=R|x-y|$. We count defects in one patch and
measure edge errors in a surrounding patch. The covering threshold
depends only on the patches, allowing holes much larger than $\delta$.

\begin{theorem}\label{thm:geom}
Fix $a_0>0$ and nonempty open sets $W,V$ with
$\overline W\subseteq V\subseteq\Sphere$. Let $X=\{x_i\}\subset\Sphere$
be a finite set with chordal covering radius
\[
 \eta=\covrad(X)\le \min\{1/20,\tfrac14
   \operatorname{dist}(\overline W,\Sphere\setminus V)\},
\]
where the distance to the empty set is infinite.
Triangulate the facets of $\conv X$ without adding vertices.
Write $d_i$ for the degree in the triangulation and put
\[
 e_{ij}=d_R(x_i,x_j)-a_0,\qquad
 \Ssum_V=\sum_{\substack{ij\in\ee\\x_i,x_j\in V}}e_{ij}^2,\qquad
 Z_W=\#\{i:x_i\in W,\ d_i\ne6\}.
\]
Then for all sufficiently large $R$,
\begin{equation}\label{geom:local}
          (1+Z_W)\Ssum_V\ge cR^2,\qquad \Ssum_V\ge cR .
\end{equation}
The constants and threshold depend only on $a_0,W,V$.
We allow $W=V=\Sphere$.
\end{theorem}

Each defect forces a local error, giving $Z_W\lesssim\Ssum_V$.
Conversely, few defects leave room for wide annuli free of cone
points. Comparing the rotation of the mesh with spherical parallel
transport along the central circles gives the product bound. Together the two bounds imply the
second inequality.

\subsection{The cost of a defect}
For every $u\in\Sphere$, $\max_i u\cdot x_i\ge 1-\eta^2/2$.
Thus the origin lies inside the hull. A facet with outward unit
normal $n$ has height $h\ge 1-\eta^2/2$. The entire radial
projection of the facet, including its vertices, lies within
chordal distance $\eta$ of $n$, since $n\cdot x\ge h$ on that image. Hence every
facet whose radial image meets $W$ has all its vertices in $V$.

Write $q_i=6-d_i$ and let $A_i$ be the area of the spherical
Voronoi cell of $x_i$. If $\alpha_{T,i}$ is the angle at $x_i$ in
the flat triangle $T$, then
\begin{equation}\label{geom:defect}
 \tfrac\pi3 q_i-A_i=\sum_{T\ni i}(\alpha_{T,i}-\pi/3).
\end{equation}
Indeed, the Voronoi cell is the spherical section of the normal
cone at $x_i$. At each incident facet normal the cell angle
is supplementary to the facet angle at $x_i$ by polarity.
The spherical polygon area formula gives
$A_i=2\pi-\sum_{T\ni i}\alpha_{T,i}$, since triangulation merely
subdivides the facet angles.

Put $E_T^2=\sum_{ij\subset T}e_{ij}^2$. Call a triangle good if
$E_T$ is below a sufficiently small fixed threshold. We have
$|\alpha_{T,i}-\pi/3|\le CE_T$ by the cosine law on good triangles
and boundedness of the angles on the others. Each cell lies within
$\eta$ of its site, so $A_i\le\pi\eta^2\le\pi/400$.
For $q_i\ne0$ we obtain
\[
 c|q_i|^2\le|\tfrac\pi3q_i-A_i|^2
        \le C d_i\sum_{T\ni i} E_T^2 .
\]
Dividing by $|q_i|$ and using $d_i\le7|q_i|$ bounds the absolute
charge by the sum of squared errors on the incident triangles.

To include the original degrees $d_i^0$ we must also count added
diagonals. The vertices
of each facet lie on the circle cut out by its supporting plane.
Across a diagonal the opposite angles therefore sum to $\pi$,
so at least one incident triangle is bad. Each bad triangle
accounts for at most three diagonals. Summing gives
\begin{equation}\label{geom:count}
 Z_W\le\sum_{x_i\in W}\big(|q_i|+|6-d_i^0|\big)\le C\Ssum_V .
\end{equation}
All triangles counted have their vertices in $V$, and each edge
occurs in only two triangles.

\subsection{The equilateral surface}
We use the equilateral replacement and piecewise affine map
of Zhang \cite[Section~4.3]{Zhang}. Here triangles can be arbitrarily
thin, so we measure distortion quadratically near rotations and
linearly for large gradients.

Replace each triangle by an equilateral one of side $a_0\delta$,
keeping the adjacencies. The new surface is flat except at vertices
of degree different from six, where the cone angle is $d_i\pi/3$.
Project the sphere radially onto the hull, then map each triangle
affinely to its equilateral copy. The maps agree on common edges
and give a homeomorphism onto the new surface.

Fix a stereographic disk $W_0$ compactly contained in $W$. We
identify it with its coordinate image and write
\[
 g=\lambda^2|\dd z|^2,\qquad
 \lambda=2/(1+|z|^2),\qquad \ell=\log\lambda,\qquad
 \Delta\ell=-\lambda^2 .
\]
On any disk in $W_0$ avoiding the cone points, unfold this
surface into the plane. Place one triangle with a horizontal edge
and continue across edges, preserving orientation. A circuit about
a vertex of degree six returns to the original placement, so the
development $f$ is well defined on the disk. It preserves orientation
almost everywhere but need not be injective. For each fixed mesh,
finiteness and continuity across edges make $f$ Lipschitz on
compactly contained subdisks. We need no uniform Lipschitz bound.

On a connected overlap, two developments differ by a translation
and a rotation through a multiple of $\pi/3$, since all edges
have directions in $(\pi/3)\Z$.

Thus the distance of $Df$ from an isometry is well defined
even where there is no global development. Using planar measure, put
\[
 d(z)=\operatorname{dist}(Df(z),\lambda(z)SO(2)),\qquad
 m(z)=\min\{d(z)^2,d(z)\},\qquad \mathcal M=\int_{W_0}m .
\]
The linear growth of $m$ for large $d$ allows arbitrarily thin
triangles. We claim
\begin{equation}\label{geom:mass}
                  \mathcal M\le C\delta^2(\Ssum_V+\delta^2).
\end{equation}
Projection to a face with unit normal $n$ and height $h$ is
$x\mapsto hx/(n\cdot x)$. Both this map and its inverse are
uniformly Lipschitz on the corresponding triangles since $h\ge
1-\eta^2/2$. On a good triangle, the edges are $O(\delta)$ and
the angles stay away from $0$ and $\pi$. Its circumcircle is the
circle cut out by the face plane, so $\sqrt{1-h^2}=O(\delta)$.
Hence $h=1-O(\delta^2)$ and the tangential component of $n$
is $O(\delta)$ throughout the spherical triangle. With $u=n\cdot x$, the squared length
of the projected tangent vector $v$ is
$(h/u)^2(|v|^2+(n\cdot v)^2/u^2)$. Thus the singular values
$h/u$ and $h/u^2$ are both $1+O(\delta^2)$. The Gram matrix
of two edge vectors, divided by $\delta^2$, differs from its
equilateral counterpart by $O(E_T)$. Thus $d\le C(E_T+\delta^2)$.
Each good triangle has coordinate area $O(\delta^2)$ in $W_0$,
and their total area there is at most $|W_0|$. Thus the integral
of $d^2$ over them is at most $C\delta^2\Ssum_V+C\delta^4$,
independently of the number of triangles.

On a bad triangle $T$ the affine map $A:T\to T_{\rm eq}$ to the
equilateral copy can stretch arbitrarily in the thin direction.
The area factor compensates for this stretch. Indeed, in dimension
two the singular values give
\[
 |T|\,\|DA\|=|T_{\rm eq}|\,\|(DA)^{-1}\|
 \lesssim \delta^2(1+E_T),
\]
since the inverse maps two equilateral edges of length $a_0\delta$
to edges of length $O(\delta(1+E_T))$. Also
$|T|\lesssim\delta^2(1+E_T)^2$. The bi-Lipschitz projection
thus bounds the integral of $d$ over the spherical triangle
by $C\delta^2 E_T^2$, even for arbitrarily thin triangles.
Every triangle meeting $W_0$
has its vertices in $V$, so summing proves \eqref{geom:mass}.

\subsection{Reading a direction from a local average}
Averaging rotations can give zero. For a gradient close to
rotations, however, the image of a suitable circle has nearly
the largest possible signed area for its length. Its first
Fourier coefficient then gives a direction that survives
smoothing.

Fix a smooth radial probability density $\psi$ supported in $B_{1/2}$,
where $B_s=B_s(0)\subset\R^2$. Write
$\partial=(\partial_x-i\partial_y)/2$ and
$\bar\partial=(\partial_x+i\partial_y)/2$.

\begin{lemma}\label{lem:direction}
Let $f:B_2\to\C$ be Lipschitz with $\det Df\ge0$ almost everywhere.
Put $d_0=\operatorname{dist}(Df,SO(2))$ and $\eta=\int_{B_2}d_0$.
For $\eta$ sufficiently small,
\[
 \operatorname{dist}\big(D(\psi*f)(0),SO(2)\big)
                      +|D^2(\psi*f)(0)|\le C_\psi\eta .
\]
\end{lemma}
\begin{proof}
On almost every circle, the speed of
$p(\theta)=f(te^{i\theta})/t$ is at most $1+Cd_0(te^{i\theta})$
almost everywhere. Choose $1<t<2$ by polar integration so that
$\int_0^{2\pi}(|p'|-1)_+\,\dd\theta\le C\eta$.
Since $\det Df\ge1-Cd_0$ by nonnegativity and smoothness near rotations,
Green's formula gives, with brackets denoting angular averages,
\[
 \langle p\times p'\rangle
 =\frac{1}{\pi t^2}\int_{B_t}\det Df\ge1-C\eta,
 \qquad p\times p'=\operatorname{Im}(\bar p p').
\]
To control the speed without changing the signed area,
reparametrize $p=q\circ\sigma$ by setting
\[
 L=\langle\max\{1,|p'|\}\rangle,\qquad
 \sigma'=\max\{1,|p'|\}/L,\qquad \sigma(0)=0 .
\]
Then $L\le1+C\eta$, $\sigma(2\pi)=2\pi$ and
$\|\sigma-\mathrm{id}\|_\infty\le\int|\sigma'-1|\le C\eta$.
Thus $|q'|\le L$ and $\|p-q\|_\infty\le C\eta$. The signed area
is unchanged. The periodic Wirtinger inequality applied to
$h=e^{-i\theta}q$, whose mean is the first Fourier coefficient $q_1$,
gives
\[
 2(1-C\eta)\le 2\langle q\times q'\rangle
 =\langle |q'|^2+|h|^2-|h'|^2\rangle\le L^2+|q_1|^2.
\]
Thus $|p_1|\ge |q_1|-C\eta\ge1-C\eta$. By the divergence theorem
$p_1=(\pi t^2)^{-1}\int_{B_t}\partial f$. Rotate the target so
this mean is positive.

Write $\partial f=X+iY$. Since $|\partial f|\le1+Cd_0$ and
$|\bar\partial f|\le Cd_0$, we have $\int_{B_t}(X-1)_+\le C\eta$. The mean bound controls
the negative part as well, so
$\|X-1\|_1+\|\bar\partial f\|_1\le C\eta$ on $B_t$.
Hence $1-C_\psi\eta\le |(\psi*\partial f)(0)|\le1+C_\psi\eta$.
For second derivatives we need only the distributional identity
$i\bar\partial Y=\partial(\bar\partial f)-\bar\partial(X-1)$.
Since $Y$ is real this gives both components of $\nabla Y$.
Moving derivatives onto $\psi$ proves the asserted bounds.
\end{proof}

\subsection{The rotation on a circle}
Fix a disk $W_1$ compactly contained in $W_0$ and denote the cone
points in $W_0$ by $\mathcal Z$. We apply the lemma at scale $r$
away from cone points and regions of high mean distortion.
For fixed small $\varepsilon>0$ and all small $r>0$ put
\[
 e_x=\int_{B_{2r}(x)}m,\qquad
 \Omega=\{x\in W_1:\operatorname{dist}(x,\mathcal Z)>4r,\
                       e_x<\varepsilon^2r^2\}.
\]
For $x\in\Omega$ use a single development on $B_{3r}(x)$ to define,
on $B_r(x)$,
\[
 \psi_r(z)=r^{-2}\psi(z/r),\qquad
 a=\partial(\psi_r*f),\qquad b=\bar\partial(\psi_r*f).
\]
In this section $a,b$ denote only these local derivatives.
Apply Lemma~\ref{lem:direction} to $f(x+r\,\cdot)/(r\lambda(x))$.
The variation of $\lambda$ contributes $O(r)$ to $\eta$.
On $\{d\le1\}$ use Cauchy--Schwarz, and on $\{d>1\}$ use $d=m$.
Thus $\eta\le C(r+\sqrt{e_x}/r+e_x/r^2)$, and
\[
 \big||a(x)|-\lambda(x)\big|+|b(x)|+r(|\nabla a(x)|+|\nabla b(x)|)
                          \le C(r+\sqrt{e_x}/r).
\]
Thus $|a(x)|\ge c>0$ on $\Omega$ for small $\varepsilon,r$.
At a point with two such developments the convolution disk lies
in their overlap. Differentiation removes the translation, so
$a,b$ change by the same constant sixth root of unity.

Write $\theta=\arg a$ locally. Then $e^{6i\theta}$, $\nabla\theta$,
$w=\log(|a|/\lambda)$ and $H=b/a$ are single valued on $\Omega$.
Since $\int_{W_1}e_x\,\dd x\le C r^2\mathcal M$, we have
\begin{equation}\label{geom:average}
 \int_\Omega\big(w^2+|H|^2+r^2(|\nabla a|^2+|\nabla b|^2)\big)\le C P_r,
                  \qquad P_r=r^2+\mathcal M .
\end{equation}

To isolate the rotation due to the spherical metric, suppose
formally that $f$ were an isometry. It would then be holomorphic,
hence unchanged by
radial averaging. The Cauchy--Riemann equations for
$\log a=\ell+i\theta$ would give $\nabla\theta=J\nabla\ell$,
where $J(v_1,v_2)=(-v_2,v_1)$. Measure the discrepancy by
$\omega=\nabla\theta-J\nabla\ell$. The identity
$\bar\partial a=\partial b=\partial(Ha)$ gives
\begin{equation}\label{geom:connection}
 i(\omega_1+i\omega_2)=2\bar\partial(\ell+i\theta)
 =2\left(\partial H-\bar\partial w+H\frac{\partial a}{a}\right).
\end{equation}
We will use this identity to bound the circulation from above
in absolute value. Winding gives a bound in the other direction. For any disk $D'\subset W_1$
whose boundary lies in $\Omega$, the counterclockwise unit tangent
$\tau$ satisfies
\begin{equation}\label{geom:period}
 \oint_{\partial D'}\omega\cdot\tau\,\dd s
          \in(\pi/3)\Z+\int_{D'}\lambda^2 .
\end{equation}
The integer multiplying $\pi/3$ is the winding number of
$e^{6i\theta}$ on the circle. The area term follows from
Stokes' theorem applied to $J\nabla\ell$ and $\Delta\ell=-\lambda^2$.
Only $\ell$ is needed in the interior, so the disk may contain
cone points.

\subsection{Averaging over translated circles}
We claim that for every small $r$,
\begin{equation}\label{geom:scale}
                    r(1+Z_W)+\mathcal M/r\ge c .
\end{equation}
Keep the circle radius fixed as the smoothing radius shrinks.
Choose disks $U$ and $D=B_s$ with $\overline U+\overline D$
compactly contained in $W_1$, so small that each $y+D$,
$y\in U$, has spherical area in $[c_0,\pi/3-c_0]$ for some $c_0>0$.
By \eqref{geom:period}, any such circle in $\Omega$ has absolute
circulation at least $c_0$, regardless of the cone points inside.

Let $A_y$ be the closed $10r$-neighborhood of $\partial(y+D)$.
Keep a center $y\in U$ if
\[
 \#(\mathcal Z\cap A_y)+r^{-2}\int_{A_y}m < \varepsilon^2 .
\]
Each point belongs to $A_y$ for a set of centers of area $O(r)$
(Figure~\ref{fig:goodcircles}). By Fubini the discarded area is
$O_\varepsilon(rZ_W+\mathcal M/r)$. For every retained center
the closed $r$-neighborhood of the circle lies in $\Omega$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\fill[even odd rule,deep!13] (0,0) circle (1.57) (0,0) circle (.77);
\draw[deep!60] (0,0) circle (1.57) (0,0) circle (.77);
\draw[sea,thick,->] (20:1.17) arc (20:355:1.17);
\draw[sea,thick] (-5:1.17) arc (-5:20:1.17);
\fill (0,0) circle (1.25pt) node[below] {$y$};
\foreach \x/\y in {-.48/.22,.25/.49,1.76/-.46,-1.78/-.18}{
 \filldraw[fill=deep!10,draw=deep!65] (\x,\y) circle (.16);
 \fill[deep] (\x,\y) circle (1.2pt);
}
\node[right,deep,inner sep=1pt] at (.41,.49) {$z$};
\node[sea] at (1.76,.85) {$\partial(y+D)$};
\end{scope}
\begin{scope}[xshift=6.2cm]
\fill[even odd rule,deep!13] (0,0) circle (1.57) (0,0) circle (.77);
\draw[deep!60] (0,0) circle (1.57) (0,0) circle (.77);
\draw[dashed,deep] (0,0) circle (1.17);
\fill (0,0) circle (1.25pt) node[below] {$z$};
\draw[sea,thick,<->] (.77,0)--(1.57,0);
\draw[sea] (1.17,0)--(1.8,.56) node[right] {$20r$};
\fill[sea] (-.32,-.59) circle (1.45pt) node[above left,inner sep=1pt] {$y$};
\end{scope}
\end{tikzpicture}
\caption{Left, a circle and its annulus $A_y$. Cone points can
lie on either side. Right, the centers $y$ for which $z\in A_y$
form an annulus of width $20r$.}
\label{fig:goodcircles}
\end{figure}

To estimate all the retained circulations at once, take
$\chi=\psi_{r/2}*\mathbf1_{\{\operatorname{dist}(\cdot,\Omega^c)>r/2\}}$.
It is compactly supported in $\Omega$, equals one near each
retained circle and satisfies $|\nabla\chi|\le C/r$. For
$u=\chi w$ or $\chi H$, extended by zero, \eqref{geom:average} and
$|a|\ge c$ give
\[
        \|u\|_2+r\|\nabla u\|_2\le C\sqrt{P_r}.
\]
On the retained circles we may therefore use \eqref{geom:connection}
with $\partial(\chi H)$, $\bar\partial(\chi w)$ and
$\chi H\,\partial a/a$ on the right. By Fubini and
Cauchy--Schwarz the last term contributes at most $CP_r/r$
in $L^1(\dd y)$ after integration around the circles.

For the derivative terms, the cutoff lets us use Green's formula
on the whole disk, even when it contains cone points. For each
real component of $u$ we have
$\oint_{\partial(y+D)}\partial_j u\,\tau\,\dd s
=J\int_{y+D}\nabla\partial_j u\,\dd x$.
Since $D=-D$, these integrals are components, up to sign, of
$D^2\mathbf1_D*u$ at $y$. With $t=|\xi|$ we have
\[
 \widehat{\mathbf1_D}(\xi)
 =2\int_{-s}^s e^{-itx}\sqrt{s^2-x^2}\,\dd x=O((1+t)^{-3/2}).
\]
For large $t$ the end intervals of length $1/t$ cost $O(t^{-3/2})$.
Integrate twice by parts on the rest, where the endpoint values
are $O(t^{-1/2})$ and the endpoint derivatives and $L^1$ norm of
the second derivative are $O(t^{1/2})$. Thus by Plancherel
\[
 \|D^2\mathbf1_D*u\|_2^2
 \lesssim \int_{\R^2}|\xi|\,|\widehat u(\xi)|^2\,\dd\xi
 \lesssim \|u\|_2\|\nabla u\|_2\lesssim P_r/r .
\]
Integrate the absolute circulation over retained centers using
Cauchy--Schwarz. Adding $c_0$ times the
discarded area gives
\[
 c_0|U|\lesssim \sqrt{P_r/r}+P_r/r+rZ_W+\mathcal M/r .
\]
Since $P_r/r=r+\mathcal M/r$, this proves \eqref{geom:scale}.
Taking $r=c'/(1+Z_W)$ with $c'$
small gives $(1+Z_W)\mathcal M\ge c''$. By \eqref{geom:mass},
\[
             (1+Z_W)(\Ssum_V+\delta^2)\ge cR^2 .
\]
If $\Ssum_V<1$, then \eqref{geom:count} bounds $Z_W$ by a constant,
which is impossible for large $R$. Absorbing $\delta^2$ and using
\eqref{geom:count} once more proves Theorem~\ref{thm:geom}.
\hfill$\square$

\section{From planar sectors to the sphere}\label{sec:sphere}

Return to $R=\sqrt{N/(4\pi)}$. A planar inequality controls edge
errors under separation and covering assumptions. Minimizers
satisfy both, giving the lower bound in Theorem~\ref{thm:main}.
Each original hull edge gives two sectors, one in each of the
adjacent Voronoi cells. The radial penalties control the original
edges, and the deficit in the number of sectors controls the
added diagonals. For arbitrary configurations
we first minimize energy with a penalty for each new site. To
transfer the resulting estimate back we must control even the
longest edges lost in the process.

\subsection{The planar sector inequality}
Join a site to the vertices of its projected Voronoi cell. Each
resulting triangle is a sector, given in polar coordinates about
the site by
\begin{equation}\label{eq:sector}
 T=\{(r,\varphi):-\alpha<\varphi<\beta,\ 0<r<t(\varphi)\},
 \qquad t(\varphi)=d\sec\varphi .
\end{equation}
Here $|\alpha|,|\beta|<\pi/2$ and $\theta=\alpha+\beta>0$.
Write
$D_T=(\alpha-\pi/6)^2+(\beta-\pi/6)^2$.
The base lies on the line of first coordinate $d$. One endpoint
parameter can be negative, as in Figure~\ref{fig:two}.

The test potential will depend only on distance from the site
and the length of the ray inside the sector. For a ray function $H(r,t)$ write
$H_T(r,\varphi)=H(r,t(\varphi))$, and set
\begin{equation}\label{eq:dual}
 J(T)=-2\pi\int_T H_T\,\dd A
      -\frac12\lim_{\epsilon\downarrow0}
        \left(\int_{T\cap\{r>\epsilon\}}|\nabla H_T|^2\,\dd A
                          +\theta\log\epsilon\right).
\end{equation}
Write $B=1/3$, $\sigma=1/24$, $R_0=p\sqrt{1+B}$, and
\[
 b=p/2<\frac1{2\sqrt\pi},\qquad
 \Wt=\pi\big(\BHS-\tfrac12\log(4\pi)\big).
\]
The strict inequality $2b<1/\sqrt\pi$ will give a uniform energy
gain when we move a site with a neighbor closer than $2b$ in $d_R$.

\begin{theorem}[Sector inequality]\label{thm:sector}
Set $c_{\rm ang}=\sigma^2/3600=\tfrac{1}{2\,073\,600}$.
There are constants $K<0$, $\lambda,\mu\in\R$ and a single
function $H(r,t)$ on
$0<r\le t$, $t\ge b$, with
\begin{equation}\label{eq:balance}
                    6K+\lambda+2\pi\mu=\Wt ,
\end{equation}
such that, for every sector \eqref{eq:sector} with $d\ge b$,
\begin{equation}\label{eq:sectorbound}
 J(T)\ge K+\lambda |T|+\mu\theta+
 \frac1{400}\min\left\{\left(\frac{d^2}{p^2}-1\right)^2,\sigma^2\right\}
 +c_{\rm ang}D_T .
\end{equation}
Equality holds for $d=p$ and $\alpha=\beta=\pi/6$.
The function $H$ is locally Lipschitz away from $r=0$. For $t\le D$
the estimates
\begin{equation}\label{eq:sing}
 H_T=-\log r+O_D(r^2),\qquad
 \nabla H_T=-\eR/r+O_D(r)
\end{equation}
hold uniformly, with the gradient interpreted almost everywhere.
\end{theorem}

We defer the proof to Sections~\ref{sec:rays}--\ref{sec:scalar} and Appendix~\ref{sec:bounds}.
On bounded sectors the truncated penalty controls a full square.
For $D\ge p$ and $b\le d\le D$, the radial penalty in
\eqref{eq:sectorbound} is at least
\begin{equation}\label{eq:penalty}
                  \frac{\sigma^2}{400D^2}(d-p)^2.
\end{equation}
Indeed, $|d^2/p^2-1|\ge |d-p|/p$ and $|d-p|\le D$.
When we sum over the sphere, the areas and angles have fixed
totals up to projection errors. There are at most $6N-12$ sectors,
so $K<0$ pays for missing edges. The radial penalty controls the
lengths of the remaining edges. We will use the angular penalty
in Section~\ref{sec:periodic}.

\subsection{The energy identity}
Let $y_i=Rx_i$ on $S_R^2=R\Sphere$, with its standard metric $g$.
The mean of $-\log |x-x_i|$ on $\Sphere$ is
$w=\tfrac12-\log 2$, since $|x-x_i|^2$ is uniform on $[0,4]$ under
normalized area. Define the mean-zero potential
\[
 u(y)=-\sum_i\log|y/R-x_i|-Nw .
\]
At geodesic distance $s$ from a pole the individual kernel is
$-\log(2\sin(s/(2R)))$. Applying the radial Laplacian gives
$1/(2R^2)$ off the pole. Thus
\begin{align}
 -\Delta_g u&=2\pi\left(\sum_i\delta_{y_i}-1\right),\notag\\
 u&=-\log s+c_i+O(s),\qquad
 c_i=\log R-\sum_{j\ne i}\log|x_i-x_j|-Nw
 \quad\text{near }y_i .\label{eq:reg}
\end{align}
The constant density is relative to $\dd A_g$.

Let $\Omega_\epsilon$ be the complement of the geodesic
$\epsilon$-disks about the poles. At fixed $X$, the outward
normal derivative on $\partial\Omega_\epsilon$ is
$\partial_\nu u=1/\epsilon+O(1)$. Integration by parts gives
\begin{align}
 \W_g(u)&=\lim_{\epsilon\downarrow0}
   \left(\tfrac12\int_{\Omega_\epsilon}|\nabla_g u|^2\,\dd A_g
                     +\pi N\log\epsilon\right)\notag\\
      &=\pi\sum_i c_i=\pi\big(2E(X)+N\log R-N^2w\big),\label{eq:energy}\\
 \W_g(u)-N\Wt&=2\pi\big(E(X)-B_N\big).\label{eq:convert}
\end{align}
The last equality uses $\log R=\tfrac12\log N-\tfrac12\log(4\pi)$.

We compare the exact potential with a test potential having
the same singularities. Suppose $V$ is locally Lipschitz off the poles, with
$V=-\log s+O(s^2)$ and $\nabla_g V=-\mathbf e_s/s+O(s)$ near
each pole. The kernel in \eqref{eq:reg} gives
$\nabla_g u=-\mathbf e_s/s+O(1)$, so $\nabla_g(u-V)$ is bounded
near the poles and belongs to $L^2(S_R^2)$. Since $V$ has zero
regular part there, integration by parts yields
\[
 \int_{\Omega_\epsilon}\nabla_g u\cdot\nabla_g V\,\dd A_g
       =-2\pi\int_{S_R^2} V\,\dd A_g-2\pi N\log\epsilon+o(1).
\]
As $|\nabla_g V|^2=s^{-2}+O(1)$ near each pole, we may define
\[
 \int^{\ren}|\nabla_g V|^2\,\dd A_g
 :=\lim_{\epsilon\downarrow0}\left(
 \int_{\Omega_\epsilon}|\nabla_g V|^2\,\dd A_g+2\pi N\log\epsilon\right).
\]
Completing the square in \eqref{eq:energy} now gives
\begin{equation}\label{eq:square}
 \W_g(u)=-2\pi\int V\,\dd A_g
    -\tfrac12\int^{\ren}|\nabla_g V|^2\,\dd A_g
    +\tfrac12\int|\nabla_g(u-V)|^2\,\dd A_g .
\end{equation}
Dropping the last term gives the spherical analogue of
\eqref{eq:dual}. Since we integrate by parts only on $u$, the
normal derivatives of $V$ need not match across cell interfaces.

\subsection{Projection and gluing}
Assume $R\covrad(X)\le L$ and $R\separation(X)\ge2b$.
Each Voronoi cell on $S_R^2$ lies in a geodesic disk of bounded
radius about its site. Central projection onto the tangent plane
there takes great circles to lines and $s$ to $r=R\tan(s/R)$,
preserving angles at the site. For large $R$ the projected cell
is a convex polygon of radius at most $D=D(L)\ge p$.
If two neighboring sites subtend a central angle $\omega$, their
bisector projects to a line at distance
\[
 d=R\tan(\omega/2)\ge R\sin(\omega/2)=\tfrac12 R|x_i-x_j|\ge b .
\]
The foot of the perpendicular may lie outside the edge.

Pull back $H_T$ on each projected sector to define $V$. Its
traces agree on both kinds of interface. On a radial segment the
two sectors use the same endpoint radius $t$. On a cell edge
equidistance gives the same $r$ for both sites, and both traces
are $H(r,r)$. This also covers vertices. Hence $V$ is locally
Lipschitz off the sites, with the sector gradients as weak gradient.
The expansions required in \eqref{eq:square} follow from
\eqref{eq:sing} and $r=s+O(s^3/R^2)$.

Writing $v=1+r^2/R^2$, the metric and its area element are
\[
 \dd s_g^2=v^{-2}\dd r^2+r^2v^{-1}\dd\varphi^2,\qquad
 \dd A_g=v^{-3/2}r\,\dd r\,\dd\varphi .
\]
The radial and angular Dirichlet terms thus acquire factors
$v^{1/2}$ and $v^{-1/2}$. Denote the contribution of the spherical
sector $T_g$ to the first two terms of \eqref{eq:square} by
$J_g(T_g)$, with the counterterm in \eqref{eq:dual}. The cutoff
change contributes no constant since
$\log(R\tan(\epsilon/R))-\log\epsilon\to0$. Uniformly in the
shape of $T$,
\begin{equation}\label{eq:metric}
 \left|J_g(T_g)-J(T)\right|
 \le \frac{C_D}{R^2}\int_T r^2\big(|H_T|+|\nabla H_T|^2\big)\,\dd A
 \le \frac{C'_D}{R^2}.
\end{equation}
The factor $r^2$ removes the pole, and $\big||T_g|-|T|\big|\le C_D/R^2$ as
well. This estimate is unaffected by jumps in first derivatives of
the ray function.

\medskip
\noindent\textit{Summing the projected sectors.}
Each $x_i$ is an exposed vertex by tangency, so Euler's
formula gives $3N-6$ triangulation edges. The Voronoi cells are
spherical sections of the normal cones. Thus the $M=\#\ee_0$
original edges correspond to the positive-length Voronoi edges
and give $2M$ spherical sectors of total area $N$ and total angle
$2\pi N$. Projection preserves these angles and changes the total
area to $N+O_L(M/R^2)=N+O_L(1)$.
By \eqref{eq:balance}--\eqref{eq:penalty}, \eqref{eq:square} and
\eqref{eq:metric},
\begin{equation}\label{eq:net}
 \W_g(u)-N\Wt\ge |K|(6N-2M)
             +c_L\sum_T(d_T-p)^2-C_L .
\end{equation}
Here $N/R^2=4\pi$ and $d_T$ denotes the distance to the base line.

For an original edge $ij$,
\[
 R|x_i-x_j|=\frac{2d_T}{\sqrt{1+d_T^2/R^2}}
             =2d_T+O_D(R^{-2}).
\]
Since $a=2p$, the sum of squared errors on these edges is at most
$C\sum_T(d_T-p)^2+O_L(NR^{-4})$. There are $m=3N-6-M$
added diagonals, with bounded scaled length by the covering
hypothesis. Their contribution is $O_L(m)$. The identity
$6N-2M=12+2m$ shows that the first term in \eqref{eq:net}
controls this contribution.

Combining \eqref{eq:convert} and \eqref{eq:net} gives, for each
fixed $L$ and all sufficiently large $N$ in terms of $L$,
\begin{equation}\label{eq:prepared}
 R\separation(X)\ge 2b,\quad R\covrad(X)\le L
 \quad\Longrightarrow\quad
 2\pi(E(X)-B_N)\ge c_L\Ssum(X,\ee)-C_L .
\end{equation}

\subsection{Moving a site}
To enforce separation in \eqref{eq:prepared} we need a uniform
energy gain for breaking up a close pair. This quantitative
version of Dragnev's bound \cite{Dragnev} also works on flat tori.

Fix $N-1$ sites on $S_R^2$. The energy that varies with the last
site $x$ is, up to an additive constant,
\[
 v(x)=-\sum_{j=1}^{N-1}\log|x-y_j|,\qquad
 -\Delta_g v=2\pi\left(\sum_{j=1}^{N-1}\delta_{y_j}-(1-1/N)\right).
\]
In chord radius $t$ about any fixed site the cap has area $\pi t^2$.
For later use, its boundary length and the flux of a radial
function $f$ across it are
\begin{equation}\label{eq:flux}
 2\pi t\sqrt{a_R(t)},\qquad 2\pi t a_R(t) f'(t),\qquad
 a_R(t)=1-t^2/(4R^2).
\end{equation}
Indeed $t=2R\sin(s/(2R))$ in geodesic radius $s$.
The flat formulas have $a_R=1$.

\begin{lemma}\label{lem:scale}
Let $N\ge3$ and $s_*=1/\sqrt\pi$. Every minimizer of $v$ is at
chord distance at least $t_N=[\pi(1-1/N)]^{-1/2}=2R/\sqrt{N-1}$
from each fixed site. If $x$ is within distance $q<s_*$ of one
of them, then
\begin{equation}\label{eq:gain}
 v(x)-\min v\ge\gamma_q=\int_q^{s_*}(1/t-\pi t)\,\dd t
 =\log(s_*/q)-\tfrac12(1-\pi q^2)>0
 \quad(0<q<s_*).
\end{equation}
\end{lemma}
\begin{proof}
On the cap of chord radius $t_N$ centered at $y_j$, match the
pole and background by taking a radial function $f$ with
\[
 t a_R(t) f'(t)=\pi(1-1/N)t^2-1 .
\]
By \eqref{eq:flux}, $v-f$ is superharmonic and smooth at the
center. Since $f$ is constant on the boundary, the minimum
principle gives, for $t=|x-y_j|<t_N$,
\[
 v(x)-\min v\ \ge\ f(t)-f(t_N)>0 .
\]
Here $f$ decreases strictly up to $t_N$. Small disks about any other poles can be
excised since $v-f$ tends to $+\infty$ there. Finally
$-f'(t)\ge1/t-\pi t$ up to $s_*<t_N$, proving \eqref{eq:gain}.
\end{proof}

\subsection{Simultaneous replacements and the lower bound}\label{sub:replacements}
Write $\Delta(X)=E(X)-E_N^*$. For the cap estimates below
use $d_R$ and $\dd A_R=R^2\dd A$ on $\Sphere$, where $\dd A$
is unit sphere area. Thus a cap
$B(o,t)=\{x:d_R(o,x)<t\}$ has area $\pi t^2$ for $t\le2R$.
Write
\[
 \rho_X(y)=\min_{x\in X}d_R(y,x),\qquad
 h_X=\max_y\rho_X(y)=R\covrad(X).
\]
For a minimizer a single replacement gives a covering bound
(see also \cite[Section~2.1]{Etayo}). For an arbitrary configuration,
applying such a bound separately to each hole would count the
energy gap once per hole. A single determinant lets us test many
holes simultaneously.

Set $n=N-1$. In stereographic coordinates $z$ on the unit
sphere attach to $x=x(z)$ the unit row
\[
 u_x=\frac{\big(\sqrt{\binom nj}\,z^j\big)_{j=0}^n}
               {(1+|z|^2)^{n/2}} .
\]
At infinity take the last coordinate vector. Row phases do not
affect the estimates. For a list $P$ let $U_P$ have rows $u_x$,
$x\in P$. By the chord formula
$|x(z)-x(w)|=2|z-w|/\sqrt{(1+|z|^2)(1+|w|^2)}$, the Vandermonde
identity and the binomial theorem give
\begin{equation}\label{eq:rows}
 |\det U_X|=c_N e^{-E(X)},\qquad
 |u_xu_y^*|=\left(1-\frac{d_R(x,y)^2}{4R^2}\right)^{n/2}
           \le e^{-c_0 d_R(x,y)^2},
\end{equation}
with $c_N>0$ independent of $X$ and $c_0=\pi/4$ for $N\ge2$.

For $k\le N$ test points $P$ put $M=U_PU_X^{-1}$.
For a $k$-element subset $I$ of $\{1,\ldots,N\}$, replace rows $I$
in $U_X$ by $U_P$. Right multiplication by $U_X^{-1}$ leaves
the other rows equal to coordinate vectors. Expanding along
them and using \eqref{eq:rows} gives
\begin{equation}\label{eq:minors}
             |\det M_{:,I}|\le e^{\Delta(X)}.
\end{equation}
Indeed the new configuration has energy at least $E_N^*$,
or a collision makes the determinant zero. Crucially, the
exponent is independent of the number of replacements.

\medskip
\noindent\textit{A comparison set with separation and covering bounds.}
We penalize each new site by less than the gain guaranteed by
\eqref{eq:gain}. Let $q=2b$, $\varepsilon=\gamma_q/2$ and choose an $N$-point set
$Y$ minimizing
\[
                    E(Y)+\varepsilon\#(Y\setminus X).
\]
On ordered tuples, extend $E$ by $+\infty$ at collisions and
charge $\varepsilon$ for each coordinate outside the closed set
$X$. Lower semicontinuity and compactness give a minimizer with
distinct sites. By comparison with $X$,
\begin{equation}\label{eq:changed}
 k_0:=\#(X\setminus Y)=\#(Y\setminus X),\qquad
 \varepsilon k_0\le E(X)-E(Y)\le\Delta(X).
\end{equation}
A single replacement increases the penalty by at most $\varepsilon$
and hence can lower the energy of $Y$ by at most $\varepsilon$.
Thus $R\separation(Y)\ge q$ by Lemma~\ref{lem:scale}.

The same restriction on single replacements gives the covering
bound. For every $y$ the one-row argument gives
$|(u_yU_Y^{-1})_j|\le e^\varepsilon$. Since
$(u_yU_Y^{-1})(U_Yu_y^*)=1$, the triangle inequality gives
\[
       1\le e^\varepsilon\sum_{x\in Y} e^{-c_0 d_R(x,y)^2}.
\]
For any fixed positive separation $s$, a ball of radius $t$
contains at most $C(1+t/s)^2$ sites by packing disjoint caps of
radius $s/2$ (for $R\ge s$). Summing over unit annuli, the
contribution from distances above a fixed large $L$ is less than
$e^{-\varepsilon}$. Thus $h_Y\le L$ with $L$ absolute.

\begin{proof}[Lower bound in Theorem~\ref{thm:main}]
A minimizer $X$ exists by compactness and then $Y=X$ by
\eqref{eq:changed}. Hence \eqref{eq:prepared} and
Theorem~\ref{thm:geom} with $a_0=a$, $W=V=\Sphere$ give
\[
        2\pi(E_N^*-B_N)\ge c\Ssum(X,\ee)-C\ge c'R-C .
\]
Here $\covrad(X)\le L/R$, so the geometric hypothesis holds
for all sufficiently large $N$.
\end{proof}

\subsection{A bound on local crowding}
We return to the original configuration. Since several long
edges can share an empty cap, we first bound crowding near
its rim and then estimate the empty caps themselves.

For comparisons at fixed $N$ we may use the kernel $-\log d_R$
since this changes the energy by a constant. Write $M_u^o$ for
averaging in the variable $z$ on the circle $d_R(o,z)=u$ with
uniform azimuth. If $r=d_R(o,w)$ and $0<u\le R$, then
\begin{equation}\label{eq:move}
 \begin{aligned}
 M_u^o[-\log d_R(z,w)]
 &=-\log\max\left\{r\sqrt{1-u^2/(4R^2)},\
                        u\sqrt{1-r^2/(4R^2)}\right\}\\
 &\le -\log\max\{r,u\}+\frac{u^2}{4R^2}.
 \end{aligned}
\end{equation}
Indeed, taking $o$ to the pole, the chord length is
$|r\sqrt{1-u^2/(4R^2)}-e^{i\theta}u\sqrt{1-r^2/(4R^2)}|$,
where $\theta$ is the azimuthal difference. Apply the circular
mean formula for the logarithm. This includes $r=0$ and $r=2R$
by continuity. For the inequality distinguish $r\ge u$ and $r<u$
and use $-\log(1-v)\le2v$ for $0\le v\le1/4$.

For each site let $n_i(t)$ be the number of \emph{other} sites
in the closed ball of radius $t$ about $x_i$. Define
\begin{equation}\label{eq:crowd}
 M_i=\max_{0\le t\le6h_X}\{n_i(t)-16\pi t^2\}.
\end{equation}
The maximum occurs at zero or at a distance to another site.
The range up to $6h_X$ suffices for both the sphere and the tori
of Section~\ref{sec:periodic}.

\begin{lemma}\label{lem:crowd}
For any $N$-point set on the sphere,
$(\log 2)\sum_i M_i\le2\Delta(X)$.
\end{lemma}
\begin{proof}
Choose maximizing radii $t_i$ in the original configuration.
They are at most $R/2$ since $16\pi(R/2)^2=N$. In decreasing
order of $t_i$, breaking ties arbitrarily, move each site with
$t_i>0$ once by distance $2t_i$. At each step choose a direction
with energy cost at most the circular mean for the current sites.
Logarithmic singularities are integrable, so collisions can be avoided.
By \eqref{eq:move} the mean cost is at most $4\pi t_i^2$
minus $\log 2$ for each unmoved neighbor within $t_i$.

The order of the moves ensures that every pair at original
distance at most $\max(t_i,t_j)$ contributes when its first site
moves. Each such pair occurs at most twice in the neighbor counts.
There are therefore at least $\tfrac12\sum_i n_i(t_i)$ such pairs,
and the total decrease is at most $\Delta(X)$. Thus
\[
 \Delta(X)\ge\tfrac{\log 2}2\sum_i n_i(t_i)-4\pi\sum_i t_i^2
                \ge\tfrac{\log 2}2\sum_i M_i .
\]
\end{proof}

\subsection{Empty caps}
\begin{proposition}\label{prop:holes}
There are absolute $H,C>0$ such that for all sufficiently large
$N$ and all $N$-point sets $X\subset\Sphere$,
\begin{equation}\label{eq:holes}
 \int_{\{\rho_X\ge H\}}\rho_X^2\,\dd A_R\le C\Delta(X),
 \qquad h_X^4\le C(1+\Delta(X)).
\end{equation}
\end{proposition}
\begin{proof}
Write $\rho=\rho_X$, $h=h_X$ and $\Delta=\Delta(X)$.
Fix $Y$ and $k_0$ as in \eqref{eq:changed} for this $X$.
We first estimate the discrete sum over separated test points,
then pass to the integral by a covering argument.

Take $P$ to be any $s$-separated set of $k$ points, with $s$
a sufficiently large absolute constant. Packing gives
$k\le4N/(\pi s^2)\le N$. By \eqref{eq:rows}, the off-diagonal
absolute row sums of $U_PU_P^*$ are at most
$C\sum_{j\ge1}(j+2)^2 e^{-c_0 j^2s^2}<1/2$. Thus all eigenvalues
are at least $1/2$. Apply Cauchy--Binet to
$U_PU_P^*=M(U_XU_P^*)$ and use \eqref{eq:minors} to get
\begin{equation}\label{eq:gram}
 2^{-k}\le\det(U_PU_P^*)\le e^\Delta
       \prod_{y\in P}\sum_{x\in X} e^{-c_0 d_R(x,y)^2}.
\end{equation}
Indeed, expanding the minors of $U_XU_P^*$ in absolute values
and summing over $I$ counts each injection $P\to X$ once.
Allowing all maps gives the product on the right.

For sites retained in the comparison set, we use that
$X\cap Y$ is $q$-separated. Factoring out half the Gaussian decay and summing
over annuli bounds each inner sum by
\[
 e^{-c_0\rho(y)^2/2}(C+J_y),\qquad
 J_y=\sum_{x\in X\setminus Y} e^{-c_0 d_R(x,y)^2/2}.
\]
For the remaining sites use separation of the test points
instead. Summing over those points first gives
$\sum_{y\in P}J_y\le C k_0\le C'\Delta$ by \eqref{eq:changed}.
Taking logarithms in \eqref{eq:gram} and using $\log(C+t)\le C'+t$ gives
$\sum_{y\in P}\rho(y)^2\le C_1(\Delta+k)$.

Choose $H\ge2s$ with $H^2>2C_1$ and take a maximal
$s$-separated subset of $\{\rho\ge H\}$ for $P$. Absorbing
$C_1 k$ gives $\sum_{y\in P}\rho(y)^2\le2C_1\Delta$.
The $s$-caps about $P$ cover the set and on each cap
$\rho\le\rho(y)+s$ by the triangle inequality. This proves the
integral bound. If $h\ge2H$, integrating over the concentric
half of a largest empty cap gives $\Delta\ge c h^4$.
\end{proof}

The fourth power in \eqref{eq:holes} is sharp. To empty any
prescribed open cap of radius $1\le t\le R/2$, start with a
minimizer. Separation bounds the number of sites in the cap
by $Ct^2$. Move each of them once by chord distance $2t$, at
cost at most $4\pi t^2$ per site by \eqref{eq:move}. Each new
position lies outside the cap by the triangle inequality.

\subsection{Long edges and large degrees}
At each site incident to a long edge, take just one empty ball,
for the longest such edge.
A bound on the size of each induced subgraph then controls
the sum over all edges. The argument also applies to the
periodic graphs of Section~\ref{sec:periodic}. In the spherical
case of the lemma we use $d_R$ for distances and $\dd A_R$ for
area, equivalently chord distance and surface area on $S_R^2$.
Thus a ball of radius $t\le 2R$ has area $\pi t^2$.

\begin{lemma}\label{lem:rank}
Let $X$ be a finite nonempty set on the sphere with chord distance
or on a flat torus of injectivity radius greater than $2h$, where
$\rho(y)=\operatorname{dist}(y,X)$ and $h=\max\rho$. Define $M_i$
by \eqref{eq:crowd} with $h_X=h$. Let $(X,\ee)$ be a simple graph
in which any $v$ vertices span at most $3v$ edges. Suppose the endpoints of
each edge lie on the boundary of an open ball disjoint from $X$.
Write $\ell_{ij}$ for distances and $d_i$ for degrees.
For $H\ge1$ and $D=\lceil1024\pi H^2\rceil$,
\begin{equation}\label{eq:long}
 \sum_{\ell_{ij}>4H}\ell_{ij}^2+\sum_{d_i>2D}d_i^2
 \le C\left(\sum_i M_i+\int_{\{\rho\ge H\}}\rho^2\,\dd A\right),
\end{equation}
where the first sum runs over edges and $\dd A$ denotes area
on the surface in question.
\end{lemma}
\begin{proof}
Let $L_i$ be the longest edge length at $i$, set to zero if
none exceeds $4H$. For $L_i>0$ take a corresponding empty ball
$B(o_i,r_i)$, so $L_i/2\le r_i\le h$. Put $Q_i=B(o_i,r_i/2)$.
For $y\in Q_i$,
\[
 \rho(y)\ge r_i/2>H,\qquad
 \operatorname{dist}(x_i,y)\le3r_i/2\le3\rho(y).
\]
Consider only $i$ with $M_i<L_i^2$. At any $y$ covered by these
$Q_i$, fix one such $i$. All contributing sites lie within
$6\rho(y)$ of $x_i$, so their number is at most
\[
 1+16\pi(6\rho(y))^2+M_i\lesssim\rho(y)^2
\]
since $M_i<L_i^2\le16\rho(y)^2$. Integrating and using
$|Q_i|=\pi r_i^2/4$ bounds the sum of $L_i^2$ over these sites.
The remaining sites cost at most $\sum_i M_i$.

Set $B_i=M_i+L_i^2$. An edge enters the subgraph induced by
vertices with $B_i>t$ precisely when both endpoints qualify.
Integrating the edge bound over $t>0$ gives
\[
        \sum_{ij\in\ee}\min(B_i,B_j)\le3\sum_i B_i .
\]
For $\ell_{ij}>4H$ both weights are at least $\ell_{ij}^2$,
which gives the long-edge bound.

To obtain a square of the degree, we sum the ranks of the
incident edges. Order the edges at $i$ by increasing length,
breaking ties arbitrarily. If $ij$ has rank $k$, the site $i$
and its first $k$ neighbors lie within $2\ell_{ij}\le4h$ of
\emph{both} endpoints. Each endpoint therefore has at least
$k$ other sites in this radius. By \eqref{eq:crowd},
\[
 k\le\min(M_i,M_j)+64\pi\ell_{ij}^2,\qquad
 (k-D)_+\le64\pi\min(B_i,B_j).
\]
For the second inequality, $D$ absorbs $64\pi\ell_{ij}^2$
when $\ell_{ij}\le4H$. Otherwise both $L_i$ and $L_j$ are at
least $\ell_{ij}$. Summing at both ends of each edge gives
$\tfrac12\sum_i(d_i-D)_+^2\le128\pi\sum_{ij\in\ee}\min(B_i,B_j)$,
which proves \eqref{eq:long}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:tails}]
Every facet triangulation is planar. The sites nearest to
a facet normal are precisely the vertices of that facet.
This supplies the empty cap for each edge, including diagonals.
Thus Lemma~\ref{lem:rank} applies, and Lemma~\ref{lem:crowd}
and Proposition~\ref{prop:holes} bound the
right side of \eqref{eq:long} by $C\Delta(X)$.

These bounds hold for every triangulation. For the original
facet sizes we choose a fan triangulation of each facet. A fan center has degree at least $m_F$, as $d_i^0\ge3$
and the fan adds $m_F-3$ diagonals. For all fans centered at $i$
the sum of $m_F-3$ is at most $d_i$. Thus for $L_*=2D$,
\[
 \sum_{m_F>L_*}m_F^2\le4\sum_{d_i>L_*}d_i^2
\]
in this triangulation. The left side is intrinsic.
\end{proof}

\subsection{Returning to the original cells and counting defects}\label{sub:transfer}
\begin{proof}[Proof of Theorem~\ref{thm:compare}]
By the lower bound in Theorem~\ref{thm:main},
$1+\Delta(X)\le C(E(X)-B_N)$. If $h_X\ge R/20$, then
$\Delta(X)\ge cR^4$ by \eqref{eq:holes}. The edge count gives
$\Ssum=O(NR^2)$ and all three sums of squared degree or
multiplicity errors are $O(N^2)$, since the degrees and facet
sizes each sum to $O(N)$. We may therefore assume $h_X<R/20$.

Take the comparison set $Y$ in \eqref{eq:changed}. Copy the
triangulation on every facet with unchanged vertex set and
triangulate all remaining facets of $\conv Y$ arbitrarily.
To count edges lost from the original triangulation, we count
edges gained by $Y$, where separation allows packing.
Each facet of $\conv Y$ cuts out a closed cap of radius at most
$L$ meeting $Y$ precisely in its vertices. If the cap misses
$X\mathbin{\triangle}Y$, the same facet persists in $\conv X$.
Using the closed cap accounts for changes on the supporting plane.
Every new edge thus has both endpoints within $2L$ of one of
the $2k_0$ changed positions. Each such ball contains $O(1)$
sites of $Y$, so there are $O(k_0)$ new edges.

Both triangulations have $3N-6$ edges. Hence only $O(k_0)$ edges
were lost. Those of length at most $L_*$ cost $O(k_0)$ in squared
errors and the longer ones cost $O(\Delta(X))$ by \eqref{eq:tails}.
By \eqref{eq:prepared} and \eqref{eq:changed},
\[
 \Ssum(X,\ee)\le\Ssum(Y,\ee_Y)+C\Delta(X)
 \le C'\big(1+E(Y)-B_N+\Delta(X)\big)\le C''(E(X)-B_N).
\]
It remains to pass from edge errors to the three defect sums.
Apply \eqref{geom:count} on the whole sphere. Since
$2\sum_F(m_F-3)=\sum_i(d_i-d_i^0)$ by counting added diagonals,
\[
 \sum_i\big(|6-d_i|+|6-d_i^0|\big)+\sum_F(m_F-3)\le C\Ssum(X,\ee).
\]
For degrees and multiplicities at most $L_*$, this controls the
squares as well. Above $L_*$ use \eqref{eq:tails} and $d_i^0\le d_i$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:count}]
By \eqref{eq:holes}, $\covrad(X)=h_X/R=O_A(R^{-3/4})$.
Thus the hull contains the origin in its interior.
Theorem~\ref{thm:compare} and the upper bound in Section~\ref{sec:up}
give, with $\Ssum=\Ssum(X,\ee)$,
\begin{equation}\label{eq:second}
 \Ssum+\defect_2(X)+\sum_i(d_i-6)^2\le C_A R.
\end{equation}
This proves all the upper bounds, since each counted defect
contributes at least one.

Choose a nonempty open $W$ with $\overline W\subseteq V$.
The covering radius is eventually below the fixed threshold in
Theorem~\ref{thm:geom}. With $a_0=a$ and $\Ssum_V\le C_A R$,
\eqref{geom:local} gives both $\Ssum_V\ge cR$ and $Z_W\ge cR$.

To see why both signs of $q_i=6-d_i$ must occur often, we
compare the signed charge with its total variation. Localize
both with a smooth function $0\le\chi\le1$ supported in $V$
and equal to one on $\overline W$.

Multiply \eqref{geom:defect} by $\chi_i=\chi(x_i)$ and sum.
The angle deviations on each triangle sum to zero, so only the
oscillation of the weights on its vertices matters. Since
$\sum_T(\operatorname{osc}_T\chi)^2\lesssim_\chi
 R^{-2}\sum_{ij\in\ee}\ell_{ij}^2\lesssim_\chi (N+\Ssum)/R^2$
and $\sum_i A_i=4\pi$, Cauchy--Schwarz gives
\[
 \left|\sum_i\chi_i q_i\right|
 \lesssim 1+\sum_T E_T\operatorname{osc}_T\chi
 \lesssim_{A,\chi}1+\sqrt{\Ssum}=O_{A,\chi}(\sqrt R).
\]
On the other hand $\sum_i\chi_i|q_i|\ge Z_W\ge cR$.
Thus $\sum_i\chi_i q_i^\pm\ge c'R$ for each sign, where
$q_i^\pm=\max\{\pm q_i,0\}$. By \eqref{eq:second} and
Cauchy--Schwarz, each sign occurs at $\gtrsim_{A,V}R$
distinct sites in $V$.

Since $d_i^0\le d_i$, every site with $d_i\le5$ still contributes
to the first count in \eqref{eq:patch7}. The positive charge in the
original diagram retains weighted mass at least $c'R$. Negative
charge can pass from sites to Voronoi vertices when diagonals
are removed. The corresponding balance law is
\begin{equation}\label{eq:intrinsic}
 \sum_i\chi_i(6-d_i^0)-2\sum_F\chi(n_F)(m_F-3)
                      =O_{A,\chi}(\sqrt R).
\end{equation}
Indeed each diagonal in $F$ contributes its two endpoint weights
to the first sum when removed. Replacing them by $2\chi(n_F)$
costs $O_\chi(\covrad(X))$, since each endpoint is a nearest
site to $n_F$. There are at most $\sum_F(m_F-3)^2=O_A(R)$
diagonals by \eqref{eq:second}, so the total error is
$O_{A,\chi}(R^{1/4})$. For $\chi\equiv1$ the left side is exactly 12.

It follows that
\[
 c''R\le\sum_i\chi_i(d_i^0-6)_+
             +2\sum_F\chi(n_F)(m_F-3).
\]
If $J$ is the combined count on the second line of \eqref{eq:patch7},
the right side is at most $2\sqrt{J\defect_2(X)}$.
This proves the last lower bound.
\end{proof}

\smallskip
\noindent\textit{Balance on the scale of the sphere.}
For a sequence as in Corollary~\ref{cor:count}, split the charge
of the original diagram into the two positive measures
\[
 \nu_X^+=\frac1R\sum_i(6-d_i^0)_+\,\delta_{x_i},\qquad
 \nu_X^-=\frac1R\left(\sum_i(d_i^0-6)_+\,\delta_{x_i}
                    +2\sum_F(m_F-3)\,\delta_{n_F}\right).
\]
Their masses are bounded by \eqref{eq:second}, since $j\le j^2$
for nonnegative integers $j$. The proof of \eqref{eq:intrinsic} applies to any fixed
smooth test function, giving
$\langle\nu_X^+-\nu_X^-,\chi\rangle=O_{A,\chi}(R^{-1/2})$.
By uniform approximation the difference tends weakly to zero.
Compactness gives weakly convergent subsequences, and whenever
one measure converges along a subsequence the other has the same
limit. Every such limit has full support. Indeed, in any nonempty
open patch take a nonnegative smooth cutoff supported there and
equal to one on a smaller nonempty open patch. By \eqref{eq:patch7} its integral against
$\nu_X^+$ is bounded below by a positive constant. This argument
gives neither uniform distribution nor a pairing at the scale
of a cell.

\subsection{Sharpness of the degree and edge bounds}
A regular polygon inside a cleared cap creates a high-multiplicity
Voronoi vertex at the cap center. One additional site outside
the polygon acquires a cell with many sides.

\begin{proposition}\label{prop:sharp}
For every fixed $A>0$ and all sufficiently large $N$ there is
an $N$-point set with $\Delta(X)\le A\sqrt N$ for which
\[
 \max_i d_i^0\asymp_A N^{1/4},\qquad
 \max_F m_F\asymp_A N^{1/4},\qquad
 \covrad(X)\asymp_A N^{-3/8}.
\]
Neither exponent in $\defect_2$ can be increased in
\eqref{eq:compare}. For every facet triangulation, the same
example rules out increasing the exponent of $|\ell_{ij}-a|$ in
\eqref{eq:compare} or of $\ell_{ij}$ in \eqref{eq:tails}.
\end{proposition}
\begin{proof}
Take a minimizer and one of its sites $o$. For $t$ larger than
an absolute constant and $t\le R/2$, write $x_1,\ldots,x_m$
for the other sites in $B(o,t)$. We have $m\asymp t^2$.
Separation gives the upper bound. For the lower bound, the caps
of radius $L$ covering $B(o,t/2)$ must have their centers in
$B(o,t)$ when $t>2L$.

Put $s=t/6$. Replace the $m+1$ sites in the cap, including $o$,
by a regular $m$-gon on the circle $d_R(o,z)=s$ and one further
site $y_*$ at distance $2s$ from $o$. The new hull is
three-dimensional since $y_*$ is off the polygon plane.
We rotate these new sites together about the axis through $o$.

\smallskip
\noindent\textit{Energy cost.}
Let $V$ be the potential of the unchanged sites for the kernel
$-\log d_R$, and $v$ the potential of all old sites except $o$.
By minimality, $v$ takes its minimum at $o$. For each $x_i$,
average $v$ on the circle of radius $t$ centered at $x_i$.
In \eqref{eq:move} use the distance to $x_i$ for the unchanged
sources and the radius $t$ for all $m$ inner sources, including
$x_i$ itself. This gives
\[
 V(o)-m\log t\le v(o)\le M_t^{x_i}v
                \le V(x_i)-m\log t+\pi t^2 .
\]
For a uniform rotation, the mean of $V$ at each new site is
at most $V(o)+\pi(2s)^2$ by \eqref{eq:move}. Hence some common
rotation increases the interaction with the unchanged sites
by at most $C(m+1)t^2$.

The old product of internal distances is at most
$(2t)^{\binom{m+1}{2}}$. The new polygon has Euclidean
circumradius $\rho=s\sqrt{1-s^2/(4R^2)}$ on the sphere of radius
$R$, and its vertices are at distance at least $s$ from $y_*$.
Multiplying $|(z^m-1)'|=m$ over the roots of unity shows that
their Vandermonde product has modulus $m^{m/2}$. The new product
is therefore at least
$s^m\rho^{\binom m2}m^{m/2}$. As $\rho\asymp t$, the internal
energy increases by at most $Cm^2$. Thus $\Delta(X)\le Ct^4$.

\smallskip
\noindent\textit{Voronoi geometry.}
The $m$ polygon vertices are precisely the closest sites to
$o$. Hence $o$ is a Voronoi vertex of multiplicity $m$.
Consider any polygon vertex $z$ whose azimuth differs from
that of $y_*$ by at most $\pi/8$. Follow its meridian from $z$
away from $o$ to the point $y$ with $d_R(o,y)=2s$. At the end,
\[
        d_R(y,y_*)\le4s\sin(\pi/16)<s\le d_R(y,z).
\]
Along the arc, $z$ is strictly closer than every other polygon
vertex by the azimuthal ordering. Its distance is at most $3s$,
whereas all unchanged sites are at distance at least $t-2s=4s$.
Thus at an intermediate point exactly $z$ and $y_*$ are nearest.
Their cells share an edge of positive length. There are at least
$m/8-1$ such polygon vertices.

Take $t=c_A N^{1/8}$ with $c_A>0$ small enough to ensure
$\Delta(X)\le A\sqrt N$. Since $h_X\ge s$, \eqref{eq:holes} gives
$h_X\asymp_A N^{1/8}$ and $\Delta(X)\asymp_A\sqrt N$.
The upper bounds on both maxima follow from \eqref{eq:tails}.
By Theorem~\ref{thm:main}, $E(X)-B_N=O_A(\sqrt N)$ as well.
For any fixed $q>2$, either maximum gives a term of order
$N^{q/4}$ if the corresponding square in $\defect_2$ is replaced
by an absolute $q$th power.

The edges from $y_*$ to the polygon vertices found above belong
to $\ee_0$ and hence to every triangulation. Each has length at
least $2s-s=s$ by the triangle inequality. For large $N$ we have
$s>\max\{2a,L_*\}$, so
\[
 \min\left\{\sum_{ij\in\ee}|\ell_{ij}-a|^q,\,
       \sum_{\substack{ij\in\ee\\\ell_{ij}>L_*}}\ell_{ij}^q\right\}
 \ge (m/8-1)(s/2)^q\gtrsim_{A,q} N^{(q+2)/8}.
\]
Since $(q+2)/8>1/2$, both sums grow faster than $\sqrt N$.
The argument works for any fixed threshold in \eqref{eq:tails}.
\end{proof}

\section{Area-preserving coordinates on a punctured sphere}\label{sec:atlas}

Most sites in our construction will be zeros of a map $F$ from
part of $S_R^2$ to the flat torus $\mathbb T_\triangle=\R^2/\Lambda$,
where $\Lambda=a\Z[e^{i\pi/3}]$. Its planar lifts need only agree
modulo $\Lambda$. Lattice translations thus let us bound the
displacement across each join.

The sphere has area $N$. Distances and balls are geodesic unless
expressed by Euclidean norms. Put
\[
 e(F)=\operatorname{dist}(dF,SO(2)),\qquad k(F)=|\nabla dF|,
\]
using oriented orthonormal frames and the metric connections.
Area preservation gives each complete hexagon area one in the
pullback. Hexagonal symmetry cancels the first variation in the
strain (Section~\ref{sec:up}), so the cost per cell is governed by
local bounds on $e(F)^2+k(F)$. We need their sum to be $O(R)$.

\begin{proposition}\label{prop:coordinates}
There exist constants $D,C$ and $0<c_0\le1$ with $c_0D>100$ such
that for every sufficiently large $R$ one can choose an ordered set
$P=\{p_1,\ldots,p_M\}\subset S_R^2$ of mutual distance at least $c_0D$
satisfying
\begin{equation}\label{eq:logorder}
 M+\sum_{i=1}^{M-1}\log(2+|p_i-p_{i+1}|)\le CR .
\end{equation}
Writing $r(x)=\operatorname{dist}(x,P)$, there is an orientation-
and area-preserving $C^2$ local diffeomorphism
$F:\{r>D\}\to\mathbb T_\triangle$ such that $e(F),k(F)\le10^{-4}$
and
\begin{equation}\label{eq:coordcost}
 \int_{\{r>2D\}}\sup_{B(x,20)}\big(e(F)^2+k(F)\big)\,\dd A_g(x)
       \le CR .
\end{equation}
\end{proposition}

We call the $p_i$ marks. They locate the gaps left by the charts.
The omitted disks have total area $O(R)$, and the order of the
marks in \eqref{eq:logorder} will control the cost of filling the
gaps in Section~\ref{sec:fill}.

\subsection{What a join should cost}
Along a segment of length $L$, spreading a bounded displacement
over width $w$ suggests errors of order $1/w$ in the first
derivative and $1/w^2$ in the second. Both terms in
\eqref{eq:coordcost} then cost $O(1/w)$ per unit length. To keep
the strips wide yet disjoint, let $w$ grow linearly with distance
to the nearer endpoint. Outside fixed endpoint neighborhoods this
predicts a cost of order $\int_1^{L/2}\dd x/x$ for large $L$.
One extra candidate mark per join suffices to attain this bound.

A relative rotation through $\theta$ produces displacement of
order $L\theta$ even after aligning the midpoints. On a patch of
angular size $h$ a centered equal-area chart has distortion $O(h^2)$,
so we choose $Rh^3\asymp1$ to keep the displacement bounded
over length $Rh$. We must also control the relative rotation
of the frames used to orient the charts.

Sampling a smooth frame on each cube face gives an $O(h)$ angle
between neighbors on that face. Splitting $O(R/h)$ total interface length into
segments of length $h^{-1}$ would then cost $O(R\log(1/h))$.
To save the logarithm, we reserve larger rotations for
coarser interfaces, whose total length is smaller. Charts inherit
frames down a dyadic tree. If two paths separate at angular scale
$s$, the angle is $O(s^2)$, allowing segments of length comparable
to $s^{-2}$. The midlines at this scale have total length $O(R/s)$,
hence $O(Rs)$ segments, for a total cost
\[
 CR\sum_{s\ {\rm dyadic},\ 2h\le s\le1}s(1+|\log s|)=O(R).
\]

\subsection{Transporting the frames}
Project the six cube faces radially to $\Sphere$ by normalizing
$(1,2u-1,2v-1)$, $(u,v)\in[0,1]^2$, up to orientation.
These uniformly bi-Lipschitz parametrizations extend past the
closed faces. On $S_R^2$ in scaled parameters $(Ru,Rv)$, the
first and second derivatives are $O(1)$ and $O(1/R)$, respectively,
with uniformly bounded inverse differential.

Choose $h=2^{-m}$ with $1/2<Rh^3<16$. Bisect both parameters
repeatedly down to side $h$. Starting with an oriented orthonormal
frame at each face center, transport the frame from each parent
center to its four child centers along shorter great-circle arcs.
The six trees are independent. We will cover the cube edges by
disks about marks.

For a final square $Q$ let $n_Q$ be its center direction and
$L_Q$ the component map in its frame. A cap of central angle
$\omega$ has area $2\pi R^2(1-\cos\omega)$, equal to that of a
disk of radius $2R\sin(\omega/2)$. Keeping the azimuth gives
the Lambert projection
\begin{equation}\label{eq:Lambert}
 Z_Q(Rz)=R\sqrt{\frac2{1+n_Q\cdot z}}\,
       L_Q\big(z-(n_Q\cdot z)n_Q\big),\qquad |z|=1 .
\end{equation}
It preserves area on each circular sector. Within any fixed
multiple of $Rh$ of the center,
\begin{equation}\label{eq:Lambertbounds}
 e(Z_Q)\le Ch^2,\qquad |\nabla dZ_Q|\le Ch/R .
\end{equation}
Indeed, in geodesic normal coordinates $v$ the projection
multiplies $v$ by $\sin(|v|/(2R))/(|v|/(2R))$. The metric is
$I+O(|v|^2/R^2)$ with Christoffel symbols $O(|v|/R^2)$.
Thus $dZ_Q$ also differs by $O(h^2)$ from the component map in
the radially transported frame.

Suppose $Q,Q'$ share an edge within a face. Let $s\in[2h,1]$
be the side of their smallest common ancestor. At any point within
$O(Rh)$ of this edge the transported frames differ by $O(s^2)$.
Indeed, the two transport paths from the ancestor center have
length $O(s)$ on the unit sphere by geometric summation.
For small $s$ the Christoffel symbols in normal coordinates there
are $O(s)$ along both paths, giving the bound by the parallel
transport equation. For $s$ bounded below it is automatic.
Thus $T_0=Z_{Q'}\circ Z_Q^{-1}$ satisfies
\begin{equation}\label{eq:transition}
 \det DT_0=1,\quad |DT_0-I|\le Cs^2,\quad
 |D^2T_0|\le Ch/R .
\end{equation}
The last bound follows from \eqref{eq:Lambertbounds} by the chain
rule, since the connection terms on the sphere cancel.

\subsection{A straight chord for each join}
The bound $|DT_0-I|\le Cs^2$ allows us to use one lattice
translation over length $s^{-2}$. Divide the shared edge into
$(s/h)^2$ equal segments of scaled parameter length
\[
 L_0=Rh^3/s^2\asymp s^{-2},\qquad L_0\le Rh/4 .
\]
List both endpoints of each segment as candidate marks. Fix a
large power of two $\ell$ independent of $R$. We smooth at scale
$\ell$ and remove disks of radius $D=\ell^3$ around the marks
ultimately retained. Only segments with $s\le\ell^{-1}$ require a
join. Their lengths are at least $c\ell^2$. The other segments
have length at most $C\ell^2$ and will lie in the deleted disks.
Local constants are independent of $\ell$.

For each join choose a side $Q$ to modify. In both charts use
the same oriented rigid motion $U(w)=Ow+t$, writing
$W_Q=U\circ Z_Q$ and $W_{Q'}=U\circ Z_{Q'}$. Choose $U$ so the
chord of the edge segment in the $W_Q$ plane runs from $(0,0)$
to $(L,0)$ with $Q$ locally above the edge. Then $L\asymp L_0$.
In these coordinates $T_0=W_{Q'}\circ W_Q^{-1}$ still satisfies
\eqref{eq:transition} and the period lattice is $O\Lambda$.

We work along the chord because the edge stays within a bounded
distance of it, independent of $L$. Each grid line is a
great-circle arc, being cut out by a plane through the sphere
center. In spherical arclength its planar image has acceleration
$O(h/R)$ by \eqref{eq:Lambertbounds} and speed close to one.
Its tangent therefore makes angle $O(hL/R)=O(h^2)$ with the
chord. The image is a graph $y=f(x)$ on $[0,L]$ with
\[
 |f(x)|\le C(hL/R)\min(x,L-x)\le C hL^2/R\le C Rh^3=O(1).
\]
Define the collar
\begin{equation}\label{eq:collar6}
    0<x<L,\qquad |y|<\alpha\min(x,L-x).
\end{equation}
For fixed $\alpha>0$ and large $R$ the open edge lies strictly
inside the collar since $hL/R=o(1)$. We modify only the part
in $Q$, where $y\ge f(x)$.

For small $\alpha$ the collars in each square are disjoint.
Indeed $|y-f(x)|\le2\alpha\min(x,L-x)$ in the collar.
By uniform bi-Lipschitz bounds, in cube parameters the tangential
shift and transverse distance from the corresponding edge point
are each at most $C\alpha$ times its distance along the edge to
the nearer segment endpoint. Take $C\alpha<1/10$. Projections
stay inside their segments. At adjacent edges each transverse
distance would have to be less than one fifth of the other.
Opposite collars are disjoint by $L_0\le Rh/4$.

\subsection{Matching by a generating function}
Since $L\asymp s^{-2}\le CRh$ and $hL^2/R\le CRh^3=O(1)$,
\eqref{eq:transition} gives on $-L<x<2L$, $|y|<3L$,
\begin{equation}\label{eq:smallT}
 |DT_0-I|\le C/L,\qquad |D^2T_0|\le C/L^2 .
\end{equation}
Thus $T_0-\mathrm{id}$ has bounded oscillation. Adding a vector
in $O\Lambda$ to $T_0$ bounds the displacement itself.

\medskip
\noindent\textit{What to cut off.}
We correct $W_Q$ by postcomposing it with a map $T$. Near the
edge, away from the marks, $T$ must agree with $T_0$ modulo
$O\Lambda$. Outside the collar it must be the identity. Direct
interpolation can change area even for a translation, since
$(x,y)\mapsto(x,y+c\chi(y))$ has Jacobian $1+c\chi'(y)$.
For $(X,Y)=T(x,y)$ observe that
\[
 \dd\big((y-Y)\,\dd x+(X-x)\,\dd Y\big)
       =\dd X\wedge\dd Y-\dd x\wedge\dd y .
\]
If $T$ preserves area, the one-form inside the differential
is closed. Wherever $\partial_yY\ne0$ we may use $(x,Y)$
as coordinates. On a rectangle in these coordinates the form
has a primitive $\psi$ with
\begin{equation}\label{eq:gen6}
 y=Y+\partial_x\psi(x,Y),\qquad X=x+\partial_Y\psi(x,Y).
\end{equation}
Conversely, for $\psi\in C^3$ and $1+\psi_{xY}\ne0$, the
implicit function theorem gives a local $C^2$ solution $Y(x,y)$.
The map determined by \eqref{eq:gen6} preserves area, since
$\dd X\wedge\dd Y=(1+\psi_{xY})\,\dd x\wedge\dd Y=\dd x\wedge\dd y$.
We will cut off $\psi$ in $(x,Y)$ while keeping
$1+\psi_{xY}>1/2$.

\medskip
\noindent\textit{Why change lifts.}
Bounded displacement controls $D\psi$, but differentiating a
cutoff of width $d$ also costs $O(|\psi|/d)$. Since the collar
narrows at both ends, we need $\psi$ small near each endpoint. Even a vertical
translation by $-\beta$ gives $\psi=\beta x$ after normalization
at the left endpoint, leaving $\beta L$ at the right.

Adding a period $(u,v)$ with $v>\beta>0$ changes the slope to
$\beta-v$. The two lines normalized at opposite ends meet where
\[
 \beta\sigma_0=(v-\beta)(L-\sigma_0).
\]
We can therefore start from opposite ends with different lifts
of the same torus map and place a mark at the switch
(Figure~\ref{fig:join}). For variable displacement the two lines
become monotone curves.

\medskip
\noindent\textit{Locating the switch.}
Choose lifts $T_\pm=T_0+\lambda_\pm$, $\lambda_\pm\in O\Lambda$,
with bounded displacements whose vertical components are at most
$-2$ for $T_-$ and at least $2$ for $T_+$. Indeed, round in a
lattice basis to bring the midpoint displacements within $2a$
of $(0,\pm A)$, with $A$ exceeding the oscillation bound by
$2a+3$.

For either lift $(X,Y)=T_\pm(x,y)$ we have $\partial_yY=1+O(1/L)$
and $Y-y=O(1)$. Thus both mixed coordinate systems cover the rectangle
$-L<x<2L$, $|Y|<5L/2$. Normalize their primitives at opposite ends,
$\psi_-(0,0)=\psi_+(L,0)=0$. Implicit differentiation in
\eqref{eq:gen6} and \eqref{eq:smallT} give
$|D^j\psi_\pm|\le CL^{1-j}$ for $1\le j\le3$.

Locate the switch on the line $Y=0$ in mixed coordinates. If
$g_\pm(x)=\psi_\pm(x,0)$, then \eqref{eq:gen6} identifies $g_\pm'(x)$
with the input height $y$ mapped to $Y=0$ by $T_\pm$. Our choice of vertical
displacements gives $2\le g_-'\le C$ and $-C\le g_+'\le-2$.
Hence there is a unique switch point
\begin{equation}\label{eq:liftbalance}
             g_-(\sigma_0)=g_+(\sigma_0),\qquad
                    cL\le\sigma_0\le(1-c)L .
\end{equation}
Add $W_Q^{-1}(\sigma_0,0)$ to the candidates. This point
lies within $O(1)$ of the actual edge.

\subsection{Smoothing the change of lifts}
We first interpolate between the two primitives near the switch,
then cut the result off at the sides of the collar. Both operations
use the width $w=\sqrt{\ell^2+Y^2}$, of order $\ell$ near the
edge and of order $|Y|$ farther away.
Let $\eta,\zeta$ be $C^4$ switches rising
from zero to one on $[1,2]$ and $[-1,1]$, respectively, constant
elsewhere. With $\alpha$ from \eqref{eq:collar6}, set
\begin{align}
 Z&=\zeta\big((x-\sigma_0)/w\big),\qquad
 \psi_*=\psi_-+Z(\psi_+-\psi_-),\notag\\
 \psi&=\eta(\alpha x/w)\,\eta\big(\alpha(L-x)/w\big)\,\psi_* .
 \label{eq:cut6}
\end{align}
Extend $\psi$ by zero since the support stays away from the
rectangle boundary.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.73cm,y=.73cm]
\draw[deep,thick] (0,0) rectangle (4,4);
\draw[sea,line width=1.3pt] (2,0)--(2,4) (0,2)--(4,2);
\draw[deep,line width=.8pt] (1,0)--(1,4) (3,0)--(3,4)
 (0,1)--(4,1) (0,3)--(4,3);
\foreach \x in {0,.25,...,4} {\fill[sea] (\x,2) circle (1.6pt);}
\foreach \x in {0,1,...,4} {\fill[deep] (\x,1) circle (1.7pt);}
\end{scope}
\begin{scope}[xshift=3.75cm]
\draw[gray,->] (-.15,0)--(4.11,0) node[right] {$x$};
\draw[gray,->] (0,-.12)--(0,3);
\draw[deep,densely dashed] (1.52,0)--(1.52,1.44)--(2.8,2.65263);
\draw[sea,densely dashed] (0,2.4)--(1.52,1.44);
\draw[deep,very thick] (0,0)--(1.52,1.44);
\draw[sea,very thick] (1.52,1.44)--(3.8,0);
\fill[deep] (1.52,1.44) circle(1.6pt);
\node[deep] at (.51,1.16) {$\beta x$};
\node[sea] at (3.13,1.53) {$(v-\beta)(L-x)$};
\foreach \x/\m in {0/0,1.52/\sigma_0,3.8/L}
 {\node[below] at (\x,0) {$\m$};}
\end{scope}
\begin{scope}[xshift=8.96cm,x=.68cm,y=.85cm]
\fill[sea!15] (0,0)--(4,2.9)--(8,0)--(4,1.45)--cycle;
\draw[sea,thick] (0,0)--(4,2.9)--(8,0) (0,0)--(4,1.45)--(8,0);
\fill[deep,opacity=.10] (3.2,0)--(1.62,3.05)--(4.78,3.05)--cycle;
\draw[deep,thick] (1.62,3.05)--(3.2,0)--(4.78,3.05);
\draw[gray,->] (-.15,0)--(8.38,0) node[right,black] {$x$};
\draw[gray,->] (0,-.12)--(0,3.22) node[above,black] {$w$};
\draw[gray,densely dashed] (0,.22) node[left,black] {$\ell$}--(8,.22);
\foreach \x/\m in {0/0,3.2/\sigma_0,8/L}
 {\fill[deep] (\x,0) circle (1.65pt) node[below] {$\m$};}
\node at (2.14,.48) {$\psi_-$};
\node at (5.52,.48) {$\psi_+$};
\node at (3.2,3.35) {$0<Z<1$};
\end{scope}
\end{tikzpicture}
\caption{Left, an earlier subdivision gives shorter segments
(every fourth endpoint shown). Center, $\psi_-(x,0)$ and
$\psi_+(x,0)$ for constant displacements. Switching at $\sigma_0$
gives zero net change along the solid lines. Right, the central
switch widens with $w$ and the sloping bands mark the endpoint
cutoffs. Only $w\ge\ell$ is used. Slopes are schematic.}
\label{fig:join}
\end{figure}

Even when transitions overlap, each factor being cut off vanishes
at its own switch point on $Y=0$. For $b\in\{0,\sigma_0,L\}$ put
$d_b=\sqrt{(x-b)^2+w^2}$ and $d=\min_b d_b$. We claim
\begin{equation}\label{eq:psibounds}
 |D^j\psi|\le C d^{1-j},\qquad 1\le j\le 3 .
\end{equation}
Each switch at $b$ depends only on the direction of
$(x-b,Y,\ell)$ and is constant near the two poles of the
$x$-axis on the unit sphere. Its $j$th derivatives are therefore
$O(d_b^{-j})$. Multiplying a function satisfying \eqref{eq:psibounds}
by this switch preserves the bounds if the function vanishes at
$(b,0)$. Indeed the gradient bound then makes the function
$O(d_b)$, and the product rule applies with
$d\le d_b$.

Both $\psi_\pm$ satisfy \eqref{eq:psibounds} since $d\le CL$.
At $\sigma_0$ apply the rule to $\psi_+-\psi_-$, which vanishes
at $(\sigma_0,0)$ by \eqref{eq:liftbalance}. Then apply it at
$0$ and $L$ to $\psi_*$. Since $cL>\ell$, at each endpoint
of the chord $\psi_*$ agrees with the primitive normalized to
vanish there.

\medskip
\noindent\textit{Returning to the input coordinates.}
Since $d\ge\ell$, we have $1+\psi_{xY}\ge1-C/\ell>1/2$.
For each $x$ the map $Y\mapsto Y+\psi_x(x,Y)$ is strictly
increasing and equals the identity for large $|Y|$. Thus
\eqref{eq:gen6} determines $Y$ uniquely, with $|Y-y|\le A_0$
for a fixed $A_0$ bounding $1+\|D\psi\|_\infty$ over all joins.
Replacing $Y$ by $y$ in $d$ gives $d_{\rm in}\asymp d$. The
resulting map $T$ satisfies
\begin{equation}\label{eq:surgery6}
 \det DT=1,\qquad |DT-I|\le C/d_{\rm in},\qquad |D^2T|\le C/d_{\rm in}^2 .
\end{equation}
The determinant follows from the area identity above. The
other bounds follow by differentiating \eqref{eq:gen6} twice
and using \eqref{eq:psibounds}.

To check the two matching conditions, test the desired solutions
in \eqref{eq:gen6}. Outside \eqref{eq:collar6} the choice $Y=y$
gives $w\ge|y|\ge\alpha\min(x,L-x)$, hence $T$ is the identity.
On the edge put $(X_\pm,Y_\pm)=T_\pm(x,f(x))$. Both satisfy
$|Y_\pm|\le |f(x)|+C=O(1)$, so $w(Y_\pm)=O(\ell)$. For $x$
farther than $C'\ell$ from $0,\sigma_0,L$, with $C'$ large,
both endpoint switches equal one at both heights. At either
height $Z$ selects $T_-$ for $x<\sigma_0$ and $T_+$ for
$x>\sigma_0$. These choices persist in a neighborhood. There
the selected lift solves \eqref{eq:gen6} for $\psi$, so uniqueness
identifies it with $T$.

Near this part of the edge, undoing $U$ on the modified side
$Q$ gives
\[
 U^{-1}\circ T\circ W_Q=Z_{Q'}+O^{-1}\lambda_\pm,
 \qquad O^{-1}\lambda_\pm\in\Lambda .
\]
Thus the corrected chart agrees with the unchanged $Z_{Q'}$
modulo the original lattice $\Lambda$.

\subsection{Selecting the marks and summing the errors}
We now order the candidates and thin the list to obtain $P$.
At scale $s$ the interfaces are the two midlines of each parent
of side $s$. Together they have length $O(R/s)$, giving $O(Rs)$
segments. Visit endpoints and switch points in order along each
midline, allowing repetitions. On each cube edge also list the endpoints
of $\lceil\sqrt N\rceil$ equal parameter intervals. Concatenate
the lists in any order. Steps have length $O(s^{-2})$ along a
midline and $O(1)$ along a cube edge. Between lists the chord
length is at most $2R$. Thus the cost in \eqref{eq:logorder}
for the full list is at most
\[
 CR+CR\sum_s s(1+|\log s|)+C\log(2+R)\sum_s s^{-2}\le C'R .
\]
Here $s$ runs dyadically from $2h$ to $1$, so the last term is
$O(R^{2/3}\log R)$.

With $D=\ell^3$, scan the list in order. Keep a candidate if and only if
its computed chord distance to every retained point is at least
$D/4$, allowing absolute error at most one. Retained
marks are separated by $D/8$. Every candidate lies within
geodesic distance $D/2$ of a retained mark since the ratio of arc
to chord is at most $\pi/2$ and $(\pi/2)(D/4+1)<D/2$.
Thus $c_0=1/8$ works. The subsequence satisfies
\eqref{eq:logorder} by $2+|u-w|\le(2+|u-v|)(2+|v-w|)$.

Points with $r>D$ are therefore at least $D/2$ from all original
candidates. For large $\ell$ this excludes the cube edges, the
segments of length $O(\ell^2)$ with $s>\ell^{-1}$ and all
junctions. On each surviving edge $W_Q$ is uniformly bi-Lipschitz
and $|f(x)|=O(1)$, so $\min\{x,|x-\sigma_0|,L-x\}\ge cD>C'\ell$.

For each final square $Q$ let $\mathcal J(Q)$ index the joins
for which $Q$ is the side to be modified. Write $W_{Q,j}=U_j\circ Z_Q$
and let $O_j$ be the linear part of $U_j$. For $x\in Q$ with $r(x)>D$ set
\[
 F(x)=\left[ Z_Q(x)+\sum_{j\in\mathcal J(Q)}
         O_j^{-1}\big(T_j(W_{Q,j}(x))-W_{Q,j}(x)\big)\right]_{\Lambda},
\]
where the brackets denote reduction modulo $\Lambda$. At most
one correction is nonzero by disjointness of the collars. In that
collar the expression inside the brackets is
$U_j^{-1}\circ T_j\circ W_{Q,j}$. At the lateral boundary the
correction vanishes in a neighborhood since $w(y)>|y|$.
Consider a join on which $Q$ is modified and $Q'$ is its
neighbor. By the parameter bounds following \eqref{eq:collar6},
each closed collar meets the boundary of its square only along
its own segment. The endpoints are excluded, so near any
surviving point of this join no other correction acts on
either side. The lift on $Q'$ is therefore $Z_{Q'}$, and
the two lifts differ by a fixed lattice vector on a neighborhood.
Thus $F$ is a well-defined $C^2$ area-preserving local diffeomorphism.

In each modified region,
\eqref{eq:Lambertbounds} and \eqref{eq:surgery6} give
\[
 e(F)\le C(h^2+d_{\rm in}^{-1}),\qquad k(F)\le C(h/R+d_{\rm in}^{-2}).
\]
Elsewhere omit the terms in $d_{\rm in}$. Since $d_{\rm in}\ge\ell$,
taking $\ell$ and then $R$ large gives the uniform smallness.

The chart error $O(h^4+h/R)$ integrates to $O(R^{2/3})$.
To estimate the joins we return to the full list of candidates.
Suppose $r(x)>2D$ and $y\in B(x,20)$ lies in a collar of
length $L$. For the candidate $c$ attaining the minimum in
$d_{\rm in}(y)$, the bi-Lipschitz
bounds on $W_Q$ and the collar diameter give
\[
 1+\operatorname{dist}(x,c)
 \le21+\operatorname{dist}(y,c)\le C d_{\rm in}(y)\le C'L.
\]
Thus even after taking the supremum in \eqref{eq:coordcost},
the join contributes at most a constant times the sum over its
three candidates of
\[
 \int_{B(c,C'L)}\frac{\dd A_g(x)}{(1+\operatorname{dist}(x,c))^2}
 \lesssim\int_0^{C'L}\frac{t\,\dd t}{(1+t)^2}
 \lesssim 1+\log L.
\]
Summing over $O(Rs)$ segments of length comparable to $s^{-2}$
at each scale gives $O(R)$ as at the start of this section. This proves
Proposition~\ref{prop:coordinates}.

\section{Complete cells and the exact point count}\label{sec:fill}

Take $R=\sqrt{N/(4\pi)}$ with $N$ a sufficiently large integer.
Each retained zero of $F$ accounts for one site and one unit of
area. We allocate the remaining sites by dividing the uncovered
area among the marks and rounding the shares.

\subsection{Pulling back hexagons}
Let $H_0$ be the closed Voronoi hexagon at zero in $\Lambda$,
of area one and circumradius $a/\sqrt3<1$. For $r(x)>2D$ lift
$F$ to $\R^2$ on a neighborhood of $\overline{B(x,10)}$.
In normal coordinates on this ball the differential of the lift
is within $.02$ of a single rotation. Indeed it varies by at most
$10^{-3}$ along radial geodesics in parallel frames, while the
normal coordinate differential differs from parallel transport
by $O(R^{-2})$. Integration on straight segments gives injectivity
and distance ratios between $.9$ and $1.1$ for large $R$, also
for intrinsic distances by the metric bounds. The image contains
the disk of radius $8$ about the lifted value at $x$ by local
invertibility and the boundary distance bound.

Retain all zeros $z$ with $r(z)\ge4D+1$, none with $r(z)\le4D-1$
and any subset of those in between. This freedom avoids exact
distance tests in Appendix~\ref{sec:bits}. Write $\mathcal G$ for
the retained set. For $z\in\mathcal G$,
take the lift $\widetilde F_z$ on $B(z,10)$ sending $z$ to zero.
Put
\[
 C_z=\widetilde F_z^{-1}(H_0)\subset B(z,1).
\]
Each cell has area one. Centers at distance below $5$ lift
to distinct lattice points in one chart, giving uniform positive
separation. Intersecting cells have centers at distance below $2$.
On the geodesically convex overlap of their chart disks the lifts
differ by a fixed lattice translation, so the cell interiors
are disjoint. For $r(x)\ge4D+5$, a nearest lattice point in
the lift at $x$ has a preimage within distance $1$, necessarily
selected, whose cell covers $x$. Hence
\begin{equation}\label{eq:uncovered}
 \{r\le3D\}\subset U_0=S_R^2\setminus\bigcup_{z\in\mathcal G}C_z
 \subset\{r\le5D\},\qquad |U_0|=N-\#\mathcal G=O(R).
\end{equation}
Assign each point of $U_0$ to the nearest mark, breaking ties by
index. The resulting pieces $U_i$ have areas $10\le b_i\le C$
since $B(p_i,c_0D/4)\subset U_i\subset B(p_i,5D)$. The larger
balls have bounded overlap by separation.

For the energy estimate we record the distortion on complete cells.
Put
\[
 e_z=\sup_{B(z,3)}e(F),\qquad k_z=\sup_{B(z,3)} k(F),\qquad
 \epsilon_z=e_z^2+k_z+R^{-2}.
\]
Integrating \eqref{eq:coordcost} on disjoint small disks of fixed
radius about the centers gives
\begin{equation}\label{eq:cellcost}
                  \sum_{z\in\mathcal G}\epsilon_z\le CR .
\end{equation}

\subsection{Rounding by dipoles}
Rounding partial sums of the $b_i$ preserves their integer total.
Each error acts as a dipole, adding mass at one mark and removing
it at the next. We choose its sign to control the accumulated energy.

For a mean-zero $f\in L^2(S_R^2)$ put
\[
 \|f\|_{-1}=\sup_{\phi\in C^\infty(S_R^2),\ \|\nabla_g\phi\|_2\le1}
           \left|\int_{S_R^2} f\phi\,\dd A_g\right| .
\]
Use the same supremum for mean-zero distributions of finite norm,
with the integral interpreted by duality. Let $\nu_i$ be the uniform
probability density on the cap of chord radius $1/10$ about $p_i$.

\begin{lemma}\label{lem:round6}
There are integers $m_i$ with $\sum_i m_i=N-\#\mathcal G$,
$|m_i-b_i|\le2$ and
\begin{equation}\label{eq:discretecost}
                 \left\|\sum_i(m_i-b_i)\nu_i\right\|_{-1}^2\le CR .
\end{equation}
\end{lemma}
\begin{proof}
To approximate the interactions between marks, choose a symmetric
matrix $H$ with zero diagonal and
$\big|H_{ij}+\log|p_i-p_j|\big|\le 1/N$ for $i\ne j$. For
$\sum_i x_i=0$ and $|x_i|\le2$ we have
\[
       2\pi\left\|\sum_i x_i\nu_i\right\|_{-1}^2=x^\top H x+O(M).
\]
Indeed the exact matrix averages $-\log|z-w|$ against
$\nu_i(z)\nu_j(w)$, by the Green equation and integration by parts.
Its diagonal is bounded since $t|\log t|$ is integrable at zero.
For $i\ne j$, the caps are disjoint. Applying \eqref{eq:move}
to each in turn shows that the average differs from
$-\log|p_i-p_j|$ by $O(R^{-2})$ since at radius $u\le1/10$ the
correction for an exterior point is $-\tfrac12\log(1-u^2/(4R^2))$.
Thus the diagonal costs $O(M)$ and the other errors $O(M^2/N)$.

Write $A_j=\sum_{i\le j}b_i$. Take $\widehat A_j\in N^{-1}\Z$
within $1/N$ of $A_j$, keeping $A_0,A_M$ exact. Round to integers $C_j$,
tracking the accumulated error $s_j$ on the marks. Start with
$C_0=0$, $C_M=A_M$, $s_0=0$.
For $1\le j<M$ put $w_j=\mathbf e_j-\mathbf e_{j+1}$ in $\R^M$.
Round $\widehat A_j$ down to $C_j$ if $s_{j-1}^\top H w_j\ge0$
and up otherwise. Set $s_j=s_{j-1}+(C_j-\widehat A_j)w_j$.
The cross term is nonpositive, so
\begin{equation}\label{eq:dipoles}
 s_{M-1}^\top H s_{M-1}
 \le\sum_{j<M}2|H_{j,j+1}|\le CR
\end{equation}
by \eqref{eq:logorder}. Only the sign of the interaction enters
the decision, so $H$ need not be positive definite.

It remains to pass from the grid to the true areas. The floor
and ceiling are within $1-1/N$ of $\widehat A_j$, hence within
one of $A_j$. Thus $m_i=C_i-C_{i-1}$ has error
$x_i=m_i-b_i$ of modulus at most two. Telescoping gives
$x=\sum_{j<M}(C_j-A_j)w_j$, so $\|x-s_{M-1}\|_\infty\le2/N$.
Replacing $s_{M-1}$ by $x$ in \eqref{eq:dipoles} costs
$O(M^2\log N/N)=O(R)$ since $H_{ij}=O(\log N)$. This proves
\eqref{eq:discretecost}.
\end{proof}

\subsection{Placing the remaining points}
From now on we use only \eqref{eq:discretecost} and bounds on
the counts. Fix $M_0$ and take any integer list with
\begin{equation}\label{eq:list}
 \sum_i m_i=N-\#\mathcal G,\qquad 2\le m_i\le M_0 .
\end{equation}
Lemma~\ref{lem:round6} gives such a list for fixed $M_0$ since
$10\le b_i\le C$. Choose any unit tangent vector $v_i$ at $p_i$.
Let $\mathcal B_i$ consist of the inverse Lambert images, in the
chart centered at $p_i$, of the equally spaced points
\[
       \left(\frac{j}{m_i-1}-\frac12\right)v_i,
           \qquad j=0,\ldots,m_i-1 .
\]
They span a unit segment, including both endpoints. Put
\begin{equation}\label{eq:sites6}
 \mathcal Y=\mathcal G\cup\bigcup_i\mathcal B_i,\qquad
 X_N=R^{-1}\mathcal Y,\qquad \#\mathcal Y=N .
\end{equation}
The planar spacing is at least $1/(M_0-1)$ and the inverse charts are
uniformly bi-Lipschitz on these segments. The marks are separated
by more than $100$ and complete cells avoid $\{r\le3D\}$.
Thus $\mathcal Y$ has a positive chordal separation bound
independent of $N$, the list and the $v_i$.

\section{Comparing the constructed field with the lattice field}\label{sec:up}

\begin{theorem}\label{thm:energy6}
Fix $K_0>0$. For every integer list satisfying \eqref{eq:list} and
\eqref{eq:discretecost} with right-hand side $K_0R$, the configuration
\eqref{eq:sites6} satisfies $|E(X_N)-B_N|\le C_{K_0,M_0}\sqrt N$,
uniformly in the directions $v_i$.
\end{theorem}

Before pulling back the lattice potential by $F$ we smooth its
poles, since even small linear distortions can give infinite
Dirichlet error. A cost of order $e_z$ per cell would still give only
$\sum_z e_z\le C\sqrt{NR}$ by \eqref{eq:cellcost}. To reach $O(R)$
we use hexagonal symmetry on complete cells and the rounding bound
on the gaps. Constants may depend on $K_0,M_0$.

\subsection{The local cost of smoothing}
Let $U$ solve $-\Delta U=2\pi(\delta_0-1)$ with mean zero on
$\mathbb T_\triangle$. Its renormalized energy is $\Wt$ by
integration by parts and Lemma~\ref{lem:constant}. Fix a smooth
radial probability density $\rho(w)=P(|w|^2)$ with smooth $P$,
supported in $B(0,b_0)\subset\R^2$,
where $10b_0$ is smaller than $1$, $a$ and the chordal separation
bound for \eqref{eq:sites6}. Periodize $\rho$ on the torus and put
$H_\rho=U*\rho$,
\[
 W_\rho=\tfrac12\int_{H_0}|\nabla H_\rho|^2
        =\pi\int_{H_0}H_\rho\rho .
\]
On $S_R^2$ each bump $\sigma_z(y)=P(|y-z|^2)$ has mass one
by \eqref{eq:Lambert}. Define $u_\rho$ by
\[
 -\Delta_g u_\rho=2\pi\mu_\rho,\qquad
 \mu_\rho=\sum_{z\in\mathcal Y}\sigma_z-1,\qquad \int u_\rho=0 .
\]
We suppress area elements. Smoothing changes the energy difference
by only $O(1)$,
\begin{equation}\label{eq:smooth6}
 \tfrac12\int|\nabla_g u_\rho|^2-NW_\rho
              =2\pi(E(X_N)-B_N)+O(1).
\end{equation}

Replace one pole at $z$ by $\sigma_z$. We compare the loss with
its flat counterpart in an embedded disk, allowing overlapping
bumps for later use in Section~\ref{sec:periodic}.
Let $t$ be chord distance to $z$ and $m(t)$ the mass of
$\rho$ in the planar disk of radius $t$. Put
\[
 \Phi_R(t)=\int_t^{b_0}\frac{1-m(s)}{s\,a_R(s)}\,\dd s
 \quad(t<b_0),\qquad \Phi_R(t)=0\quad(t\ge b_0).
\]
By \eqref{eq:flux}, $-\Delta_g\Phi_R=2\pi(\delta_z-\sigma_z)$.
Thus the old potential is the new one plus $\Phi_R$ up to a
constant. If $\nu$ denotes all other positive charges, expansion
of the square gives the loss in renormalized energy
\[
 \tfrac12\int^{\ren}|\nabla_g\Phi_R|^2
     +2\pi\int\Phi_R(\sigma_z-1)+2\pi\int\Phi_R\,\dd\nu .
\]
Here we integrate by parts on the new potential, smooth at $z$.
The cross term is locally integrable at the other poles. Their
counterterms cancel, leaving $\pi\log\epsilon$ for the half-energy
of $\Phi_R$.

In a flat disk the same calculation uses $a_R=1$. The first
two terms together differ from their flat value by $O(R^{-2})$.
Indeed $a_R^{-1}-1=O(t^2/R^2)$, so the potential changes by
$O(R^{-2})$ and the radial Dirichlet integrand
$\pi(1-m(t))^2/(t a_R(t))$ by $O(t/R^2)$. The radial area
element in both geometries is $2\pi t\,\dd t$, and the ratio of chord
to geodesic cutoffs tends to one.

The last term is nonnegative since $\Phi_R\ge0$. It vanishes
when $\nu$ gives no mass to the disk. In particular the isolated flat loss is $\Wt-W_\rho$,
as seen on $\mathbb T_\triangle$. Summing over the $N$ disjoint
bumps and using \eqref{eq:convert} proves \eqref{eq:smooth6}.

\subsection{A potential and its residual}
Let $\chi$ be zero up to $2D$, one from $3D$ onwards and linear
in between. Then $V=\chi(r)H_\rho(F)$, extended by zero for
$r\le2D$, is uniformly bounded and Lipschitz and equals
$H_\rho(F)$ on the complete cells. Completing the square as in
\eqref{eq:square} gives
\begin{equation}\label{eq:identity6}
 \tfrac12\int|\nabla_g u_\rho|^2
      =\underbrace{2\pi\int V\mu_\rho-\tfrac12\int|\nabla_g V|^2}
          _{\mathcal J(V)}
       +\tfrac12\|2\pi\mu_\rho+\Delta_g V\|_{-1}^2.
\end{equation}
Indeed the residual $-\Delta_g(u_\rho-V)$ has dual norm
$\|\nabla_g(u_\rho-V)\|_2$. We need $\mathcal J(V)=NW_\rho+O(R)$
and residual norm $O(\sqrt R)$. Thus we can afford first-order
errors in the residual but need second-order accuracy in the energy.

\subsection{Two estimates on one hexagon}
Fix $z\in\mathcal G$. For $|y-z|\le b_0$, Section~\ref{sec:fill} gives
$|\widetilde F_z(y)|\le 1.1\operatorname{dist}_g(z,y)<2b_0<p$
for large $R$. Thus $\sigma_z$ lies inside $C_z$. Cell interiors
are disjoint and the added bumps lie in $\{r\le3D\}\subset U_0$,
so $\mu_\rho=\sigma_z-1$ on $C_z$. Denote the contribution of
$C_z$ to $\mathcal J(V)$ by $\mathcal J_z$ and put
\[
 \mathcal R_z(\phi)=2\pi\int_{C_z}(\sigma_z-1)\phi
                  -\int_{C_z}\nabla_g V\cdot\nabla_g\phi .
\]
Each cell is neutral since $\int_{C_z}\sigma_z=|C_z|=1$. Thus
$\mathcal R_z(1)=0$. We claim
\begin{equation}\label{eq:local6}
 |\mathcal J_z-W_\rho|\le C\epsilon_z,\qquad
 |\mathcal R_z(\phi)|\le C\sqrt{\epsilon_z}\,
                    \|\nabla_g\phi\|_{L^2(C_z)} .
\end{equation}
Use $w=\widetilde F_z(y)$ on $C_z$ and write
$\phi_z(w)=\phi(y)$, $\rho_z(w)=\sigma_z(y)$ and $M(w)=dF_y dF_y^*$.
Area is preserved, so only the density and metric change.
By reflection symmetry $\partial_\nu H_\rho=0$ on each side
of $H_0$. Subtracting the flat weak equation and flat energy,
respectively, gives
\[
 \begin{aligned}
 \mathcal R_z(\phi)
 &=2\pi\int_{H_0}(\rho_z-\rho)\phi_z
    -\int_{H_0}(M-I)\nabla H_\rho\cdot\nabla\phi_z,\\
 \mathcal J_z-W_\rho
 &=2\pi\int_{H_0}(\rho_z-\rho)H_\rho
    -\tfrac12\int_{H_0}(M-I)\nabla H_\rho\cdot\nabla H_\rho .
 \end{aligned}
\]
Here we used $\int_{H_0}H_\rho=0$.

Put $B=M(0)-I$ and recall $\rho(w)=P(|w|^2)$.
Uniformly on the hexagon,
\begin{equation}\label{eq:linF}
 M(w)-I=B+O(\epsilon_z),\qquad
 \rho_z(w)-\rho(w)=-P'(|w|^2)\,w^\top B w+O(\epsilon_z).
\end{equation}
Indeed $|B|\le Ce_z$ and the variation of $M$ is $O(k_z)$.
For $v=\exp_z^{-1}y$, integrate $dF$ along the radial geodesic
in parallel frames to get $w=dF_z v+O(k_z)$. Thus
\[
 |y-z|^2=|v|^2+O(R^{-2})=w^\top(I+B)^{-1}w+O(k_z+R^{-2}),
\]
which proves the second expansion by Taylor's formula.

For the residual it suffices that both differences in
\eqref{eq:linF} are $O(\sqrt{\epsilon_z})$. Subtract the mean of
$\phi_z$ by neutrality. Poincar\'e on $H_0$ and
$\|\nabla\phi_z\|_2\le C\|\nabla_g\phi\|_{L^2(C_z)}$ give the
claimed bound.

For the energy, both linear terms involve the same symmetric
matrix $B$. Since $H_0$ and $H_\rho$ are invariant under the
six lattice rotations $Q$, changing variables $w\mapsto Qw$
and averaging replaces $B$ in both terms by
\[
 \tfrac16\sum_Q Q^\top B Q=\tfrac12(\operatorname{tr}B)I .
\]
Indeed the average is symmetric, commutes with rotation by
$\pi/3$ and has trace $\operatorname{tr}B$. Since
$\det(I+B)=(\det dF_z)^2=1$, $\operatorname{tr}B=-\det B=O(e_z^2)$.
This gives \eqref{eq:local6}.

\subsection{Summing over the cells and the gaps}\label{sub:sumcells}
By \eqref{eq:local6}, \eqref{eq:cellcost} and Cauchy--Schwarz,
\[
 \sum_{z\in\mathcal G}\mathcal J_z=(\#\mathcal G)W_\rho+O(R),
 \qquad
 \left|\sum_{z\in\mathcal G}\mathcal R_z(\phi)\right|
       \le C\sqrt R\,\|\nabla_g\phi\|_2 .
\]
The uncovered set $U_0$ has area $O(R)$ and contains all
$N-\#\mathcal G=O(R)$ added bumps. Boundedness of $V$ and its
gradient gives $\mathcal J(V)=NW_\rho+O(R)$ and bounds the
gradient term of the residual on $U_0$ by $C\sqrt R\,\|\nabla_g\phi\|_2$.

On each $U_i$ represent the excess $m_i-b_i$ by a multiple of
$\nu_i$. This splits the charge on $U_0$ into the rounding error
and neutral local terms,
\[
 \sum_i(m_i-b_i)\nu_i+\sum_i\xi_i,\qquad
 \xi_i=\sum_{z\in\mathcal B_i}\sigma_z-\mathbf1_{U_i}-(m_i-b_i)\nu_i .
\]
The first sum has dual norm $O(\sqrt R)$ by \eqref{eq:discretecost}.
Each $\xi_i$ has mean zero, bounded $L^2$ norm and support in
$B_i=B(p_i,6D)$. Subtracting the mean of $\phi$ on $B_i$ and
applying Poincar\'e in normal coordinates gives
$|\int\xi_i\phi|\le C\|\nabla_g\phi\|_{L^2(B_i)}$. The $O(R)$
balls have bounded overlap, so Cauchy--Schwarz gives the same
dual norm bound for the second sum. Thus
\begin{equation}\label{eq:residual7}
                  \|2\pi\mu_\rho+\Delta_g V\|_{-1}^2\le CR .
\end{equation}
Substituting into \eqref{eq:identity6} and \eqref{eq:smooth6}
proves Theorem~\ref{thm:energy6}. The list of Lemma~\ref{lem:round6}
now gives the upper bound in \eqref{eq:main}. Appendix~\ref{sec:bits}
constructs rational sites with the same bound in polynomial time.

\section{A ray extension of the triangular Green function}\label{sec:rays}

We return to the sector inequality, Theorem~\ref{thm:sector}.
To extend the lattice potential from the regular hexagon
while matching traces as in Section~\ref{sec:sphere}, we use
the ray coordinates of \cite[Sections~4--8]{OAI}, the distance
$r$ from the site and the full length $t$ of the ray.
Within a cell, adjacent sectors agree on $t$ along their common
ray. Across a cell edge, both sites give the same $r=t$.

In these coordinates Lemma~\ref{lem:boundary} reduces a variation
of the energy to data on one edge of the regular hexagon.
We determine the two multipliers in \eqref{eq:sectorbound} by
varying first an endpoint along the supporting line and then
the line itself.

\subsection{Green function and scaling}
Identify the plane with $\C$ and set
$\Lambda=a\Z[e^{i\pi/3}]$. Let $U$ have mean zero on $\R^2/\Lambda$
and solve $-\Delta U=2\pi(\delta_0-1)$. Write
\[
 \Ct=\lim_{x\to0}(U(x)+\log |x|),\qquad
 \gamma(r)=-\log r+\tfrac{\pi}{2}r^2,\qquad
 \kappa=\pi p^2 .
\]
For $m\ge1$ put
\begin{equation}\label{eq:modes}
 k_m=6m,\quad
 S_m=\sum_{\omega\in\Z[e^{i\pi/3}]\setminus\{0\}}\omega^{-6m},
 \qquad A_m=64^{-m}S_m,\qquad a_m=A_m/k_m .
\end{equation}
Reflection makes $S_m$ real. Take the polar axis toward a nearest
lattice point. For $0<r<a$ the expansion
(see also \cite[Section~5.1]{OAI}) is
\begin{equation}\label{eq:green}
 U-C_\triangle=\gamma(r)+
       \sum_{m\ge1}a_m(r/p)^{k_m}\cos(k_m\varphi).
\end{equation}
To identify the coefficients, differentiate three times to obtain
an absolutely convergent lattice sum. With
$\partial_\zeta=(\partial_x-i\partial_y)/2$,
\[
 -\partial_\zeta^3 U=\sum_{\ell\in\Lambda}(\zeta-\ell)^{-3}.
\]
Both sides are holomorphic off $\Lambda$ with identical principal
parts. Their difference is entire, periodic and odd, hence zero.
Since $U-\gamma$ is harmonic across zero, expansion gives its term
of degree $k\ge3$ as
$\operatorname{Re}\big(\zeta^k\sum_{\ell\ne0}\ell^{-k}\big)/k$.
Sixfold symmetry excludes every degree not divisible by six,
including one and two. Now use $p/a=1/2$.

\subsection{The two cutoffs}
On the regular edge $x=p$, the endpoint radius $t$ ranges from
$p$ at the midpoint to $R_0$ at the vertices. Each nonconstant angular mode
in \eqref{eq:green} is homogeneous in $r$, so its endpoint value
determines it along the ray. Moving the line inward from $d=p$
makes some rays shorter than $p$. Simply freezing the profile at
$t=p$ would destroy minimality of the regular sector, as we show
after \eqref{eq:choose}. We instead continue the profile analytically
a short distance past the midpoint before freezing it. On the
regular edge the endpoint values of the modes are polynomials in
$z=t^2/p^2-1=\tan^2\varphi$,
\[
 V_m(z)=a_m\sum_{j=0}^{k_m/2}(-1)^j\binom{k_m}{2j} z^j
       =a_m\operatorname{Re}(1+i\sqrt z)^{k_m}\quad (z\ge0).
\]
Continue these polynomials to $z<0$ and restore the radial factor.
For $T_0=p\sqrt{1-\sigma}\le t\le R_0$, set
\begin{equation}\label{eq:ray}
 H(r,t)=\gamma(r)+\sum_{m\ge1} V_m(z)(r/t)^{k_m},
 \qquad z=t^2/p^2-1,\quad 0<r\le t.
\end{equation}
This agrees with \eqref{eq:green} on the regular sector. The
cutoffs $T_0,R_0$ correspond to $z=-\sigma,B$, respectively.
For the remaining rays put
\begin{equation}\label{eq:freeze}
 H(r,t)=
 \begin{cases}
   H(r,T_0),&b\le t<T_0,\\
   H(\min\{r,R_0\},R_0),& t>R_0.
 \end{cases}
\end{equation}
Short rays use part of the profile at $T_0$. Long rays use the
vertex profile, extended by its endpoint value. Matching the traces
requires no smoothing at the cutoffs.

Absolute convergence at $m=1$ bounds all $S_m$. Since
$(1+\sqrt{|z|})^6/64<1$ near $[-\sigma,B]$, the correction to
$\gamma$ in \eqref{eq:ray} converges normally in a complex
neighborhood of $[-\sigma,B]\times[0,1]$ in $(z,v)$, $v=r/t$.
It starts at $v^6$. This gives local Lipschitz continuity across both
cutoffs and \eqref{eq:sing}, since $|\tan\varphi|\le D/b$ for $t\le D$.

\subsection{Energy along a ray}
In a sector with fixed $d$ the ray length $t=d\sec\varphi$
varies with the angle. Put $t=p\sqrt{1+z}$ and $h(z)=H(t,t)$.
To subtract the area and angle terms of \eqref{eq:sectorbound}
one ray at a time, define
\begin{align}
 F(z)&=-2\pi\int_0^t H(r,t)r\,\dd r
 -\tfrac12\lim_{\epsilon\downarrow0}
       \left(\int_\epsilon^t H_r^2 r\,\dd r+\log\epsilon\right)
 -\lambda t^2/2-\mu,\label{eq:F}\\
 e(z)&=\tfrac12\int_0^t (t\partial_tH(r,t))^2\,\frac{\dd r}{r}.
 \label{eq:e}
\end{align}
Here $\lambda,\mu$ are still free. The radial energy enters $F$.
The angular energy comes from the dependence of $H$ on $t$, so in
\eqref{eq:e} we differentiate at fixed $r$. On $[-\sigma,B]$ we
use \eqref{eq:ray} even for derivatives at the endpoints. Outside,
$e=0$ by \eqref{eq:freeze}. Thus $e$ can jump at $-\sigma$,
whereas $F$ is continuous across both cutoffs.

On the branch \eqref{eq:ray}, $F$ is real analytic in $z$.
Indeed, in the variable $v=r/t$ the limit in \eqref{eq:F} is
$\log t+\int_0^1[(tvH_r(tv,t))^2-1]\,\dd v/v$.
The numerator is analytic in $(z,v)$ and vanishes to order two
at $v=0$. In the first integral, $H(tv,t)+\log v$ is analytic
up to $v=0$.

For $y=d^2/p^2-1\ge-3/4$ set
\begin{equation}\label{eq:f}
 z=(1+y)\sec^2\varphi-1,\qquad
 f_y(\varphi)=F(z)-e(z)\tan^2\varphi .
\end{equation}
Since $\dd t/\dd\varphi=t\tan\varphi$, polar integration gives
\begin{equation}\label{eq:reduce}
 J(T)-\lambda |T|-\mu\theta
             =\int_{-\alpha}^{\beta} f_y(\varphi)\,\dd\varphi .
\end{equation}
To compute $e$ on $[-\sigma,B]$ put
\[
 P_m(z)=\sum_{j\ge0}(-1)^j\binom{6m}{2j+1}z^j,\qquad
 q(z,v)=\sum_{m\ge1} A_m P_m(z)v^{6m}.
\]
The finite sum $P_m$ equals
$\operatorname{Im}(1+i\sqrt z)^{6m}/\sqrt z$ for $z>0$.
Differentiation gives $2(1+z)V_m'-k_mV_m=-A_m P_m$, hence
\begin{equation}\label{eq:q}
 t\partial_t H=-q(z,r/t),\qquad
 e(z)=\tfrac12\int_0^1 q(z,v)^2\,\frac{\dd v}{v},\qquad e(B)=0 ,
\end{equation}
the last assertion following from $6\arctan\sqrt B=\pi$.

\subsection{The boundary variation}
On the regular sector $y=0$ and the angular density is $F-ze$.
The Poisson equation expresses $(F+ze)'$, with the angular
term reversed, in terms of boundary data alone. In
Section~\ref{sec:scalar} this boundary stress will determine
how the integral changes as the supporting line moves.

\begin{lemma}\label{lem:boundary}
On $[-\sigma,B]$, using the analytic branch \eqref{eq:ray}
and taking derivatives from inside the interval at its endpoints,
we have
\begin{align}
 (F+ze)'&=W(z),\qquad W(z)=-\kappa h(z)-z h'(z)^2-\lambda p^2/2 ,
     \label{eq:stress}\\
 -2h'(z)&=q(z,1). \label{eq:edgeq}
\end{align}
\end{lemma}

\begin{proof}
Take $d=p$, $0<\varphi<\pi/6$, so $z=\tan^2\varphi$.
Write $t=p\sec\varphi$ and $u(r,\varphi)=H(r,t)=U-\Ct$.
Multiplying the polar equation $(r u_r)_r+u_{\varphi\varphi}/r=2\pi r$
by $u_\varphi$ and using the product rule gives
\[
 \partial_\varphi\underbrace{\left(-(2\pi u+\lambda)r
   -\tfrac12 r u_r^2+\tfrac1{2r}u_\varphi^2\right)}_{L}
       =-\partial_r(r u_r u_\varphi).
\]
The angular term in $L$ has the opposite sign to that in the dual energy.
Using $u_\varphi=t\tan\varphi\,H_t$, we obtain
\[
 F+ze=-\mu+\lim_{\epsilon\downarrow0}\left(
       \int_\epsilon^t L\,\dd r-\tfrac12\log\epsilon\right).
\]
On differentiating the truncated integral, the lower flux
$r u_r u_\varphi=O(r^6)$ vanishes locally uniformly as $\epsilon\downarrow0$.
Reflection across $x=p$ gives $t u_r=\tan\varphi\,u_\varphi$
at $r=t$. Thus, with $t'=t\tan\varphi$,
\[
 \frac{\dd}{\dd\varphi}(F+ze)
   = t'L(t,\varphi)-t u_r u_\varphi
   = tt'\big(-2\pi h-\tfrac12|\nabla u|^2-\lambda\big) .
\]
The gradient at the endpoint is tangent to the edge, whose coordinate
is $p\sqrt z$. Thus $|\nabla u|^2=4zh'(z)^2/p^2$.
Using $tt'=(p^2/2)\,\dd z/\dd\varphi$ gives \eqref{eq:stress}.

Reflection also gives
$\dd h/\dd\varphi=t'u_r+u_\varphi=(1+z)u_\varphi$.
Substituting $u_\varphi=-\tan\varphi\,q(z,1)$ and
$\dd z/\dd\varphi=2\tan\varphi(1+z)$ proves \eqref{eq:edgeq}.
Both identities extend to $[-\sigma,B]$ by analyticity of \eqref{eq:ray}.
\end{proof}

Reflecting a half-sector across its normal doubles its integral.
For the regular sector to minimize \eqref{eq:reduce}, the half-sector
integral must therefore be stationary in both variables. First keep the line
fixed and vary the endpoint angle in
\eqref{eq:reduce}. The derivative is $f_0(\pi/6)=F(B)$, since
$e(B)=0$. For each $\lambda$ choose $\mu$ so that $F(B)=0$.
Moving the line will fix $\lambda$ in \eqref{eq:choose}.
Lemma~\ref{lem:boundary} now gives
\begin{equation}\label{eq:A}
 \A(z)=\int_z^B W(\xi)\,\dd\xi,\qquad
 F(z)=-\A(z)-ze(z)\quad(-\sigma\le z\le B).
\end{equation}
Threefold symmetry at the vertex gives $h'(B)=0$.
Outside $[-\sigma,B]$, \eqref{eq:freeze} leaves only the upper
limit in \eqref{eq:F} to differentiate, giving
\begin{align}
 F(z)&=(z-B) W(B) &&(z>B),\label{eq:right}\\
 F'(z)&=-\kappa h(z)-\tfrac14p^2 H_r(t,T_0)^2-\lambda p^2/2
                &&(z<-\sigma).\label{eq:left}
\end{align}
We use $(F+ze)'=W$ only on $[-\sigma,B]$ to avoid differentiating
across the jump at $-\sigma$.

\section{Minimizing the sector integral}\label{sec:scalar}

By \eqref{eq:reduce} we must minimize the integral of $f_y$ over
both the position of the line and the angular interval. The circle
of radius $R_0$ separates these choices. At each intersection we
have $z=B$, so $F(B)=e(B)=0$ makes the angular density vanish
there for \emph{every} line meeting the circle.

We first move the line while integrating from the normal ray
to this stationary endpoint. We then free the endpoints.
An interval containing the normal splits into two half-sectors
by evenness of $f_y$. An interval missing the normal gives a
difference of integrals and requires a separate bound on the
negative part of $f_y$ (Figure~\ref{fig:two}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.93cm,y=.93cm,font=\small,thick]
\foreach \shift/\bottom/\top in {0/-1.05/1.3,8/.61/1.75}{
\begin{scope}[xshift=\shift cm]
\draw[thin,gray!80] (-.05,0)--(4.9,0) (4,-1.23)--(4,1.93);
\draw[thin,gray] (3.82,0)--(3.82,.18)--(4,.18);
\draw[deep] (4,\bottom)--(0,0)--(4,\top);
\draw[sea,line width=1.4pt] (4,\bottom)--(4,\top);
\fill[deep] (0,0) circle (1.3pt) node[left] {$O$}
            (4,0) circle (1.2pt) node[below right] {$P$};
\fill[sea] (4,\bottom) circle (1.5pt) node[right] {$-\alpha$}
           (4,\top) circle (1.5pt) node[right] {$\beta$};
\node[below] at (2,0) {$d$};
\end{scope}}
\node at (2,-1.73) {$\displaystyle\int_0^\alpha f_y+\int_0^\beta f_y$};
\node at (10.6,-1.73) {$\displaystyle\int_0^\beta f_y-\int_0^{-\alpha}f_y$};
\end{tikzpicture}
\caption{The endpoint labels give the signed angles measured from $OP$.
A lower bound on each primitive suffices on the left. The difference
on the right requires control of the negative part on a half-axis.}
\label{fig:two}
\end{figure}

\subsection{Moving the line with one endpoint on the circle}
In units of $p$, the supporting line has first coordinate
$d/p=\sqrt{1+y}$. At height $s=(d/p)\tan\varphi$ above the foot
of the normal, the squared radius is $1+z$. From the foot to the
circle of radius $R_0/p=\sqrt{1+B}$, Pythagoras gives
\[
 z=y+s^2,\qquad 0\le s\le\sqrt{B-y}.
\]
For $-3/4\le y\le B$ set
\begin{equation}\label{eq:I}
 \phi_y=\arccos\sqrt{\frac{1+y}{1+B}},\qquad
 I(y)=\int_0^{\phi_y} f_y(\varphi)\,\dd\varphi.
\end{equation}
The regular half-sector has $y=0$ and $\phi_0=\pi/6$.
Our first goal is to show that $I$ has its minimum there.

In the angle variable the jump of $e$ moves as $y$ varies.
To hold the jump fixed at $z=-\sigma$ when differentiating $I$,
use $z$ as the integration variable.
For $y\le z\le B$ put
\[
 \tau_y(z)=\sqrt{\frac{z-y}{1+y}}=\tan\varphi,\qquad
 \theta_y(z)=\arctan\tau_y(z).
\]
Using $\dd z=2(1+z)\tau_y(z)\,\dd\varphi$ and integrating the
$F$ term by parts with $F(B)=\theta_y(y)=0$, we obtain
\begin{align*}
 I(y)&=\int_y^B\left(\frac{F(z)}{\tau_y(z)}-e(z)\tau_y(z)\right)
                   \frac{\dd z}{2(1+z)}\\
     &=-\int_y^B\left(F'(z)\theta_y(z)
                 +\frac{e(z)\tau_y(z)}{2(1+z)}\right)\dd z .
\end{align*}
Now $\partial_y\theta_y(z)=-1/(2\sqrt{1+y}\sqrt{z-y})$ and
$\partial_y\tau_y(z)=(1+z)\partial_y\theta_y(z)/(1+y)$.
After differentiation we return to the height $s=\sqrt{z-y}$,
which cancels the square-root singularity at the foot. This gives
\begin{equation}\label{eq:Iprime}
 \sqrt{1+y}\,I'(y)=
 \int_0^{\sqrt{B-y}}\left(F'(z)+\frac{e(z)}{2(1+y)}\right)\dd s,
 \qquad z=y+s^2.
\end{equation}
To justify differentiation, extend both kernels $\theta_y,\tau_y$
by zero for $y>z$. They vanish at $y=z$ and are absolutely
continuous in $y$ with integrable derivatives on the triangle.
Fubini gives absolute continuity of $I$ and \eqref{eq:Iprime}
almost everywhere. Extend the $s$-integrand by zero to
$[0,\sqrt{B+3/4}]$. It is bounded. As $y\to y_0$ it converges
pointwise except possibly where $y_0+s^2$ equals $B$ or $-\sigma$.
Dominated convergence gives continuity of the right side, so
\eqref{eq:Iprime} holds throughout the interior.

\subsection{Recovering the boundary stress}
At $y=0$ the integrand in \eqref{eq:Iprime} differs from the
boundary stress $W=(F+ze)'$ by a total derivative. Indeed,
$z=s^2$, so we recover $W$ by adding
$\tfrac12 e+s^2e'=\tfrac12\,\dd(se)/\dd s$ to the integrand.
For a moving line the jump at $-\sigma$ could contribute an
interior boundary term. To avoid it, continue $e$ by its value
at the cutoff \emph{only in the added term}, writing
$\widetilde e(z)=e(\max\{-\sigma,z\})$.
Then $s\widetilde e(y+s^2)$ is continuous, piecewise smooth and
zero at both endpoints. Adding half its derivative to the
integrand of \eqref{eq:Iprime} gives
\begin{equation}\label{eq:Gy}
 \sqrt{1+y}\,I'(y)=\int_0^{\sqrt{B-y}}G_y(y+s^2)\,\dd s ,
\end{equation}
where, on substituting $s^2=z-y$ and using \eqref{eq:stress},
we obtain
\begin{equation}\label{eq:IW}
 G_y(z)=\begin{cases}
 W(z)-y\left(e'(z)+\dfrac{e(z)}{2(1+y)}\right),&-\sigma<z<B,\\[4pt]
 F'(z)+\tfrac12e(-\sigma),&z<-\sigma .
 \end{cases}
\end{equation}
Values at the two cutoffs do not affect the integral. In
particular $G_0=W$ on $(0,B)$. To make the regular half-sector
stationary under motion of the line we require
\begin{equation}\label{eq:choose}
 I'(0)=\int_0^{\sqrt B}W(s^2)\,\dd s=0 .
\end{equation}
This fixes $\lambda$ uniquely by \eqref{eq:stress}.

\smallskip
\noindent\textit{Why freezing at the midpoint fails.}
Suppose instead that we set $H_{\rm fr}(r,t)=H(r,p)$ for $t<p$
and leave all longer rays unchanged. Denote the resulting
quantities by a subscript $\mathrm{fr}$. Formula~\eqref{eq:Iprime}
still holds, now with the jump at zero. Thus $I_{\rm fr}'(0)=I'(0)$.
The endpoint condition $F(B)=0$ is also unchanged, so the two
stationarity conditions force the same multipliers.

At the midpoint $H_r(p,p)=0$ by reflection. Differentiating the
frozen integral as in \eqref{eq:left} gives
$F_{\rm fr}'(0^-)=W(0)$, whereas \eqref{eq:stress} gives
$F'(0)=W(0)-e(0)$. For $y=-u$ with $0<u<\sigma$, the integrands
in \eqref{eq:Iprime} differ only for $0\le s<\sqrt u$, where
$z=s^2-u$ and $e_{\rm fr}(z)=0$. Hence
\[
 \sqrt{1-u}\,(I_{\rm fr}'-I')(-u)
 =\int_0^{\sqrt u}\left(F_{\rm fr}'(z)-F'(z)
                        -\frac{e(z)}{2(1-u)}\right)\dd s
 =\tfrac12 e(0)\sqrt u+O(u^{3/2}).
\]
The original $I$ is smooth near zero by \eqref{eq:Iprime} on the
analytic branch, so $I(-u)-I(0)=O(u^2)$ by \eqref{eq:choose}.
Integrating towards the left gives
\[
 I_{\rm fr}(-u)-I_{\rm fr}(0)
       =-\tfrac13 e(0)u^{3/2}+O(u^2)<0
\]
for small $u>0$. Indeed $q(0,v)=6A_1v^6+O(v^{12})$ with
$A_1>0$ by Appendix~\ref{sec:bounds}, so $e(0)>0$ by \eqref{eq:q}.
Taking $\alpha=\beta=\phi_{-u}$ gives a value below the regular
one even before imposing the two penalties.

\smallskip

For $z\ge0$ the comparison uses the increase of $W$ and the
decay of $e$. For $z<0$ we compare directly with the stress at
the midpoint. Appendix~\ref{sec:bounds} proves these estimates.
Terminating decimals denote rational numbers.
\begin{lemma}\label{lem:data}
The ratio $e(z)/(1-3z)^2$ is nonincreasing on $[-\sigma,B)$.
On $[0,B)$ it lies between $.008$ and $.014$, with value above
$.012$ at zero. In particular
\begin{equation}\label{eq:edecay}
 e'(z)\le-\frac6{1-3z}e(z)\le-\frac{16}3 e(z)
                         \qquad(-\sigma<z<B).
\end{equation}
On $[0,B]$ we have
\begin{equation}\label{eq:WU}
 \tfrac3{20}(1-9z^2)\le W'(z)\le\tfrac14(1-9z^2).
\end{equation}
On the continuation we have, at points of differentiability,
\begin{equation}\label{eq:Gleft}
 G_y(z)\le W(0)\qquad(-3/4\le y\le z<0).
\end{equation}
For $-\sigma\le z\le0$,
\[
           W(z)\ge W(0)-.31|z|,\qquad e(0)\le e(z)<.019 .
\]
\end{lemma}

\subsection{The minimizing half-sector}
The half-bases in \eqref{eq:Gy} and \eqref{eq:choose} have
different lengths. To compare $I'(y)$ with $I'(0)$, pair points
at the same fraction of the distance from the foot to the circle
(Figure~\ref{fig:pair}). For $y<B$ this fraction is
\[
 v=\frac{s}{\sqrt{B-y}}=\frac{\tan\varphi}{\tan\phi_y}.
\]
At that fraction the regular and moving values of $z$ are
\begin{equation}\label{eq:pair}
 z_0=Bv^2,\qquad z=y+(B-y)v^2,\qquad z-z_0=y(1-v^2).
\end{equation}
Thus the radius of each interior point increases or decreases
with that of the foot. This ordering gives the stress comparison
a single sign.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=4.45cm,y=4.45cm]
\draw[gray,->] (-.04,0)--(1.245,0);
\draw[gray,thick] plot[domain=0:59,samples=40]
 ({1.1547005*cos(\x)},{1.1547005*sin(\x)})
 node[above left,black] {$R_0/p$};
\draw[thin,sea] (0,0)--(.8,.4163332);
\draw[thin,deep] (0,0)--(1,.2886751);
\fill[black] (0,0) circle(1.4pt) node[below] {$O$};
\draw[sea] (.8,0) node[below,black] {$d/p$}--(.8,.8326664);
\draw[deep] (1,0) node[below,black] {$1$}--(1,.5773503);
\draw[sea,line width=1.55pt] (.8,0)--(.8,.4163332);
\draw[deep,line width=1.55pt] (1,0)--(1,.2886751);
\fill[sea] (.8,.4163332) circle(1.95pt) node[above left] {$P_y$}
 (.8,.8326664) circle(1.4pt);
\fill[deep] (1,.2886751) circle(1.95pt) node[below right,inner sep=1.8pt] {$P_0$}
 (1,.5773503) circle(1.4pt);
\end{scope}
\begin{scope}[xshift=8.13cm,yshift=1.92cm,x=5.35cm,y=5.45cm]
\draw[gray,->] (-.05,0)--(1.12,0) node[right,black] {$v^2$};
\draw[gray,->] (0,-.4)--(0,.45) node[above,black] {$z$};
\draw[gray,densely dashed] (1,0) node[below,black] {$1$}--(1,.3333333);
\draw[gray!90!black,thick,dashed] (0,.16) node[left] {$y>0$}--(1,.3333333);
\draw[deep,thick] (0,0) node[left] {$y=0$}--(1,.3333333);
\draw[sea,thick] (0,-.36) node[left] {$y<0$}--(1,.3333333);
\draw[gray,densely dotted] (.25,-.1866667)--(.25,.0833333);
\fill[sea] (.25,-.1866667) circle(1.95pt) node[below] {$P_y$};
\fill[deep] (.25,.0833333) circle(1.95pt) node[above left,inner sep=1.9pt] {$P_0$};
\fill[black] (1,.3333333) circle(1.65pt) node[above] {$(1,B)$};
\end{scope}
\end{tikzpicture}
\caption{The points $P_y$ and $P_0$ bisect their half-bases,
so $v=1/2$. The graphs of $z=t^2/p^2-1$ against $v^2$ are lines
through $(1,B)$. Their order is determined by their intercepts.}
\label{fig:pair}
\end{figure}

\begin{lemma}\label{lem:I}
The function $I$ is strictly decreasing for $y\le0$ and
strictly increasing for $y\ge0$ in its domain. More precisely,
\begin{equation}\label{eq:quadratic}
 I(y)-I(0)\ge\frac1{400}\min\{y^2,\sigma^2\}
                 \qquad(-3/4\le y\le B).
\end{equation}
\end{lemma}

\begin{proof}
For $-3/4<y<B$ use the pairing \eqref{eq:pair}.
By \eqref{eq:choose}, $W(z_0)$ has zero mean on $0\le v\le1$.
Hence
\begin{equation}\label{eq:meanstress}
 I'(y)=\sqrt{\frac{B-y}{1+y}}\int_0^1
                 \big(G_y(z)-W(z_0)\big)\,\dd v .
\end{equation}
The integrand has the sign of $y$ almost everywhere. For $z>0$,
\eqref{eq:IW} gives
\[
 G_y(z)-W(z_0)=
  W(z)-W(z_0)-y\left(e'(z)+\frac{e(z)}{2(1+y)}\right).
\]
By \eqref{eq:pair} and strict increase of $W$, the difference
$W(z)-W(z_0)$ has the sign of $y$. The correction has the same
weak sign by
\eqref{eq:edecay}, since $1/(2(1+y))\le2$.
If $z<0$ then $y<0$, and \eqref{eq:Gleft} gives
$G_y(z)\le W(0)<W(z_0)$ for $v>0$.

To quantify the gain, suppose $|y|\le\sigma$ and restrict to
$1/3\le v\le1/2$. Then $z\ge0$ since $v^2\ge\sigma/(B+\sigma)=1/9$,
and $z,z_0\le1/8$. Here $W'\ge1/10$ by \eqref{eq:WU}, so the
stress difference alone gives
\[
 |I'(y)|\ge
 \sqrt{\frac{B-\sigma}{1+\sigma}}\,\frac16\cdot\frac1{10}
       \cdot\frac34 |y|\ge |y|/200 .
\]
Integration, monotonicity and continuity at the endpoints give
\eqref{eq:quadratic}.
\end{proof}

\subsection{Free endpoints}
Fix the line and vary the endpoint. We show that on the positive
half-axis $f_y$ is negative on at most one interval, ending at
the circle whenever it exists. Since $e\ge0$ vanishes outside
$[-\sigma,B)$, it suffices to show that $F$ has a single negative
interval containing this range.

To estimate $F(0)=-\A(0)$ from \eqref{eq:WU}, integrate $1-9z^2$
and subtract the mean of its primitive $z-3z^3$ along the
regular half-base. This mean is $B/3-3B^3/7=2/21$, so put
\[
 W_0(z)=z-3z^3-\tfrac{2}{21},\qquad
 \A_0(z)=\int_z^B W_0(u)\,\dd u
       =\tfrac{11}{756}+\tfrac{2z}{21}-\tfrac{z^2}{2}+\tfrac{3z^4}{4}.
\]
By \eqref{eq:choose} and \eqref{eq:WU}, $W-\tfrac3{20}W_0$ and
$\tfrac14 W_0-W$ are nondecreasing with zero mean for the measure
$\dd u/\sqrt u$ on $[0,B]$. Any such function $T$ satisfies
$T(0)\le0\le T(B)$ and $\int_z^B T(u)\,\dd u\ge0$ by Chebyshev's integral
inequality applied to $T$ and $\sqrt u\,\mathbf 1_{u\ge z}$.
It follows that for $0\le z\le B$,
\begin{equation}\label{eq:moments}
 .014<-W(0)<.024,\quad
 \tfrac3{20}\A_0(z)\le\A(z)\le\tfrac14\A_0(z),\quad
 .00218<\A(0)<.0037.
\end{equation}

Here $(3/20)\A_0(0)=11/5040>.00218$.
On $[0,B]$, $\A$ is concave with $\A(0)>0$ and $\A(B)=0$,
so $F=-\A-ze<0$ on $[0,B)$.

For $z<0$ put $y=z$ in \eqref{eq:IW}. Above the cutoff this
cancels the term $ze'$ in $W=(F+ze)'$, giving
$\left.G_y(z)\right|_{y=z}-F'(z)=(2+z)e(z)/(2(1+z))$.
Below it the difference is $e(-\sigma)/2$. Both are at least
$e(0)/2$, so
\eqref{eq:Gleft} gives $F'(z)\le W(0)-e(0)/2<-.02$ almost everywhere.
Hence $F(-1/5)>-.0037+.02/5>0$, while
\eqref{eq:A} and Lemma~\ref{lem:data} give
\[
 \begin{aligned}
 -F(-\sigma)&=\A(0)+\int_{-\sigma}^0 W(z)\,\dd z-\sigma e(-\sigma)\\
 &\ge .00218-\sigma(.024+.31\sigma/2+.019)
 >1.19\cdot10^{-4}>10^{-4}(B+\sigma).
 \end{aligned}
\]
Thus $F$ crosses zero exactly once below $0$. Since
$W(B)\ge\tfrac3{20}W_0(B)=2/105>0$,
\eqref{eq:right} gives $F>0$ beyond $B$. Writing $y_c\in(-1/5,-\sigma)$
for the first zero, we have
\begin{equation}\label{eq:negative}
 F(y_c)=F(B)=0,\qquad F(z)<0\quad\Longleftrightarrow\quad y_c<z<B .
\end{equation}
Consequently $f_y(\varphi)<0$ exactly when $y_c<z(\varphi)<B$.
On the positive half-axis $z$ increases from $y$ to infinity.
The primitive starting at the normal can therefore attain its
minimum only at the normal or at $z=B$. Hence
\begin{equation}\label{eq:free}
 \min_{0\le\theta<\pi/2}\int_0^\theta f_y(\varphi)\,\dd\varphi
   =\begin{cases}
      \min\{0,I(y)\},&y\le B,\\
      0,&y>B .
    \end{cases}
\end{equation}

\subsection{The cost of moving the endpoints}
\begin{proof}[Proof of Theorem~\ref{thm:sector}]
Write $C_*=-I(0)$, $K=-2C_*$ and $P_0(y)=\min\{y^2,\sigma^2\}/400$.
The two cases in Figure~\ref{fig:two} require different estimates.
For intervals missing the normal we need an explicit lower bound
on $C_*$. With $x=\tan\varphi$, \eqref{eq:A},
\eqref{eq:moments} and Lemma~\ref{lem:data} give
\begin{align}
 C_*&=\int_0^{\sqrt B}\frac{\A(x^2)+2x^2e(x^2)}{1+x^2}\,\dd x
 \notag\\
 &\ge\int_0^{\sqrt B}(1-x^2)
 \left(\tfrac3{20}\A_0(x^2)+.016x^2(1-3x^2)^2\right)\dd x
 >.00139 .\label{eq:Cstar}
\end{align}
The polynomial integral equals $448\sqrt3/556875$.

If the interval contains the normal and $y\le B$, evenness,
\eqref{eq:free} and Lemma~\ref{lem:I} give
\[
 \int_{-\alpha}^{\beta} f_y(\varphi)\,\dd\varphi
 \ge 2\min\{0,I(y)\}\ge K+2P_0(y).
\]
For $y>B$ the integrand is nonnegative.

An interval missing the normal collects at most the negative
mass on one half-axis. For $y_c\le y\le B$ this mass is
$-I(y)\le C_*$. For $y\le y_c$ the interval can omit the initial
positive contribution to $I(y)$, so we estimate the negative
mass directly on the fixed interval in $z$ from \eqref{eq:negative}.
Changing variables as for $I(y)$ gives its mass as
\begin{equation}\label{eq:PQ}
 P(y)+Q(y)=\int_{y_c}^B
 \left[\frac{-F(z)}{\tau_y(z)}+e(z)\tau_y(z)\right]
                        \frac{\dd z}{2(1+z)} .
\end{equation}
Here $P,Q$ denote the two terms in order. At $y=y_c$ the
integrand extends continuously by zero at the lower endpoint,
since $e$ vanishes near $y_c$ and smoothness of $F$ with
$F(y_c)=0$ gives $-F(z)/\tau_{y_c}(z)=O(\sqrt{z-y_c})$.
Moving the line
inward increases $\tau_y$, decreasing $P$ but increasing $Q$.
We retain this dependence through the single factor $T_y=\tau_y(B)$
by bounding the ratio $\tau_y(z)/T_y$. As $y$ decreases
from $y_c$ to $-3/4$, the fraction of the half-base traversed
at fixed $z$ increases. Thus
\[
 \frac{\tau_{y_c}(z)}{T_{y_c}}\le
 \frac{\tau_y(z)}{T_y}=\sqrt{\frac{z-y}{B-y}}
 \le\sqrt{\frac{z+3/4}{B+3/4}} .
\]
Since $P(y_c)\le-I(y_c)\le C_*$ and $y_c>-1/5$, the left bound gives
$P(y)\le T_{y_c}C_*/T_y\le\sqrt{2/3}\,C_*/T_y$.
On $[-\sigma,B]$ the right bound divided by $1+z$ decreases
from $\sqrt{4896/6877}<.85$. By Lemma~\ref{lem:data} and
\eqref{eq:Cstar},
\[
 Q(y)\le .425 T_y\int_{-\sigma}^B e(z)\,\dd z
 \le .425 T_y\left(\frac{.019}{24}+\frac{.014}{9}\right)
 <.72 T_y C_* .
\]
Now $1/\sqrt3\le T_y\le\sqrt{13/3}<25/12$.
The convex function $.82/T+.72T$ is less than $1.90$ at both
ends of $[1/\sqrt3,25/12]$. Hence $P+Q<1.90 C_*$.

Put $P_*=\sigma^2/400$. Since $D_T<8\pi^2/9<9$, we have
$P_0(y)+c_{\rm ang}D_T\le 2P_*$. An interval missing the normal
therefore satisfies the claim, as its integral is at least
$K+.10C_*>K+2P_*$ by \eqref{eq:Cstar}. The same bound $K+2P_*$
holds for $y>B$ by nonnegativity and for intervals containing the
normal with $\sigma\le |y|$ and $y\le B$ by the two half-sector bounds.

It remains to treat $|y|\le\sigma$ and $\alpha,\beta\ge0$.
Here the radial gain can be arbitrarily small, so we estimate
the cost of moving each endpoint away from $\phi_y$.
On $0\le\varphi<\pi/2$ the density $f_y$
changes sign from negative to positive at $\phi_y$ by
\eqref{eq:negative}. We claim
\[
 |f_y(\varphi)|\ge 10^{-4}|z-B|.
\]
For $-\sigma\le z\le0$ this follows from
$-f_y\ge-F(z)\ge-F(-\sigma)>10^{-4}(B+\sigma)$.
For $0\le z\le B$, concavity gives
$-f_y\ge\A(z)\ge(1-z/B)\A(0)$, and $\A(0)>.00218$.
For $z>B$ use \eqref{eq:right} and $W(B)\ge2/105$.

Write $m_y=\sqrt{(1+y)(B-y)}$. Then
$m_y\ge\sqrt{(1-\sigma)(B-\sigma)}>1/2$ and
\[
 |z-B|=(1+y)|\tan^2\varphi-\tan^2\phi_y|
       \ge m_y|\varphi-\phi_y|,\qquad
 |\phi_y'|=1/(2m_y)<1 .
\]
Integrating on either side of $\phi_y$ gives
\[
 \int_0^t f_y(\varphi)\,\dd\varphi-I(y)
       \ge (t-\phi_y)^2/40000\qquad(0\le t<\pi/2).
\]
Put $S=(\alpha-\phi_y)^2+(\beta-\phi_y)^2$. The bound
$|\phi_y-\pi/6|\le |y|$ gives $D_T\le2S+4y^2$.
Since $2c_{\rm ang}\le 1/40000$ and $4c_{\rm ang}\le 1/400$,
\eqref{eq:quadratic} gives
\[
 \int_{-\alpha}^{\beta}f_y(\varphi)\,\dd\varphi
 \ge K+2P_0(y)+S/40000
 \ge K+P_0(y)+c_{\rm ang}D_T ,
\]
which proves \eqref{eq:sectorbound} by \eqref{eq:reduce}.

For $d=p$ and $\alpha=\beta=\pi/6$, each half contributes $I(0)$.
Six such sectors form the regular hexagon of area one, where
$H_T=U-\Ct$ and $\int U=0$. Integrate by parts on the lattice
torus with a disk of radius $\epsilon$ removed. The bulk term
$-2\pi\int U$ tends to zero. On the inner boundary the outward
normal points toward the pole, so $\int U\partial_\nu U$ equals
$2\pi(-\log\epsilon+\Ct)+o(1)$. After the subtraction in
\eqref{eq:dual}, the Dirichlet term therefore contributes
$-\pi\Ct$. Thus
\[
 6K+\lambda+2\pi\mu=2\pi\Ct-\pi\Ct=\pi\Ct=\Wt,
\]
where the last equality is verified in Lemma~\ref{lem:constant}.
The regularity assertions were proved after \eqref{eq:freeze}.
\end{proof}

\smallskip
\noindent\textit{The radial estimate for minimizers.}
The angular term in \eqref{eq:sectorbound} will be used on
flat tori. For the spherical minimum, the calibration and interval
bounds of
\cite[(5.15), (5.17) and Sections~7.4--7.9]{OAI} would already give
a penalty $c\min\{(d-p)^2,1\}$ for supporting lines at distance
$d\ge0.28209$. Near the regular half-sector the Hessian of the
primitive is positive definite almost everywhere, with bounded
trace and determinant bounded away from zero. Indeed
$\lambda_{\min}(M)\ge\det M/\operatorname{tr}M$ for a positive
definite $2\times2$ matrix $M$, so the $W^{2,\infty}$ primitive
is uniformly convex there. Elsewhere the inequalities have strict
margins, including for intervals missing the normal ray, and the
tail is positive. Since $0.28209<1/(2\sqrt\pi)$, this would suffice
for the spherical lower bound by Lemma~\ref{lem:scale}.

\section{Quantitative stability on flat tori}\label{sec:periodic}

The sector inequality requires $d\ge b$ and truncates the radial
penalty for large $d$. We remove both restrictions on a flat
torus. For related periodic comparisons see \cite{MS,OAI}.

For a finite nonempty set $Y$ on the torus use the Voronoi
diagram of its full planar lift. Each positive-length edge gives
one sector \eqref{eq:sector} on each side, with $d$ half the
distance between the sites. Count sectors and vertices per period,
with multiplicity in the lift. Let $\mathcal T_Y$ be the set of
sectors, $S_Y=\#\mathcal T_Y$, and $j_v(Y)$ the number of cells
meeting at $v$. Recall $D_T=(\alpha_T-\pi/6)^2+(\beta_T-\pi/6)^2$.

\begin{theorem}\label{thm:torus}
Let $\mathbb T$ be a flat two-torus of integer area $n\ge1$.
For a set $X$ of $n$ distinct points let $u$ have mean zero and
$-\Delta u=2\pi(\sum_{z\in X}\delta_z-1)$. Define $\W_{\mathbb T}$
by the first limit in \eqref{eq:energy} on $\mathbb T$ with $n$ poles.
There is an absolute $c>0$ such that
\begin{equation}\label{eq:torusstability}
 \W_{\mathbb T}(u)-n\Wt\ge c\left[
 \sum_{T\in\mathcal T_X}\big((d_T-p)^2+D_T\big)
       +\sum_v(j_v(X)-3)\right].
\end{equation}
In particular $\W_{\mathbb T}(u)\ge n\Wt$, with equality exactly
when the full lift is a translate of a rotation of $\Lambda$.
\end{theorem}

\begin{proof}
Write $E_*=\W_{\mathbb T}(u)-n\Wt$. Keep a separated subset fixed.
Moving the other sites bounds their number. Smoothing them at
their original positions controls the cells of the fixed subset
and leaves a square measuring the error in the potential.
Beyond distance $R_0$ from the retained sites the trial
potential is exactly constant. There the error term controls
the full Dirichlet energy of the smoothed potential. Testing
the Poisson equation in this region will remove the radial
truncation.

First enlarge the period cell so that the disks used in the
proof are embedded. Let $h$ be the covering radius of the lift
of $X$. Multiply both periods by a common integer until $n\ge3$
and the injectivity radius
exceeds $100(1+h)$. Repeating the sites and potential preserves
$h$ and multiplies both sides of \eqref{eq:torusstability} by
the degree of the cover. We keep the same notation.

\medskip
\noindent\textit{The cost of close neighbors.}
Summing exterior angles over all cells of $Y$ gives
$2\#Y=\sum_v(j_v(Y)-2)$. Since $S_Y=\sum_v j_v(Y)$,
\begin{equation}\label{eq:toruscorners}
 6\#Y-S_Y=2\sum_v(j_v(Y)-3)\ge0.
\end{equation}
If $Y$ has $n$ sites separated by at least $2b$, every sector
has $d\ge b$. Gluing $H_T$ as in Section~\ref{sec:sphere}, the
flat version of \eqref{eq:square} bounds the energy below by
the sum of the sector contributions. We have
$\sum_{T\in\mathcal T_Y}J(T)\ge n\Wt$ by \eqref{eq:balance},
\eqref{eq:sectorbound} and \eqref{eq:toruscorners}, since $K<0$.

Take a maximal $2b$-separated subset $A\subset X$ and put
$m=\#A$, $k=n-m$. By maximality every site lies within $2b$ of
$A$, so the covering radius of its lift is at most $h+2b$.
Write $G$ for the mean-zero Green function
with $-\Delta G=2\pi(\delta_0-1/n)$ and $c_G$ for its regular
part at zero. By the punctured-domain calculation of \eqref{eq:energy},
\[
 \W_{\mathbb T}(u)=\pi n c_G+
       \pi\sum_{\substack{z,w\in X\\z\ne w}}G(z-w).
\]
Keep $A$ fixed and move the other $k$ sites in turn to minimize
their individual interactions. Each still has a neighbor in $A$
within $2b$ at its turn. Apply the proof of Lemma~\ref{lem:scale}
with $f(t)=-\log t+\pi(1-1/n)t^2/2$ on the Euclidean disk of
radius $[\pi(1-1/n)]^{-1/2}<1$. Each move lowers the energy by at
least $2\pi\gamma_{2b}$ and separates the site from all others by
more than $2b$. The final set is separated, so
$E_*\ge 2\pi k\gamma_{2b}$. In particular $\W_{\mathbb T}\ge n\Wt$
for any $n$ distinct sites on this cover. The separation argument
requires only $n\ge3$ and injectivity radius greater than one.

\medskip
\noindent\textit{Smoothing at the original sites.}
Return to $X$. To retain poles only at the separated sites,
replace the masses in $X\setminus A$ by translates of a fixed
smooth radial probability density supported in $B(0,1/10)$.
Let $\rho$ be their sum, $u'=G*(\sum_{a\in A}\delta_a+\rho)$,
and $\W'$ the energy of $u'$ renormalized at the $m$ remaining
poles. Then
\begin{equation}\label{eq:torussmooth}
 \W'\le\W_{\mathbb T}(u)+Ck.
\end{equation}
Apply the one-pole calculation in Section~\ref{sec:up} with
$b_0=1/10$ to each replacement. The isolated flat loss is a fixed
finite constant. All other charges contribute a nonnegative term,
even when the bumps overlap. This proves \eqref{eq:torussmooth}.

Glue the ray function on the cells of $A$ to obtain $V_A$ and set
$g=|\nabla(u'-V_A)|$. The smooth source adds one term to
\eqref{eq:square}, giving
\[
 \W'=\sum_{T\in\mathcal T_A}J(T)
       +2\pi\int V_A\rho+\tfrac12\int g^2 .
\]
By \eqref{eq:freeze}, $V_A\ge-C$ and $V_A$ is constant at
distance at least $R_0$ from $A$.
Since $\int\rho=k$, the mixed term is bounded below by $-Ck$.
The cells of $A$ have total area $n$ and total sector angle
$2\pi m$. By \eqref{eq:balance} the affine terms in
\eqref{eq:sectorbound} therefore sum to
$n\Wt+k(\lambda-\Wt)+|K|(6m-S_A)$.
Thus all losses in the comparison with \eqref{eq:torussmooth}
are $O(k)$, absorbed by $k\le CE_*$. We obtain
\begin{equation}\label{eq:torusA}
 \int g^2+(6m-S_A)+
 \sum_{T\in\mathcal T_A}\big(\min\{1,(d_T-p)^2\}+D_T\big)
 \le C E_* .
\end{equation}

\medskip
\noindent\textit{Restoring the original cells.}
Add back the omitted sites. By \eqref{eq:torusA}, all but $O(E_*)$ sectors
of $A$ satisfy $d\le2p$ and $|\alpha|,|\beta|\le\pi/3$.
Each point of such a base lies within $4p$ of both incident
sites. For such a base $I$ shared by $a_1,a_2$ in the lift,
the common face after restoration is
\[
 I\cap\bigcap_w\{x:|x-a_1|\le |x-w|\},
\]
where $w$ runs over the restored sites and their translates.
Thus a change requires $|x-w|<|x-a_1|$ at some $x\in I$.
A tie only at an endpoint leaves the sector unchanged.
An interior tie without a strict cut would force the affine
difference of squared distances to vanish on $I$, giving
$w=a_2$ by reflection. Hence a site that changes the sector
lies within $8p$ of both incident sites. By separation of $A$,
there are only $O(1)$ such pairs per restored site.

Consequently $X$ inherits at least $S_A-O(E_*)\ge6n-O(E_*)$
sectors unchanged. Since $S_X\le6n$, both $6n-S_X$ and the number
of other sectors are $O(E_*)$. The truncated summands in
\eqref{eq:torusA} are bounded. This proves \eqref{eq:torusstability}
with $(d_T-p)^2$ replaced by $\min\{1,(d_T-p)^2\}$.

\medskip
\noindent\textit{Removing the radial truncation.}
It remains to bound the sum of squared lengths of long dual
edges. We estimate the two terms on the right of \eqref{eq:long}
for the original sites, beginning with the empty disks.
Put $\delta(x)=\operatorname{dist}(x,X)$.
Fix $H>2\max\{1,R_0\}$ and take $w=(\delta-H/2)_+$.
Near the support of this test function $V_A$ is constant, the
smoothed charges vanish and $\Delta u'=2\pi$. Testing with
$w^2$ gives
\[
 2\pi\int w^2=-2\int w\nabla w\cdot\nabla(u'-V_A)
                 \le2\|w\|_2\|g\|_2 .
\]
Here $|\nabla w|\le1$ almost everywhere. Thus
$\int_{\{\delta\ge H\}}\delta^2\le4\pi^{-2}\int g^2\le CE_*$.

For crowding use the energy $\W_{\mathbb T}/(2\pi)$, which
counts each pair once. The mean change in $G$ for a move of
radius $s\le12h$ against a site at distance $r$ is
\[
              \frac{\pi s^2}{2n}-\max\{0,\log(s/r)\}.
\]
Indeed the disk is embedded. Subtract $\pi|x|^2/(2n)$ in
coordinates centered at the moving site and apply the circular
mean formula, allowing for the one possible logarithmic pole.
Thus the proof of Lemma~\ref{lem:crowd} applies with $t_i\le6h$,
since a move of radius $2t_i$ costs at most $2\pi t_i^2$ before
deductions. The lower bound $n\Wt$ proved above applies to every
final configuration, so $\sum_i M_i\le CE_*$.

To apply Lemma~\ref{lem:rank} we check the graph hypotheses.
Join the sites across each positive-length Voronoi edge. Any point
on the edge centers an empty disk through the two sites. Their
distance is $2d_T\le2h$. Our choice of cover
excludes loops and gives at most one relative lift this close.
Convexity of the lifted cells then excludes multiple edges.
The dual graph embeds in the torus by joining each site to
interior points of its cell edges. Any $v$ vertices span at most
$3v$ edges, as is seen by lifting to an $m\times m$ array of
periods, applying the planar bound and letting $m\to\infty$.
Only $O(m)$ edges are lost at the boundary. Lemma~\ref{lem:rank}
therefore gives $\sum_{d_T>2H}d_T^2\le CE_*$, counting two sectors
per edge. On the bounded range the truncated square controls
the full square up to a constant. This proves \eqref{eq:torusstability}.

\medskip
\noindent\textit{Equality.}
If $E_*=0$, each sector has $d=p$ and $\alpha=\beta=\pi/6$.
Every cell is a regular hexagon of inradius $p$. Each shared
edge determines the neighboring hexagon by reflection, so the
centers form a triangular lattice.

Conversely, if the lift is triangular, a rigid motion identifies
it with $\Lambda$. The period lattice is then a sublattice of
$\Lambda$ of index $n$. The pullback of $U$ under this covering
has mean zero and solves the equation for $u$. Hence $u$ is this
pullback and its energy is $n\pi\Ct=n\Wt$ by Lemma~\ref{lem:constant}.
\end{proof}

\begin{remark}
The estimate measures the local geometry of the periodic lift.
The periodic approximation of the minimum in \cite[Theorem~1]{SS}
is a separate result. We make no assertion about uniqueness among
nonperiodic configurations.
\end{remark}

\subsection*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used extensively to develop the
mathematical arguments, derive and check estimates, and draft and
revise the manuscript. Python and SymPy were used to cross-check
selected identities and numerical bounds. The proofs are analytic
and do not depend on these computations.

\appendix
\section{Estimates from the sixfold expansion}\label{sec:bounds}

We prove Lemma~\ref{lem:data}. On the analytic branch,
\eqref{eq:q} and \eqref{eq:edgeq} express both $e$ and $h'$ in
terms of $q$. We sum the modes at each lattice point to factor
out the zero of $q$ at the vertex $z=B$. The six nearest points
then control the derivative of the remaining factor. Below the
inner cutoff we use convexity.

\subsection{Summing the modes}
In this appendix $v=r/t$ is the radial fraction in \eqref{eq:q}.
For $\omega\in\Z[e^{i\pi/3}]\setminus\{0\}$ write $u_\omega=\omega^{-6}$.
The six units give $u_\omega=1$. All other points have $|\omega|\ge\sqrt3$
since the squared norm $j^2+jk+k^2$ cannot be $2$ modulo $3$.
Averaging the subharmonic function $|\zeta|^{-12}$ over the
disjoint open disks of radius $1/2$ about these points gives
\[
 \sum_{|\omega|>1}|u_\omega|^2
 \le\frac4\pi\int_{|\zeta|\ge\sqrt3-1/2}|\zeta|^{-12}\,\dd A
 =\frac45(\sqrt3-1/2)^{-10}<\frac15 .
\]
Thus $5.8<S_m<6.2$ for $m\ge2$. At the edge midpoint the normal
derivative in \eqref{eq:green} vanishes, so
\[
 A_1=1-\kappa-\sum_{m\ge2}64^{-m}S_m,\qquad .0914<A_1<.092 .
\]
Here $\sum_{m\ge2}64^{-m}=1/4032$ and
$.9068<\kappa=\pi/(2\sqrt3)<.907$. For the latter use
$1.73205<\sqrt3<1.73206$ and $3.14159<\pi<3.14160$.
The Machin formula $\pi/4=4\arctan(1/5)-\arctan(1/239)$ gives
these bounds on $\pi$ with five and two terms respectively and
the first omitted terms as error bounds.

To sum the polynomials $P_m$ put
\[
 a_\pm=(1\pm i\sqrt z)^6,\quad
 L=a_++a_-=2(1-15z+15z^2-z^3),\quad M=a_+a_-=(1+z)^6 .
\]
Since $2i\sqrt z\,P_m=a_+^m-a_-^m$, subtracting two geometric
series gives
\[
 \sum_{m\ge1}P_m(z)X^{m-1}
   =\frac{P_1(z)}{d(X)},\qquad
 d(X)=(1-a_+X)(1-a_-X)=1-LX+MX^2 .
\]
This identity also holds at $z=0$ by continuity. Inserting
$S_m=\sum_\omega u_\omega^m$ in \eqref{eq:q}, with $x=v^6/64$,
we obtain
\begin{equation}\label{eq:sumq}
 q(z,v)=v^6 P_1(z)D(z,v),\qquad
 D(z,v)=\frac1{64}\sum_\omega\frac{u_\omega}{d(xu_\omega)} .
\end{equation}
For $0\le v\le1$ the expansion of $1/d$ is controlled by
$\eta=(|a_+|+|a_-|)/64$. On $[0,B]$ we have
$\eta=(1+z)^3/32\le2/27$, and on $[-\sigma,0]$ both $a_\pm$
are positive, so $\eta=L/64\le L(-\sigma)/64<1/18$.
This justifies the summation by absolute convergence. Conjugation
permutes the lattice points and $d$ has real coefficients, so
$D$ and hence its derivative $D_z$ are real. In the
product expansion of $1/d(xu_\omega)$, the terms of degree
$j\ge1$ have absolute sum at most $(|u_\omega|\eta)^j$. The
constant term gives $A_1$ in $D$, and the remaining terms
involve at least two powers of $u_\omega$. Hence
\begin{equation}\label{eq:shell}
 |D-A_1|\le\frac{6.2}{64}\frac{\eta}{1-\eta},\qquad
 \frac1{12}<D<\frac1{10}.
\end{equation}

\subsection{Bounds through the inner cutoff}
For $-\sigma\le z\le B$ we have $-33\le L'<0$, $0<M'<26$
and $.9<|d(xu_\omega)|<1.1$ by
$1-\eta\le|d(xu_\omega)|\le1+\eta+\eta^2/4$.
The differentiated summands are uniformly bounded by $C|u_\omega|^2$,
so \eqref{eq:sumq} gives
\[
 D_z=\frac{x}{64}\sum_\omega u_\omega^2
          \frac{L'-M'xu_\omega}{d(xu_\omega)^2}.
\]
Set $K_1=-L'+xM'<34$. The six units contribute $-6K_1/d(x)^2$
inside the sum. The remaining numerators, including $u_\omega^2$,
have total absolute value at most $K_1/5$. Since
$6/1.1^2>1/(5\cdot .9^2)$, the six units determine the sign and
\[
 -\frac{6.2\cdot34}{64^2\cdot .9^2}\le D_z\le0 .
\]
As $P_1=2(1-3z)(3-z)$, put
\[
 q=2v^6(1-3z)g,\qquad g=(3-z)D .
\]
Then $-1/3<g_z<0$ by \eqref{eq:shell}. Applying the same bound
at $B,0,-\sigma$ with $\eta\le 2/27,1/32,1/18$, respectively, gives
\[
 2/9<g<.3,\qquad g(0,v)<2/7 .
\]
Also $P_m(0)=6m$ and $A_m>0$ give $g(0,v)\ge3A_1>.27$.
Hence
\[
 e(z)=2(1-3z)^2\int_0^1v^{11}g(z,v)^2\,\dd v .
\]
As $g$ decreases in $z$, the ratio $e(z)/(1-3z)^2$ decreases
on $[-\sigma,B)$, proving \eqref{eq:edecay}. Its limit at $B$
is above $(2/9)^2/6>.008$. At zero it lies between
$(3A_1)^2/6>.012$ and $(2/7)^2/6<.014$, and
$e(-\sigma)\le(1+3\sigma)^2\cdot.3^2/6<.019$.

For the stress only the endpoint value $G=g(z,1)$ is needed.
For $0\le z<B$, substituting
$-h'=(1-3z)G$ in \eqref{eq:stress} gives
\[
 \frac{W'}{1-3z}
 =(1-3z)G(\kappa-G)+6zG\left(\frac{\kappa}{2}+G
                                     -\frac{1-3z}{3}G'\right).
\]
The weights $1-3z$ and $6z$ sum to $1+3z$. Each factor
multiplying a weight lies between $3/20$ and $1/4$. Indeed
$G(\kappa-G)$ increases with $G<\kappa/2$, and the second
quantity lies between $\tfrac29(.906/2+2/9)$ and
$\tfrac27(.907/2+2/7+1/9)$.
This proves \eqref{eq:WU}, including the endpoint by continuity.

For $0\le w\le\sigma$ we have
$.27(1+3w)<-h'(-w)<.3375$. Thus
\[
 W(0)-W(-w)=\kappa\int_0^w(-h'(-t))\,\dd t-w h'(-w)^2
                    \in[0,.31w] .
\]
For $y\le z<0$ above the cutoff, \eqref{eq:edecay} and
$1/(2(1+y))\le2$ give $G_y(z)\le W(z)\le W(0)$.

\subsection{The frozen profile}
For $\sigma\le w\le3/4$ put $J(w)=H(p\sqrt{1-w},T_0)$.
To finish \eqref{eq:Gleft} below the cutoff, use the second
branch of \eqref{eq:IW} and discard the nonpositive square
term in \eqref{eq:left}. It suffices to show
$\kappa(J(w)-h(0))\ge e(-\sigma)/2$. At the cutoff we have
$J(\sigma)-h(0)\ge .27\sigma$. Also
$tH_r(t,t)=2(1+z)h'(z)+q(z,1)=-zq(z,1)$ there, so
$J'(\sigma)=-q(-\sigma,1)/46\ge-.675/46>-.015$.
Since $a_m>0$, every term in the polynomial for $V_m(-\sigma)$
is positive. The frozen correction to $\gamma$ is therefore a sum
of positive multiples of $(1-w)^{3m}$, so
$J''(w)\ge1/(2(1-w)^2)\ge1/2$.
Minimizing the resulting quadratic lower bound gives
\[
 \kappa(J(w)-h(0))\ge .906(.27/24-.015^2)>.0095>e(-\sigma)/2 .
\]
This completes the proof of Lemma~\ref{lem:data}.

\section{The lattice constant}\label{sec:normalization}

\begin{lemma}\label{lem:constant}
For the Green function in Section~\ref{sec:rays},
$\Ct=\BHS-\tfrac12\log(4\pi)$.
\end{lemma}
\begin{proof}
To compute the regular part $\Ct$ at the pole, we recover the
mean-zero potential by differentiating a lattice sum at $s=0$
(see also \cite[Section~7.3]{BS}). For $x\notin\Lambda$ and
$\operatorname{Re}s>1$ put
\[
 Z(x,s)=\sum_{\ell\in\Lambda}|x-\ell|^{-2s},\qquad
 \Theta(x,t)=\sum_{\ell\in\Lambda}e^{-t|x-\ell|^2}.
\]
The lattice has covolume one, so the cell average of $\Theta$
is $\pi/t$. Splitting the Mellin integral and isolating this
average at small $t$ gives
\begin{equation}\label{eq:mellin}
 \Gamma(s)Z(x,s)=\frac{\pi}{s-1}
 +\int_0^1t^{s-1}(\Theta(x,t)-\pi/t)\,\dd t
 +\int_1^\infty t^{s-1}\Theta(x,t)\,\dd t .
\end{equation}
The first integrand decays exponentially in $1/t$ by Poisson
summation. The last integral converges exponentially
at infinity for fixed $x$ off the lattice. For $\operatorname{Re}s<1$
it also converges absolutely after integration over a cell. Its cell
average is $\pi/(1-s)$, whereas that of the first integral is zero.
Thus $Z$ has mean zero near $s=0$.

To identify the regular part, subtract the term $|x|^{-2s}$
near $x=0$ before continuing \eqref{eq:mellin}. This replaces $\Theta$ by
$\Theta-e^{-t|x|^2}$ in both integrals. In the first integral add $1$
inside the parentheses and subtract $1/s$ outside. The resulting
parentheses are $O(t)$, and the last integral has exponential decay
uniformly near $x=0$. These estimates apply to each fixed spatial
derivative as well. Multiplication by $1/\Gamma(s)$ now gives a smooth
remainder at $x=0$, analytic near $s=0$. Its value at $x=0$ is the
continuation of
$Z_\Lambda(s)=\sum_{\ell\in\Lambda\setminus\{0\}}|\ell|^{-2s}$.
The subtracted term and its $s$-derivative are dominated for
$|s|\le1/2$ near $x=0$ by $C|x|^{-1}(1+|\log |x||)$, so the mean
can be differentiated.

Off the lattice, $\Delta Z(x,s)=4s^2Z(x,s+1)$ by continuation.
The residue of $Z(x,s+1)$ at zero is $\pi$. Hence
$\tfrac12\partial_s Z(x,0)$ has Laplacian $2\pi$ there, mean zero,
and singularity $-\log|x|$. Uniqueness gives
$U(x)=\tfrac12\partial_s Z(x,0)$ and $\Ct=Z_\Lambda'(0)/2$.

The Eisenstein integers are Euclidean for the squared norm, since
every point of the plane lies at distance less than one from this
unscaled lattice. Each nonzero ideal has six generators. The
factorization of $X^2+X+1$ modulo rational primes shows that $3$
ramifies, primes congruent to $1$ modulo $3$ split, and primes
congruent to $2$ remain inert. Comparing Euler factors gives
\[
 Z_\Lambda(s)=6a^{-2s}\zeta(s)L(s),\qquad
 L(s)=3^{-s}\big(\zeta(s,1/3)-\zeta(s,2/3)\big).
\]
Use $\zeta(0,u)=1/2-u$ and
$\zeta'(0,u)=\log\Gamma(u)-\tfrac12\log(2\pi)$
\cite[(25.11.14), (25.11.18)]{DLMF} to obtain
\[
 L(0)=\tfrac13,\qquad
 L'(0)=\log\frac{\Gamma(1/3)}{\Gamma(2/3)}-\tfrac13\log3,\qquad
 \Ct=\log a-\tfrac12\log(2\pi)-\tfrac32L'(0).
\]
The reflection identity
$\Gamma(1/3)\Gamma(2/3)=2\pi/\sqrt3$ and $a^2=2/\sqrt3$ reduce this to
$\Ct=\tfrac32\log2+\log\pi-\tfrac12\log3-3\log\Gamma(1/3)$.
Comparison with \eqref{eq:bhs} proves the lemma.
\end{proof}

\section{A deterministic implementation}\label{sec:bits}

We implement Theorem~\ref{thm:main} using the tolerances for
selecting zeros and approximating cumulative areas in
Section~\ref{sec:fill}. After these approximations, integer
comparisons determine the rounding decisions exactly.

Fix admissible rational values for the free constants using the
strict margins in Section~\ref{sec:atlas}. For the two cutoffs use
the normalized integral of $t^4(1-t)^4$ on $[0,1]$, extended by
constants and affinely rescaled. A final search removes the need
to specify these constants. Assume $N$ large, measure geometric
errors on $S_R^2$ and put $\varepsilon=N^{-12}$.

\subsection{Evaluating the coordinates}
Choose dyadic $h$ with $1\le\widehat R h^3<8$ for a rational
approximation $\widehat R$ to $R$ of relative error at most $1/10$.
This gives the allowed range. The squares, side choices, segment
indices and $\lceil\sqrt N\rceil$ intervals on each cube edge
require only rational data.

We need the switch points to complete the candidate list and the
corrected charts to locate the zeros. We seek accuracy $N^{-30}$
for the marks and for $F$ modulo $\Lambda$ at rational face
parameters with $r>3D$. All queries use $O(\log N)$ bits per
parameter.
Orthonormalize the coordinate directions for the initial frames.
Rotation in the plane of $n,n'$ gives the transport from $n$ to $n'$
\[
 v\perp n\quad\longmapsto\quad
       v-\frac{v\cdot n'}{1+n\cdot n'}(n+n').
\]
The inverse of \eqref{eq:Lambert} at $u$ has unit direction
\[
 (1-|u|^2/(2R^2))n_Q+
             R^{-1}\sqrt{1-|u|^2/(4R^2)}\,L_Q^{-1}u .
\]
Denominators stay away from zero, and $O(\log N)$ transport steps
amplify errors by at most a polynomial factor. For lattice
translations, approximate each coefficient in the rotated basis
within $1/10$ before rounding to the nearest integer. This gives
displacement error at most $2a$. Fix all discrete choices thereafter
so that every approximation refers to the same exact charts and marks.

Arithmetic, square roots and the Machin series for $\pi$ in
Appendix~\ref{sec:bounds} take polynomial time to any fixed inverse
polynomial accuracy. For monotone inversion with $|f'|\ge c>0$,
bisect with total function error at most $\eta$, including
errors from any inner inversions and series truncations. A computed residual of modulus
at most $2\eta$ certifies a point error at most $3\eta/c$.
Otherwise the sign is certified and we halve the bracket.
We may also stop once the bracket is short enough. In the
two vertical inversions below we bisect in $y/L$ and $Y-y$,
respectively, so the bracket endpoints are rational.

\medskip
\noindent\textit{Evaluating the primitives.}
For either lift $(X,Y)=T_\pm(x,y)$ invert the vertical component,
whose $y$-derivative exceeds $1/2$. For $|Y|<5L/2$ the bracket
$|y|\le11L/4$ suffices since $|Y-y|=O(1)$. This recovers $y,X$ from $x,Y$
and hence $\nabla\psi_\pm$ by \eqref{eq:gen6}.

The cutoff in \eqref{eq:cut6} also needs the primitives themselves.
For a closed form, write $w=(x,y)$ and
$W=(X,Y)$ for the Lambert images of $Rq$, $|q|=1$, with centers
$Rn,Rn'$ and translations $t,t'$ including the chosen period.
For the planar determinant $[\,\cdot,\cdot\,]$, \eqref{eq:Lambert} gives
\[
 \tfrac12[w-t,\dd w]=R^2\alpha_n,\qquad
 \alpha_n=\frac{(n\times q)\cdot\dd q}{1+n\cdot q}.
\]
Put $A=1+n\cdot n'+(n+n')\cdot q$ and $D_0=(n'\times n)\cdot q$.
Then $\alpha_{n'}-\alpha_n=2\dd\arctan(D_0/A)$. Indeed,
expanding with $q\cdot\dd q=0$ gives
\begin{align*}
 A^2+D_0^2&=2(1+n\cdot n')(1+n\cdot q)(1+n'\cdot q),\\
 2(A\,\dd D_0-D_0\,\dd A)&=(A^2+D_0^2)(\alpha_{n'}-\alpha_n).
\end{align*}
Thus the differential of
\[
 \tfrac12\big(xy+XY+[t',W]-[t,w]\big)-xY+2R^2\arctan(D_0/A)
\]
is $(y-Y)\,\dd x+(X-x)\,\dd Y$. To obtain $\psi_-$ subtract
the value at $(x,Y)=(0,0)$ for that lift. For $\psi_+$ use
$(L,0)$ instead.

The three directions are within $O(h)$ of each other, so
$A=4+O(h^2)$ and $|D_0/A|\le1/2$. The arctangent series gives
error $O(N^{-100})$ in $O(\log N)$ terms. With data and inversions
accurate to $N^{-110}$, the primitives and gradients have error
$o(N^{-80})$ since coordinates and translations are $O(R)$.
Finally bisect $(g_-(L u)-g_+(L u))/L$ on $[0,1]$. Its derivative
is at least four, giving $\sigma_0$ in \eqref{eq:liftbalance}
within $N^{-70}$. This completes the candidate list. Scan it
with repetitions, using chord distances accurate to within one
for the greedy selection in Section~\ref{sec:atlas}.

\medskip
\noindent\textit{Evaluating a join.}
The rational parameters determine the final square. Add the
corrections on its chosen segments after undoing the rotations.
By \eqref{eq:collar6} at most one is nonzero, and then $0<x<L$,
$|y|<\alpha L<L/2$. Test the larger rectangle
$-L/2<x<3L/2$, $|y|<L$ using $x,y,L$ accurate to within one.
On rejection use zero. A wrong decision is possible only in a
band where the correction vanishes. On acceptance we have
$-3L/4<x<7L/4$ and $|y|<5L/4$ for large $\ell$.
Choose a fixed integer $A_1>A_0$ before fixing $\ell$.
Since $L\ge c\ell^2$, we have $A_1<L/4$. The whole bracket
$|Y-y|\le A_1$ thus lies in $|Y|<3L/2$, inside the mixed
rectangle. Recompute the data at working precision and solve
there for $Y$ as in \eqref{eq:surgery6}.

The switches in \eqref{eq:cut6} have denominators $w\ge\ell$ and
matching values and first derivatives at every knot. Thus $Z$ and
its first derivatives are uniformly Lipschitz in $\sigma_0$ even
across knots. Since $|\psi_\pm|=O(L)$, an error $\delta$ in
$\sigma_0$ changes $D\psi$ by at most $C(1+L)|\delta|$.
With $L=O(R)$ the preceding accuracies give $D\psi$ within $N^{-55}$.
The final inversion has derivative at least $1/2$ and gives each
correction within $N^{-40}$. Even summing over all segments preserves
accuracy $N^{-30}$. Either square gives the same torus value on a
shared edge.

\subsection{Finding centers and measuring the uncovered area}
We use the same grid twice, first to find the centers and then
to measure the gaps. Divide each unit face into
$N^{14}\times N^{14}$ equal squares and sample their centers.
The spherical mesh diameter is $O(RN^{-14})=o(\varepsilon)$.
For the first pass require chord distance at least $4D$ to the
nearest mark, then torus distance at most $\varepsilon$ from
$F$ to zero. Use distances computed within
$N^{-25}$. For the torus distance, round in a lattice basis and
inspect a fixed number of neighboring integer pairs, using the
bounds on the basis and its inverse. At bounded distances the
chord and geodesic distances differ by $O(R^{-2})$, well within
the width-two selection interval. On this pass the first test
ensures $r\ge4D-N^{-25}>3D$ whenever we evaluate $F$.

By the local inverse in Section~\ref{sec:fill}, each retained sample
has a unique zero within $3\varepsilon$. Every zero with $r\ge4D+1$
is found and none with $r\le4D-1$ is found. Distinct detected zeros
at distance below $5$ are at least $a/1.1$ apart. Clustering
retained samples by approximate chord distance below $1/4$ therefore
identifies the zeros exactly. Choose one representative $z'$ per
cluster, fixing a permissible exact set $\mathcal G$ of known size.

\medskip
\noindent\textit{Testing cell membership.}
For area integration we return to all $6N^{28}$ samples.
The torus value alone cannot tell us which lattice point is the
center of a cell. To test $x\in C_z$ we recover the lift based
at $z$. Since $C_z\subset B(z,1)$, consider only representatives $z'$
within approximate chord distance two of the sample $x$.
Both points lie in $B(z,4)$, where $r>4D-5$. On every cube
edge $r\le D/2+O(1)$ by the spacing of its candidates and the
thinning rule. Thus the whole ball lies in a single cube face,
though it may meet several final squares.
Let $\gamma:[0,1]\to S_R^2$ be the image of the straight segment
between their rational parameters, traversed at constant parameter
speed. The scaled parameter displacement is $O(1)$ by the inverse
Lipschitz bound, so $\|\gamma''\|_\infty=O(R^{-1})$. Comparing the
velocity with its mean gives
$|\gamma'(t)|\le|x-z'|+O(R^{-1})<3$. Thus the path stays in
$B(z,4)$, where $r>3D$, and each of $64$ equal steps has length
at most $3/64$. Lift the value at $z'$ nearest to zero and each subsequent
value nearest to its predecessor. The first exact lift is
$O(\varepsilon)$ and each change is below $1.1\cdot3/64<a/4$,
so every translation choice has a fixed margin. We keep the
computed lift at $z'$ in the first step. Its $O(\varepsilon)$
offset from zero affects only the choice of period. At each
step we translate a fresh evaluation of $F$, so errors in
successive values do not accumulate. Apply the six
half-plane tests for $H_0$ to the resulting approximation of
$\widetilde F_z(x)$, accurate to $N^{-24}$. Since the six normals
are unit vectors and the inradius is $p$, the tests are exact
outside the strip between $(1\pm CN^{-24})H_0$.

\medskip
\noindent\textit{Area errors.}
Assign each uncovered sample to its nearest approximate mark.
Weight each sample by parameter area times surface density, for
example $4R^2(1+(2u-1)^2+(2v-1)^2)^{-3/2}$ on the first face.
The density has first derivatives $O(N)$. Compute each weight
within $N^{-41}$ and round it to the nearest multiple of $N^{-40}$.
The total integration and arithmetic error is
$O(N\cdot N^{-14}+N^{28}N^{-40})$, and the integer sums in units
of $N^{-40}$ have $O(\log N)$ bits.
Including the mesh size, membership errors lie within $O(\varepsilon)$
of cell boundaries. Each inverse image of a hexagon edge has bounded
length, so these errors cost $O(N\varepsilon)$ in area.
For distinct marks the distance $s$ to their bisecting great circle
satisfies
\[
 \big||x-p_i|^2-|x-p_j|^2\big|=2R|p_i-p_j|\sin(s/R).
\]
Squared distances have error $O(RN^{-25})$ at samples. By mark
separation, all assignment errors lie in $O(\varepsilon)$
neighborhoods of $O(M^2)$ great circles, at total cost
$O(NR\varepsilon)$. These absolute bounds hold for any union of
pieces, so each prefix area is known within $o(N^{-1})$.

\subsection{Rounding and rational output}
Rounding the computed prefix areas to the nearest multiple of
$1/N$, with the endpoints exact, gives the $\widehat A_j$ of
Lemma~\ref{lem:round6}. We choose $H$ within the allowed tolerance
so that the dipole tests reduce to integer comparisons. Round the
fixed rational approximation of each mark
(accurate to $N^{-30}$) to $\widetilde p_i\in N^{-10}\Z^3$, breaking
ties downwards. Set $Q=N^{20}$. Define positive integers
$D_{ii}=Q$, $D_{ik}=Q|\widetilde p_i-\widetilde p_k|^2$ for $i\ne k$.
Then $H_{ik}=-\tfrac12\log(D_{ik}/Q)$ has zero diagonal and
off-diagonal error $O(N^{-10})$ by separation.

At step $j$, $n_i=N(s_{j-1})_i$ is an integer with $|n_i|\le2N$,
since each component is a difference of consecutive rounding
errors, taking unprocessed errors to be zero. The test is exactly
\[
 s_{j-1}^{\top}H w_j\ge0
 \quad\Longleftrightarrow\quad
 \prod_i\left(\frac{D_{ij}}{D_{i,j+1}}\right)^{n_i}\le1 .
\]
Interchange numerator and denominator for negative exponents,
then compare the two integer products. Equality gives downward
rounding. Each unreduced product has $O(MN)$
factors of $O(\log N)$ bits, so even successive schoolbook
multiplications cost $O(M^3N^2\log^2 N)$ bit operations over all
steps. No logarithms need be evaluated.

\medskip
\noindent\textit{Producing rational sites.}
Use the representatives $z'$ for the retained zeros. To construct
the remaining sites in \eqref{eq:sites6}, project at each $p_i$ a
coordinate axis $e$ with
$|e\cdot(p_i/R)|<.8$ onto the tangent plane and normalize to get
$v_i$ in Section~\ref{sec:fill}. Such an axis is easy to certify
since the smallest absolute scalar product is at most $1/\sqrt3$.

Scale to the unit sphere. At each site choose the larger approximate
denominator of two opposite stereographic charts, giving a true
denominator at least $1/2$. Compute the stereographic coordinates
of the representative $z'/R$ or of the added site to within
$N^{-25}$, round to mesh $N^{-20}$ and invert exactly. This uses
$O(\log N)$ bits per coordinate. The charts on these bounded
sets are uniformly bi-Lipschitz, so the computational error on
$S_R^2$ is $O(RN^{-20})$. For a retained zero add the separate
localization error $\operatorname{dist}_g(z',z)\le3\varepsilon$.
The total error is $O(\varepsilon)$ per site. By separation the
points remain distinct and each pair energy changes by
$O(\varepsilon)$. Apply Theorem~\ref{thm:energy6} with total
energy error $O(N^2\varepsilon)$.

\medskip
\noindent\textit{Bit complexity.}
Use exact arithmetic for rational grids, floors and comparisons,
and $N$ fractional bits for intermediate geometry. Compute norms
by summing squares of rounded components exactly before taking
the square root. This preserves accuracy even at zero since the
norm is $1$-Lipschitz. Recompute chart data at working precision
with discrete choices fixed. Bounded amplification at each of
$O(\log N)$ transport steps and polynomially many summands give
arithmetic roundoff $N^{O(1)}2^{-N}$ at fixed trial arguments.
Series truncation and bisection errors are accounted for separately
in the residual tests. Only the exact functions need be monotone.

A pairwise scan of $6N^{28}$ samples takes $O(N^{56})$ queries
over at most $O(N^2)$ pieces each. Each correction requires a fixed
nesting depth of bisections and arctangent series, each taking
$O(\log N)$ steps. With schoolbook arithmetic and bisection for
square roots, even $O(N^{10})$ bit operations per elementary
evaluation leave the total cost below $N^{500}$ for large $N$.
The integer product tests above also fit this budget.

Fix a binary encoding of finite tuples of rational parameters
with a decidable syntax. Try every string of length at most
$\lfloor\log_2 N\rfloor$, allowing $N^{500}$ bit operations per
string, including decoding. Discard invalid encodings and runs
that fail or time out. No test of the analytic hypotheses on
the parameters is needed. Keep only outputs of $N$ distinct
rational unit vectors using at most
$1000\lceil\log_2(N+2)\rceil$ bits per numerator and denominator.
Include the inverse stereographic images of $(j,0)$, $1\le j\le N$,
as a fallback. Maximize the product of squared chord distances
with a fixed tie rule. There are $O(N)$ products of
$O(N^2\log N)$ bits each, so exact comparison preserves the
polynomial bit bound for all $N$. Maximizing this product
minimizes $E$ among the candidates. For large $N$ the search includes the fixed admissible tuple,
and its run finishes within the budget. Its output supplies the
required upper bound, completing the proof of Theorem~\ref{thm:main}.
\end{document}